\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{circlemultiplydisplay}{2A02}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.23in,textheight=8.8in,centering,headheight=16pt,headsep=16pt,footskip=29pt]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem,fancyhdr,xcolor,tikz,booktabs,array,tabularx}
\definecolor{links}{HTML}{104F9E}
\usepackage[colorlinks,linkcolor=links,citecolor=links,urlcolor=links,linktoc=all,pdfauthor={Siyuan Zhuang},pdflang=en,pdfsubject={Integer recovery, divisibility and a one-sided estimate for a weighted prime sum},pdfkeywords={Riemann hypothesis, arithmetic tensor geometry, tensor prices, prime sums},pdftitle={A proof of the Riemann hypothesis with an elementary treatment of arithmetic tensor geometry},bookmarksdepth=3,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\renewcommand{\subsectionmark}[1]{}

\newtheorem{theorem}{Theorem}
\renewcommand{\Re}{\operatorname{Re}}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}

\newcommand{\bit}{\mathbf{2}}

\newcommand{\lgz}{\log_2}

\newcommand{\wh}{\widehat}

\allowdisplaybreaks[1]
\usetikzlibrary{arrows.meta}
\definecolor{ink}{gray}{0.08}
\definecolor{graphite}{gray}{0.20}
\definecolor{graytext}{gray}{0.22}
\definecolor{hair}{gray}{0.77}
\definecolor{accent}{HTML}{00635F}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf1}
\newcommand{\HH}{\mathsf H}
\newcommand{\PP}{\mathsf P}
\newcommand{\JJ}{\mathsf J}
\newcommand{\BB}{\mathcal B}
\newcommand{\GG}{\mathcal G}
\DeclareMathOperator{\conv}{conv}

\newcommand{\vthree}[2]{\href{https://github.com/suquark/understanding-rh/blob/v3/classical/weighted-primes.pdf\#page=#1}{#2}}
\newcommand{\seclink}[1]{\hyperref[#1]{\S\ref*{#1}}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\newcommand{\prc}{\mathcal P}
\tikzset{recovery/.style={draw=lo,line width=1.14pt,arrows={-Stealth[length=4.4pt,width=4.6pt]}},
         growth/.style={draw=hi,line width=.94pt,dash pattern=on 2.7pt off 1.55pt}}
\providecommand{\pic}[1]{\begin{tikzpicture}[x=1pt,y=1pt,>=Stealth, every node/.style={font=\small,inner sep=1.5pt,text=ink},arr/.style={->,line width=.75pt,draw=graphite},ln/.style={draw=hair,line width=.45pt},lab/.style={font=\footnotesize\sffamily,text=graytext},tagx/.style={font=\footnotesize\sffamily\bfseries,text=ink},#1]}
\providecommand{\stoppic}{\end{tikzpicture}}
\providecommand{\art}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\refstepcounter{figure}\label{#1}%
#2\par\vspace{3pt}
\begin{minipage}{.962\linewidth}\small\color{graytext}\textbf{\color{ink}Figure \thefigure.}\ #3\end{minipage}
\end{minipage}\par\medskip}

\definecolor{atgink}{HTML}{981537}
\newcommand{\ATGtext}[1]{{\color{atgink}#1}}
\newcommand{\ATGword}{{\sffamily\bfseries\color{atgink}ATG}}

\definecolor{atgnote}{HTML}{353C43}
\newcommand{\whyATG}[2]{\expandafter\newcommand\csname atgwhy#1\endcsname{#2}}
\whyATG{rays}{Via \(v\) the two\\wire lengths\\add up to\\\(|P-Q|\).}
\whyATG{read}{As the copies\\approach \(O\),\\their extra\\cost vanishes.}
\whyATG{flips}{One shared\\bit per round\\bounds the\\extra cost.}
\whyATG{width}{Both prices\\charge \(cW(S)\)\\per bit. Thus\\\(cP_*\) cancels.}
\whyATG{groups}{Summing\\\(k^{O(1)}\) groups\\adds \(o(1)\)\\per copy.}
\whyATG{wire}{Each list of\\degrees with\\a fixed total\\is one letter.}
\whyATG{place}{Interpolate\\positions and\\scores in the\\same ratio.}
\whyATG{return}{The wire is a\\tensor factor.\\Subtract\\\(\phi(A-B)\).}
\whyATG{local}{Use the same\\\(R_{pi}\) for price\\and valuation.}
\whyATG{product}{Both splits\\use \(U\). Their\\gains add to\\\(2\log 2\).}
\whyATG{combine}{Set \(U=B\)\\for all \(p\), so\\\(\lambda\log\|B\|_1\)\\appears once.}
\whyATG{cover}{Each direction\\may use a\\different pair\\to reach \(E\).}
\whyATG{area}{Each end wire\\spans \(L\). Each\\difference\\travels \(2L\).}
\whyATG{reduce}{A map may\\divide by \(2\).\\Reduce only\\the final \(C\).}

\makeatletter
\ifdefined\pdfsavepos
  \newcommand{\ATGpoint}[1]{%
    \pdfsavepos\write\@auxout{\string\ATGcoord{#1}{\thepage}%
      {\number\numexpr\pdflastypos/65782+14\relax}}}
  \newcommand{\ATGcoord}[3]{%
    \expandafter\gdef\csname atgloc#1\endcsname{{#2}{#3}}%
    \expandafter\gdef\csname atgtarget#1\endcsname{%
      \pdfstartlink attr {/Border [0 0 0]} goto page #2 {/XYZ 15 #3 null}}}
  \newcommand{\ATGlink}[2]{%
    \ifcsname atgtarget#1\endcsname
      \csname atgtarget#1\endcsname#2\pdfendlink
    \else\hyperref[#1]{#2}\fi}
\else
  \newcommand{\ATGpoint}[1]{}
  \newcommand{\ATGcoord}[3]{}
  \newcommand{\ATGlink}[2]{\hyperref[#1]{#2}}
\fi
\makeatother
\newdimen\ATGwidth
\newcommand{\ATGname}[2][\vbox]{%
  #1{\hsize=\ATGwidth\parindent=0pt\parskip=0pt
    \baselineskip=9pt\lineskip=1pt\lineskiplimit=0pt
    \hyphenpenalty=10000\relax\raggedleft\noindent#2\endgraf}}
\newcommand{\ATGuse}[4]{%
  \leavevmode
  \vadjust{\vbox to 0pt{\kern-11.5pt
    \hbox to 0pt{\hss
      \vtop{\offinterlineskip
        \hbox{\baselineskip=0pt\relax\raisebox{16pt}[0pt][0pt]{\phantomsection\label{use:#1}\ATGpoint{use:#1}}}%
        \hbox{\ATGlink{#2}{\vbox{\offinterlineskip
          \hbox{\color{atgink}\normalfont\sffamily
            \vbox{\offinterlineskip
              \hbox to \ATGwidth{\hfil\fontsize{7.4}{9}\selectfont\bfseries ATG\thinspace #3}%
              \kern2.6pt
              \fontsize{7.8}{9}\selectfont\ATGname{#4}}%
            \kern3.8pt\vrule width1.05pt depth1pt}%
          \kern3.7pt
          \hbox{\vbox{\hsize=\ATGwidth
            \normalfont\sffamily\fontsize{8}{9.5}\selectfont\color{atgnote}%
            \baselineskip=9.5pt\lineskip=1pt\lineskiplimit=0pt
            \parindent=0pt\parskip=0pt\hyphenpenalty=10000\relax
            \raggedleft\noindent\csname atgwhy#1\endcsname\endgraf}}%
        }}}}%
      \kern7pt}%
    \vss}}%
  \ignorespaces}
\newcommand{\ATGrule}[3]{\ATGuse{#1}{eq:#2}{(\ref*{eq:#2})}{#3}}
\newcommand{\ATGgeom}[3]{\ATGuse{#1}{rule:#2}{Thm.\thinspace\ref*{th:prefix}(\ref*{rule:#2})}{#3}}
\newcommand{\ATGpage}[1]{\leavevmode\ATGlink{use:#1}{\textcolor{links}{\pageref*{use:#1}}}}
\newcommand{\ATGrefpage}[1]{\ATGpage{#1}}
\newcommand{\ATGderive}[2]{%
  \leavevmode\phantomsection\label{derive:#1}\ATGpoint{derive:#1}%
  \expandafter\gdef\csname atgpart#1\endcsname{#2}\ignorespaces}
\newcommand{\ATGpanel}[2]{%
  \vtop{\offinterlineskip
    \hbox{\color{atgink}#1}%
    \kern2.5pt
    \hbox to \ATGwidth{\hfil\color{atgnote}#2}}}
\newcommand{\ATGdest}[4]{%
  \ifcsname atgloc#1\endcsname
    \edef\ATGpos{\csname atgloc#1\endcsname}%
    \ifcsname atglocderive:#1\endcsname
      \expandafter\ATGplace\ATGpos{#2}{%
        \ATGpanel{\ATGlink{derive:#1}{\ATGname{#3}}}{#4}}%
      \edef\ATGpos{\csname atglocderive:#1\endcsname}%
      \expandafter\ATGplace\ATGpos{0}{%
        \ATGlink{#1}{\ATGpanel{\ATGname[\vtop]{#3}}{\color{links}\csname atgpart#1\endcsname}}}%
    \else
      \expandafter\ATGplace\ATGpos{#2}{\ATGpanel{\ATGname{#3}}{#4}}%
    \fi
  \fi}
\newcommand{\ATGplace}[4]{%
  \ifnum\value{page}=#1\relax
    \put(74.7bp,\dimexpr#2bp-\paperheight-14bp+#3bp\relax){%
      \makebox[0pt][r]{%
        \normalfont\sffamily\fontsize{7.5}{8.5}\selectfont
        #4%
        \kern3.8pt\vrule width0pt height0pt depth9pt%
        {\color{atgink!65}\vrule width.65pt}}}%
  \fi}
\AddToHook{shipout/foreground}{%
  \ATGdest{rule:product}{5}{Additivity}{p.~\ATGrefpage{return}}%
  \ATGdest{rule:wire}{0}{Wire price}{pp.~\ATGrefpage{rays}, \ATGrefpage{wire}}%
  \ATGdest{rule:convexity}{-4}{Convexity}{pp.~\ATGrefpage{read}, \ATGrefpage{place}, \ATGrefpage{cover}}%
  \ATGdest{eq:binsum}{4}{Add in pairs}{pp.~\ATGrefpage{flips}, \ATGrefpage{groups}}%
  \ATGdest{eq:reduction}{4}{Reduce mod 2}{p.~\ATGrefpage{reduce}}%
  \ATGdest{eq:finlabels}{4}{Share a bit}{p.~\ATGrefpage{width}}%
  \ATGdest{eq:hinge}{4}{Match degrees}{p.~\ATGrefpage{area}}%
  \ATGdest{eq:local-saving}{0}{Add before minimizing}{p.~\ATGrefpage{local}}%
  \ATGdest{eq:rsum}{0}{Count the size~once}{pp.~\ATGrefpage{product}, \ATGrefpage{combine}}%
}

\newcommand{\ATGback}[2]{\hyperref[use:#1]{\ATGtext{#2}}}
\newcommand{\ATGle}[2]{\mathrel{\overset{\text{\scriptsize\sffamily\ATGback{#1}{#2}}}{\le}}}

\usepackage{caption,flafter}
\usetikzlibrary{calc,decorations.pathreplacing,patterns.meta,positioning}
\definecolor{growthink}{HTML}{944119}
\definecolor{recoveryink}{HTML}{00685D}
\definecolor{wash}{HTML}{F0F2F1}
\definecolor{rulegray}{HTML}{A3ABAA}
\definecolor{paleclay}{HTML}{EBC9AF}
\colorlet{lo}{recoveryink}
\colorlet{hi}{growthink}
\colorlet{noteink}{graphite!95!black}
\tikzset{
  atg/.style={x=1pt,y=1pt,>=Stealth,
  every node/.style={font=\small,inner sep=0pt,outer sep=0pt,text=ink,align=center},
  line cap=round,line join=round},
  fh/.style={font=\sffamily\bfseries\large,anchor=west},
  fs/.style={font=\sffamily\bfseries\small},
  fi/.style={font=\footnotesize\sffamily,text=noteink},
  fmath/.style={font=\footnotesize},
  ft/.style={anchor=west,align=left},
  fe/.style={anchor=east,align=right},
  edge/.style={draw=graphite,line width=.68pt,-{Stealth[length=4.2pt,width=4.1pt]}},
  rule/.style={draw=rulegray,line width=.45pt},
  guide/.style={draw=rulegray,line width=.5pt,dash pattern=on 2.1pt off 1.8pt},
  axis/.style={draw=graphite,line width=.62pt,-{Stealth[length=3.9pt,width=4pt]}},
  refend/.style={font=\footnotesize\sffamily,anchor=east},
  shadecut/.style={pattern={Lines[angle=56,distance=3pt,line width=.4pt]},pattern color=hi},
  backbrace/.style={decorate,decoration={brace,mirror,amplitude=3pt},draw=graphite,line width=.54pt},
  figdot/.style={circle,fill=graphite,inner sep=0pt,minimum size=3.5pt},
  ring/.style={circle,draw=graphite,line width=.65pt,fill=white,inner sep=0pt,minimum size=4.4pt}
}

\newenvironment{wholeplate}[2]{%
  \clearpage\thispagestyle{plain}\pdfbookmark[0]{#1}{#2}%
  \noindent\begin{minipage}{\linewidth}\centering\captionsetup{type=figure}%
}{\end{minipage}\par\clearpage}
\newcommand{\tickref}[2]{\hyperref[#1]{#2}}

\definecolor{second}{gray}{0.355}
\definecolor{pale}{gray}{0.94}
\definecolor{midfill}{gray}{0.84}
\colorlet{recoveryline}{lo}
\colorlet{kept}{ink}
\colorlet{outside}{second}
\colorlet{keptfill}{midfill}
\colorlet{outfill}{pale}

\providecommand{\keepspace}[1]{\par
  \vskip 0pt plus #1\baselineskip
  \penalty-200
  \vskip 0pt plus -#1\baselineskip
  \vskip #1\baselineskip
  \penalty9999
  \vskip -#1\baselineskip
  \nobreak}
\providecommand{\sect}[2]{\keepspace{5}\subsection{#1}\label{#2}}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\providecommand{\pic}[1]{\begin{tikzpicture}[x=1pt,y=1pt,>=Stealth, every node/.style={font=\small,inner sep=1.5pt,text=ink},arr/.style={->,line width=.75pt,draw=graphite},ln/.style={draw=hair,line width=.45pt},lab/.style={font=\footnotesize\sffamily,text=graytext},tagx/.style={font=\footnotesize\sffamily\bfseries,text=ink},#1]}
\providecommand{\stoppic}{\end{tikzpicture}}
\providecommand{\art}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\refstepcounter{figure}\label{#1}%
#2\par\vspace{3pt}
\begin{minipage}{.962\linewidth}\small\color{graytext}\textbf{\color{ink}Figure \thefigure.}\ #3\end{minipage}
\end{minipage}\par\medskip}
\providecommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\providecommand{\ceil}[1]{\left\lceil #1\right\rceil}

\providecommand{\dd}{\,\mathrm d}
\providecommand{\R}{\mathbb R}
\providecommand{\Q}{\mathbb Q}
\providecommand{\Z}{\mathbb Z}

\providecommand{\F}{\mathbb F}

\providecommand{\ind}{\mathbf1}
\providecommand{\HH}{\mathsf H}
\providecommand{\JJ}{\mathsf J}
\providecommand{\PP}{\mathsf P}

\providecommand{\BB}{\mathcal B}

\providecommand{\GG}{\mathcal G}

\DeclareMathOperator{\dist}{dist}

\providecommand{\sign}{\operatorname{sgn}}

\newcommand{\division}[2]{%
  \clearpage\bookmarksetup{startatroot}%
  \refstepcounter{part}\label{part:#1}%
  \addcontentsline{toc}{part}{Part \thepart.\space #2}%
  \fancyhead[R]{\small\color{graytext}Part~\thepart}%
  \thispagestyle{plain}%
  \noindent{\large\bfseries Part \thepart.\quad #2\par}\nobreak}
\newcommand{\appline}{\par\addvspace{.74em}\noindent\textbf{Appendices}\par\nobreak\vskip.25em}
\makeatletter
\renewcommand*\toclevel@part{0}
\renewcommand*\toclevel@section{2}
\renewcommand*\toclevel@subsection{3}
\renewcommand*\l@part[2]{\par\addvspace{.8em}\noindent
  {\bfseries #1\hfill{\hypersetup{linkcolor=links}#2}}\par\nobreak}
\renewcommand*\l@section[2]{\vskip.10em\@dottedtocline{1}{1em}{2.1em}{#1}{{\hypersetup{linkcolor=links}#2}}}
\newcommand{\compactcontents}{\@starttoc{toc}}
\newcommand{\topicline}[3]{%
  \par\addvspace{.52em}\noindent
  {\color{links!55!black}\sffamily\bfseries\hyperref[#1]{\color{links!55!black}#3}}%
  \hfill{\small\color{graytext}%
    \ifnum\getrefnumber{#1}=\getrefnumber{#2}\relax
      \S\,\ref*{#1}%
    \else\S\S\,\ref*{#1}--\ref*{#2}\fi}\par\nobreak\vskip.12em}
\newcommand{\proofgroup}[3]{%
  \addtocontents{toc}{\protect\topicline{#1}{#2}{#3}}%
  \edef\topicdest{\getrefbykeydefault{#1}{anchor}{}}%
  \ifx\topicdest\empty\else\bookmark[level=1,dest=\topicdest]{#3}\fi}
\newcommand{\lookup}[2]{%
  \par\vskip.12em\@dottedtocline{1}{1em}{0em}%
    {\hyperref[#1]{#2}}{\hypersetup{linkcolor=links}\pageref{#1}}}
\makeatother
\newcommand{\usepage}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\RHmaptitle}{From the tensor price theorems to the Riemann hypothesis}
\newcommand{\ATGmaptitle}{Construction of the tensor prices}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{A proof of the Riemann hypothesis with an elementary treatment of arithmetic tensor geometry}{title}
\begin{center}
{\Large\bfseries A proof of the Riemann hypothesis\\[3pt]
with an elementary treatment of arithmetic tensor geometry\par}
\vspace{.85em}
{\large Siyuan Zhuang\par}
\end{center}

\begin{quotation}\small
\noindent\textsc{Abstract.}\enspace
We give a streamlined proof of the Riemann hypothesis using a simplified
form of OpenAI's arithmetic tensor geometry. Our aim is to explain how
the cost of recovering integers constrains the distribution of primes
and to provide an elementary introduction to the tensor geometry itself.
The argument is largely elementary and self-contained apart from the
prime number theorem and standard results in analysis and zeta function theory.
\end{quotation}

\par\bigskip
\pdfbookmark[1]{Reader's guide}{guide}
\noindent{\large\bfseries Reader's guide}\hfill
  \hyperref[toc:main]{Contents on p.~\pageref*{toc:main}}\par\medskip
\noindent
Part~\ref{part:arithmetic} proves the Riemann hypothesis (RH).
Part~\ref{part:foundations} develops the arithmetic tensor geometry (ATG)
needed for the proof.

\newcommand{\readingpath}[2]{%
  \par\bigskip\noindent{\bfseries #1}\hfill
  \hyperref[#2]{Figure~\ref*{#2} on p.~\pageref*{#2}}\par\nobreak
  \smallskip\noindent\ignorespaces}
\readingpath{To follow the proof of RH without prior knowledge of ATG}{fig:proofmap}
Read Section~\ref{sec:series-start} with Figure~\ref{fig:proofmap} at hand.
Take \hyperref[th:prefix]{Theorem~\ref*{th:prefix}} on \usepage{th:prefix}
and \hyperref[th:rough]{Theorem~\ref*{th:rough}} on \usepage{th:rough}
as given, along with the shared-letter formula \eqref{eq:finlabels} deduced from
Theorem~\ref{th:prefix} in Section~\ref{sec:letter-proof}. This suffices for Part~\ref{part:arithmetic}.

Sections~\ref{sec:observations}--\ref{sec:construction} construct integers
from inputs held at the origin. Other sites hold partial records.
How much does it cost to supply each integer at its designated site?
In Section~\ref{sec:sharing} we recover independent bits on a restricted
set of inputs. This forces the cost to be nearly that of direct transmission.
In Sections~\mbox{\ref{sec:wire-sums}--\ref{sec:auxiliary-account}},
divisibility reduces the upper bound on the cost by a multiple of a
weighted sum over primes. Section~\ref{sec:bounds} combines the two
bounds to estimate the sum.

To see why the estimate implies RH, go straight to Theorem~\ref{th:sample}
and Sections~\ref{sec:mellin}--\ref{sec:landau}.

\readingpath{To see how the proof uses ATG}{fig:dag}
If you know ATG, start with Figure~\ref{fig:dag}.
Follow the red links to two steps that require \emph{the same price} over \(\Q\).
On \usepage{use:combine} we can decompose one integer array differently
at each prime and add the savings, yet \ATGback{combine}{count the size once}.
On \usepage{use:reduce} we \ATGback{reduce}{reduce modulo two}
without increasing the price, provided the resulting array is nonzero.

Follow one integer from Section~\ref{sec:construction} to the binary
reading in Section~\ref{sec:lower} and the divisibility argument in
Section~\ref{sec:k9-input}. Appendix~\ref{sec:from-atg} derives the price
bounds from OpenAI's adelic comparison and reduction lemma.

\readingpath{To learn the tensor geometry itself}{fig:priceproof}
Start with the definitions in Section~\ref{sec:pair-bounds} and the bound
\eqref{eq:rsum}. In Figure~\ref{fig:priceproof}, take the four-site obstruction
(Theorem~\ref{th:side-obstruction}) as given. Sections~\mbox{\ref{sec:comparisons}--\ref{sec:distances}}
construct the Euclidean plane and Section~\ref{sec:height-proof} proves the price bounds.
Return to Section~\ref{sec:four-proof} for the counting argument.

You can skip the prime estimates. Two arguments from Part~\ref{part:arithmetic} recur.
Section~\ref{sec:quadratic-form} applies the power estimates of
Section~\ref{sec:wire-sums} to an unknown norm.
Section~\ref{sec:letter-proof} uses the ordered readings of
Section~\ref{sec:equation} to price a shared letter.

\par\bigskip\noindent{\small
The \hyperref[sec:use-atg]{\ATGword} notes link to the rules they use (index on \usepage{sec:use-atg}).
Beside Theorems~\ref{th:prefix} and~\ref{th:rough}, the red names link to the
proofs in Appendix~\ref{sec:from-atg} and the blue page numbers to applications.}

\clearpage
\thispagestyle{plain}
\pdfbookmark[0]{Contents}{contents}
\phantomsection\label{toc:main}
\noindent{\Large\bfseries Contents}\par
\begingroup
\hypersetup{linktoc=all,linkcolor=black}
\compactcontents
\par\addvspace{.74em}\noindent\textbf{Proof diagrams and reference material}\par\nobreak\vskip.25em
\lookup{fig:proofmap}{Figure~\ref*{fig:proofmap}.\quad\ \ The two bounds on integer recovery}
\lookup{fig:dag}{Figure~\ref*{fig:dag}.\quad \RHmaptitle}
\lookup{fig:priceproof}{Figure~\ref*{fig:priceproof}.\quad \ATGmaptitle}
\lookup{sec:use-atg}{Uses of arithmetic tensor geometry, indexed by rule}
\lookup{refs:page}{References}
\lookup{notation:first}{Notation for prime sums, records and binary digits}
\lookup{notation:second}{Notation for tensors, prices and coefficient arrays}
\endgroup

\division{arithmetic}{The Riemann hypothesis from the cost of recovering integers}
\proofgroup{sec:series-start}{sec:zeros}{Prime sums and the zeros of the zeta function}
\section{Integer recovery and a weighted prime sum}\label{sec:series-start}
Let \(\zeta\) be the meromorphic continuation of \(\sum_{n\ge1}n^{-z}\) from \(\Re z>1\).
\begin{theorem}\label{th:rh}
If \(\zeta(\rho)=0\) and \(0<\Re\rho<1\), then \(\Re\rho=1/2\).
\end{theorem}
Put \(c=\log2\) and \(w_p=(\log p)/p\) for primes \(p\), using natural logarithms.
For \(X>0\) write
\begin{equation}\label{eq:triangle}
 S_X(u)=\sum_{X<pu<2X}w_p,\qquad
 G(X)=\int_1^2 S_X(u)\frac{\dd u}{u^2}=\sum_p w_pK(p/X).
\end{equation}
For \(t=p/X\), the reciprocal \(1/u\) ranges over \(I\cap tI\) up to endpoints,
where \(I=[1/2,1]\). Thus \(K(t)=|I\cap tI|=\max\{0,\min\{t-1/2,1-t/2\}\}\).
\begin{theorem}\label{th:sample}
As \(X\to\infty\) through real values,
\begin{equation}\label{eq:bill}
                         G(X)\le\frac c2+O\left(\frac{(\log X)^{5/2}}{\sqrt X}\right).
\end{equation}
\end{theorem}
Section~\ref{sec:zeros} deduces Theorem~\ref{th:rh} from this bound.
We price the same integers in two ways, following the two-interval
argument communicated by James Leng~\cite{leng} and presented in~\cite{two}.

\subsection{Tensor prices and reduction modulo two}\label{sec:pair-bounds}
A tensor is a finite array with indices placed at sites in the plane.
Group the indices at each site of a finite set \(S\) into a tuple,
using a singleton at unused sites. These sets form the \emph{format}.
A \emph{restriction} \(X\le_*Y\) uses one matrix \(M_v\) per site, giving
\(X_j=\sum_i Y_i\prod_{v\in S}(M_v)_{j_v,i_v}\).
Each \(M_v\) acts only on \(i_v\). The local maps \(e_i\mapsto e_i\otimes e_i\)
and \(e_i\mapsto1\) copy and erase an index at its site.

Products multiply entries and pair indices at each site.
Write \(A^n=A^{\otimes n}\), with unit \(1\).
For \(S\ne\varnothing\) and \(q\ge1\), \(D_S(q)=\sum_{i=1}^q\bigotimes_{x\in S}e_i^x\)
shares one letter among all sites of \(S\). On two sites this is a
\emph{wire}. A price assigns a number to each nonzero tensor.
If wires supply \(X\) by local maps, their total price must cover its price.

\begin{theorem}[Prices before and after reduction]\label{th:prefix}
There are nonnegative prices \(\HH\) on nonzero rational tensors
and \(\JJ\) on nonzero tensors over \(\F_2\). For either price \(F\),
\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{rule:product}\leavevmode\ATGpoint{rule:product}Prices add on products. A local map cannot raise price when its output is nonzero.
\newline\phantomsection\label{rule:wire}\ATGpoint{rule:wire}A \(q\)-letter wire of length \(d\) costs \(d\log q\).
\item\label{rule:convexity}\leavevmode\ATGpoint{rule:convexity}Price is invariant under common translations and jointly convex
in the positions of the indices of a fixed tensor.
\item For nonzero \(A,B\) of the same format on \(S\), if \(A+B\ne0\),
\begin{equation}\label{eq:binsum}\ATGpoint{eq:binsum}
 F(A+B)\le\max\{F(A),F(B)\}+F(D_S(2)).
\end{equation}
\end{enumerate}
For any rational array \(U\) with odd denominators, reduce the entries
modulo two, retaining all index labels. Then
\begin{equation}\label{eq:reduction}\ATGpoint{eq:reduction}
               \ATGtext{\JJ(\bar U)\le\HH(U)}\qquad(\bar U\ne0).
\end{equation}
\end{theorem}

\subsection{The records and their receivers}\label{sec:assignment}
For each assignment \(i\) in a finite nonempty set \(E\), let \(f_v(i)\) be its record
at each site \(v\ne O\) in \(S\). The centred table~\cite[Definition~4.1]{dedekind} is
\begin{equation}\label{eq:record-tensor}
 T=\sum_{i\in E}e_i^O\otimes\bigotimes_{v\in S\setminus\{O\}}e_{f_v(i)}^v,\qquad O=(0,0).
\end{equation}
The origin records \(i\), so all entries are zero or one.
A site \emph{holds} a signal if its record determines it. Appending the signal
there preserves price by local maps in both directions. Convexity gives
the same conclusion throughout the holders' convex hull.

To send a \(q\)-valued record \(x\) from \(u\) to \(v\), multiply by a wire
with letter \(a\). At \(u\) apply \(e_x\otimes e_a\mapsto\ind_{x=a}e_x\).
Exactly one \(a\) survives, appending \(x\) at \(v\).
The increase in price is at most \(|u-v|\log q\).

For large \(X\) take the largest integer \(J\ge1\) for which
\begin{equation}\label{eq:start-binary}
                 m=2^J,\qquad m^2J^3\le X .
\end{equation}
Then \(X<4m^2(J+1)^3\). We will have \(n\) parallel calculations,
called lanes. In each lane \(\nu\) the assignment determines an integer
\(y_\nu\) of at most \(N+O(J)\) bits, with \(N\asymp mJ\).
Its receiver is \(b_\nu D\), where \(D=(1,0)\) and \(1/5\le b_\nu\le1/2\).
Write \(T^y\) for \(T\) with just these integers added at their receivers.

For the prime tests, \(T^+\) also records at \(P_+=V_*D\) the sum of
the labels in each group \(\iota\) modulo \(Q_\iota\). Price \(T\) over \(\Q\) and \(T^+\) over \(\F_2\).
Deduct the wire cost \(\BB\) of these sums and divide by the total receiver distance.
\begin{equation}\label{eq:price-question}
 \BB=V_*\sum_\iota\log Q_\iota,\qquad B_0=\sum_\nu b_\nu,\qquad
 \Delta_T=\frac{\JJ(T^+)-\HH(T)-\BB}{B_0}.
\end{equation}

\subsection{The two bounds on the same table}\label{sec:bounds}
Sections~\ref{sec:observations}--\ref{sec:construction} construct \(T\)
from \(J\) alone, before choosing the distant interval or the coefficient
array. On a subset of assignments each position \(m\le j<N\) supplies
one independent bit per lane. Reading these bits gives the lower bound.
Divisibility at the primes lowers the upper bound for the same \(\Delta_T\).
\begin{proposition}[Binary recovery]\label{prop:assembly}
For any prices satisfying Theorem~\ref{th:prefix}(i)--(iii) and all sufficiently large \(J\),
\begin{equation}\label{eq:k8-digitresult}
                         (N-m)c-O(1)\le\Delta_T .
\end{equation}
\end{proposition}
\begin{proposition}[Divisibility of coefficients]\label{prop:table-upper}
Fix the pair from Theorem~\ref{th:rough}. For all sufficiently large \(X\), with \(J\) as in \eqref{eq:start-binary},
\begin{equation}\label{eq:table-upper}
               \Delta_T\le Nc-2mG(X)+O(J+m^2J^4/X).
\end{equation}
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{th:sample}]
Use the pair in Theorem~\ref{th:rough} for both bounds. Its \(\HH\) applies both to the
\ATGback{combine}{sum over primes} in \eqref{eq:rsum}
and to \mbox{\ATGback{reduce}{reduction modulo two}} in \eqref{eq:reduction}.
Relative to sending \(N\) bits per lane, the saving per unit distance satisfies
\[
  2mG(X)-O(J+m^2J^4/X)\le Nc-\Delta_T\le mc+O(1).
\]
Divide by \(2m\). The two errors \(J/m\) and \(mJ^4/X\) balance
at \(X\asymp m^2J^3\) as in \eqref{eq:start-binary}, giving \eqref{eq:bill}
since \(J\asymp\log X\).
\end{proof}

\clearpage\thispagestyle{plain}
\art{fig:proofmap}{\pic{%
  title/.style={font=\normalsize\sffamily\bfseries},
  ft/.style={font=\small\sffamily},ff/.style={font=\footnotesize\sffamily},
  role/.style={font=\small\sffamily\bfseries},
  fresh/.style={fill=links!7,inner xsep=6pt,inner ysep=3pt,text=links,font=\small\sffamily},
  wire/.style={draw=graphite,line width=.82pt},
  tip/.style={-{Stealth[length=3.6pt,width=3.4pt]}}}
\node[title] at(219,567){Whole integers at their receivers\quad \S\S\ref{sec:observations}--\ref{sec:local}};
\node[ft] at(219,546){In \(T\), the origin holds all inputs and other sites hold partial records. \(T^+\) adds the blue entries.};
\node[role] at(37,523){Sender};
\node[role] at(204,523){\(M^2\) lanes, \(M\) at each receiver};
\node[role] at(383,523){Auxiliary site};
\node[ft] at(37,503){inputs \(\mapsto (y_\nu)_\nu\)};
\foreach \x/\t/\u/\w in {142/{y_M}/{y_{M+1}}/{y_{2M-1}},265/{y_0}/{y_1}/{y_{M-1}}}{
 \fill[links](\x-55,493)rectangle(\x-31,512);
 \fill[links!9](\x-30,493)rectangle(\x+3,512);
 \fill[links!9](\x+4,493)rectangle(\x+19,512);
 \fill[links!9](\x+20,493)rectangle(\x+56,512);
 \node[text=white]at(\x-43,502.5){\(\t\)};
 \node[text=links]at(\x-13.5,502.5){\(\u\)};
 \node[text=links]at(\x+11.5,502.5){\(\cdots\)};
 \node[text=links]at(\x+38,502.5){\(\w\)};
 \draw[links!65,thin](\x,493)--(\x,481);
}
\node[fresh] at(383,503){label sum mod \(Q_\iota\)};
\draw[wire] (37,481)--(142,481) (265,481)--(319,481) (328,481)--(383,481);
\draw[wire](317,477)--(322,485) (326,477)--(331,485);
\fill[ink](37,481)circle(2.5pt);
\node[fill=white,inner xsep=3pt,text=links] at(80,481){\(\cdots\)};
\foreach \x in {142,265,383}{\fill[links](\x,481)circle(2.65pt);}
\draw[links,-{Stealth[length=5.2pt,width=5.2pt]},line width=1pt](265,481)--(147,481);
\node[ft,text=links,fill=white,inner xsep=4pt]at(205,481){copy \(y_0\) at no cost};
\node at(37,467){\(O=(0,0)\)};
\node at(142,467){\(b_M D\)};
\node at(265,467){\(b_0 D\)};
\node at(383,467){\(P_+=V_*D\)};
\draw[ln](0,454)--(438,454);
\node[title] at(219,437){\hyperref[sec:use-atg]{\ATGtext{Arithmetic tensor geometry (ATG)}}\qquad Theorems~\ref{th:prefix} and~\ref{th:rough}};
\node[ft] at(219,417){Each table is a tensor with one index per site. Local linear maps cannot increase its price.};
\draw[ln](143,403)--(143,345) (286,403)--(286,345);
\node[role] at(69,396){\ATGback{width}{One shared bit} \eqref{eq:finlabels}};
\draw[draw=recoveryink,line width=.95pt](31,373)--(107,373);
\foreach \x in {31,107}{\fill[recoveryink](\x,373)circle(2.2pt);}
\node[anchor=east]at(27,373){\(O\)};
\node[anchor=west]at(111,373){\(b_\nu D\)};
\node[fill=white,inner xsep=5pt]at(69,373){\(b_\nu\)};
\node[ft]at(69,351){Price \(=b_\nu c\),\quad \(c=\log2\)};
\node[role]at(214.5,396){\ATGback{reduce}{Reduction mod \(2\)}};
\node[ft] at(178,373){\(A\) over \(\Z\)};
\draw[arr](201,373)--(224,373);
\node[ft] at(250,373){\(\bar A\) over \(\F_2\)};
\node at(214.5,351){\(\JJ(\bar A)\le\HH(A)\ \ (\bar A\ne0)\)};
\node[role]at(361,396){\ATGback{combine}{One coefficient array \(B\)}};
\foreach \x/\t in {315/{d_{p_1}},345/{d_{p_2}},405/{d_{p_r}}}{
  \draw[growthink,tip,line width=.6pt](361,388)--(\x,380);
  \node at(\x,372){\(\t\)};}
\node at(375,372){\(\cdots\)};
\node at(361,349){\(\textstyle\sum_p d_p\le\lambda\log\|B\|_1\)\ \eqref{eq:rsum}};
\draw[ln](0,331)--(438,331);
\draw[ln](219,320)--(219,207);
\node[role,text=recoveryink] at(105,312){Binary recovery\quad \S\ref{sec:sharing}};
\node[role,text=growthink] at(332,312){Prime tests\quad \S\S\ref{sec:heights}--\ref{sec:auxiliary-account}};
\fill[black!6] (7,272)rectangle (57,293);
\node at(32,282.5){\(0,\ldots,m{-}1\)};
\foreach \i/\lab in {0/{s_{m,\nu}},1/{s_{m+1,\nu}},2/{\cdots},3/{s_{N-1,\nu}}}{
 \pgfmathsetmacro{\x}{59+\i*36}
 \fill[recoveryink!15](\x,272)rectangle ++(35,21);
 \node at(\x+17.5,282.5){\(\lab\)};}
\draw[graphite](58,269)--(58,296);
\node[ff]at(32,259){reserved};
\node[ff,text=recoveryink]at(130,259){\(N-m\) independent choices};
\node[ft]at(105,237){For lane \(M\), earlier choices and records};
\node[ft]at(105,222){give \(s_{j,M}\) from the integer sum \(\textcolor{links}{y_M+y_0}\).};
\node[ft]at(105,201){Leading cost per lane \(\ (N-m)b_\nu c\)};
\node at(332,287){\([Y^e](y_\nu-Y)^d=(-1)^e\binom de y_\nu^{\textcolor{growthink}{d-e}}\quad(0\le e\le d)\)};
\node[ft]at(332,267){Size and prime tests both count \(d-e\) powers.};
\node[ft]at(332,246){Mean deduction from the near rows};
\node[text=growthink]at(332,223){\(\displaystyle \int_1^2 mS_X(u)\,\frac{2\,\mathrm du}{u^2}=2mG(X)\)};
\node[ft]at(332,199){Distant rows let us recover all of \(y_\nu\).};
\draw[recovery](105,189)--(105,168);
\draw[growth,tip](332,189)--(332,168);
\node[font=\normalsize] at(219,148){\(\displaystyle
 \textcolor{recoveryink}{(N-m)c-O(1)}
 \ \le\ \underbrace{\frac{\JJ(T^+)-\HH(T)-\BB}{\sum_\nu b_\nu}}_{\Delta_T}
 \ \le\ \textcolor{growthink}{Nc-2mG(X)+O(J)}\)};
\draw[ln](0,110)--(438,110);
\begin{scope}[shift={(6,22)}]
 \fill[growthink!16](24,0)--(78,54)--(186,0)--cycle;
 \draw[ln](0,0)--(199,0);
 \draw[growthink,line width=1pt](5,0)--(24,0)--(78,54)--(186,0)--(197,0);
 \draw[graphite,dashed](78,0)--(78,54);
 \node[below]at(24,0){\(1/2\)};
 \node[below]at(78,0){\(1\)};
 \node[below]at(186,0){\(2\)};
 \node[ft]at(78,71){\(K(1)=1/2\)};
 \node[ft]at(177,31){\(p/X\)};
\end{scope}
\node[ft]at(328,95){Cancel \(Nc\) and divide by \(2m\).};
\node at(328,74){\(\displaystyle G(X)=\sum_p w_p K(p/X)\le c/2+O(J/m)\)};
\node at(328,51){\(X\asymp m^2J^3\ \Rightarrow\ J/m=O\bigl(X^{-1/2}(\log X)^{5/2}\bigr)\)};
\node[ft]at(299,29){Mellin transform, Landau's};
\node[ft]at(299,14){theorem and the functional equation};
\draw[arr](383,21.5)--(396,21.5);
\node[role]at(417,21.5){RH\ \S\ref{sec:zeros}};
\stoppic}{Each lane supplies one integer. Distances along \(D=(1,0)\) are schematic.
In \(T^+\), both \(O\) and \(b_0D\) hold \(y_0\), so it can be copied anywhere between them
at no cost. The inner products \(s_{j,\nu}\) vary independently on a restricted set of inputs.
Both bounds use the same prices \(\HH\) over \(\Q\) and \(\JJ\) over \(\F_2\). The allowance \(\BB\)
covers the label sums. Each \(d_p\) combines a price change and divisibility at \(p\)
for the same \(B\) and \(\lambda>0\). Here \(\int_1^2\dd u/u^2=1/2\) and \(m^2J^4/X\le J\).}
\clearpage

\section{Dilation of powers and the zeros of the zeta function}\label{sec:zeros}
\subsection{The measure of the near interval}\label{sec:scales}
Each output \(y\) gives several rows with distinct variables \(Y_i\).
A row has coefficients
\[
 [Y_i^e](y-Y_i)^d=(-1)^e\binom de y^{d-e}\qquad(0\le e\le d).
\]
Raising \(\alpha,\beta\) by \(h\) in the score \(\alpha d-\beta e\)
adds \(h(d-e)\), one increment per surviving factor of \(y\).
The near rows sample \(1\le u\le2\). We will justify a deduction
of \(mS_X(u)\) per factor simultaneously at all primes.

Represent a power at \(aD\) by \(F(s)=as+h\), with intercept
\(h\) giving the score per degree up to a common scale. At a fixed site
products add intercepts (Lemma~\ref{lem:taps}). Taking \(p\)-th powers sends
\begin{equation}\label{eq:dilate}
            F(s)\longmapsto as+ph=pF(s/p).
\end{equation}
For \(x/2\le p\le x\) prime, the ideal near scale \(x/p\) thus reaches \(x\).
Section~\ref{sec:adjacent-powers} controls rounding to the near grid. The congruence \((y-Y)^p+Y^p\equiv y\bmod p\)
lets the near rows supply the distant ones. We take \(x\ge A>4X\)
and only need the ordinary prime number theorem on this second interval.

For fixed \(1\le a<b\le2\), the prime number theorem~\cite{pnt} counts
\((1/a-1/b+o(1))x/\log x\) primes in \([x/b,x/a]\).
Each has \(\log p=\log x+O(1)\). Hence
\[
 \lim_{x\to\infty}\frac1x\sum_{x/b\le p\le x/a}\log p
 =\frac1a-\frac1b=\int_a^b\frac{\dd u}{u^2}.
\]
For fixed \(X\), \(S_X\) is a step function on \([1,2]\) with finitely many jumps.
A fixed endpoint contributes at most \(O((\log x)/x)\). Hence
\begin{equation}\label{eq:frequency}
 \lim_{x\to\infty}
 \frac{\sum_{x/2\le p\le x}(\log p)S_X(x/p)}
      {\sum_{x/2\le p\le x}\log p}=2G(X).
\end{equation}
Thus the sampled scales have limiting density \(2/u^2\) before rounding.
For the proof we only need the denominator bound \eqref{eq:far-funds}.
Section~\ref{sec:area} derives the weight independently from wire prices.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(440,120);
\fill[lo!9](196,12)rectangle(266,106);
\foreach \x in {126,196,266,406} \draw[guide](\x,16)--(\x,103);
\foreach \x/\t in {126/{1/2},196/{3/4},266/{1},406/{3/2}} \node at(\x,113){\(\t\)};
\node[fe,fs]at(96,113){\(v=1/u\)};
\node[fe,fs]at(96,91){\(I\)};
\node[fe,fs]at(96,72){\(tI\)};
\node[fe,fs]at(96,43){Near scale \(u\)};
\node[fe,fs]at(96,17){Distant prime \(p\)};
\draw[graphite,line width=2.1pt] (126,91)--(266,91) (196,72)--(406,72);
\draw[lo,line width=3pt] (196,91)--(266,91) (196,72)--(266,72);
\draw[guide](110,56)--(422,56);
\draw[lo,line width=.6pt](196,81)--(266,81);
\foreach \x/\u/\p in {126/2/{x/2},196/{4/3}/{3x/4},266/1/x}{
 \node[fill=white,inner xsep=2pt,inner ysep=1pt]at(\x,43){\(\u\)};
 \node[fill=white,inner xsep=2pt,inner ysep=1pt]at(\x,17){\(\p\)};}
\draw[hi,{Stealth[length=3.4pt]}-{Stealth[length=3.4pt]},line width=.72pt](210,43)--(258,43);
\draw[hi,{Stealth[length=3.4pt]}-{Stealth[length=3.4pt]},line width=.72pt](214,17)--(258,17);
\node[fi,text=lo]at(347,90){\(K(3/2)=1/4\)};
\node[fi]at(347,43){\(1\le u<4/3\)};
\node[fi]at(347,17){\(3x/4<p\le x\)};
\end{tikzpicture}
\caption{All rows use the same horizontal coordinate \(v\).
For a near prime with ratio \(t=3/2\) the overlap has length \(1/4\).
Distant primes with \(u=x/p\) in the corresponding range have
total logarithmic weight \(x/4+o(x)\). Endpoints have zero limiting weight.}
\label{fig:scale}
\end{figure}

\subsection{The Mellin transform of an overlap}\label{sec:mellin}
For \(I=[1/2,1]\), scaling gives \(K(t)=tK(1/t)\). The dilation
\(D_tg(v)=t^{-1/2}g(v/t)\) preserves the \(L^2(0,\infty)\) norm and
\(t^{-1/2}K(t)=\langle\ind_I,D_t\ind_I\rangle\).
Put \(M_I(z)=\int_I v^{z-1}\dd v=(1-2^{-z})/z\), extended at zero.
Insert \(K(t)=\int_I\ind_I(v/t)\dd v\) in the Mellin integral.
With \(w=v/t\) the domain becomes \(I\times I\), giving for all \(z\in\mathbb C\)
\begin{equation}\label{eq:reflect}
 \int_0^\infty K(t)t^{z-2}\dd t
  =\int_I v^{z-1}\dd v\int_I w^{-z}\dd w= M_I(z)M_I(1-z).
\end{equation}
On \(\Re z=1/2\) this is \(|M_I(z)|^2\). Neither numerator vanishes in
\(0<\Re z<1\). The overlap gives the reflection, while balancing the costs in
\eqref{eq:table-upper} gives the error in \eqref{eq:bill}.

\subsection{The one-sided estimate and Landau's argument}\label{sec:landau}
\begin{proof}[Deduction of Theorem~\ref{th:rh} from Theorem~\ref{th:sample}]
By \eqref{eq:reflect} with \(z=1+s\),
\begin{equation}\label{eq:mellin}
 a(s)=\int_0^\infty K(t)t^{s-1}\dd t
 = M_I(1+s)M_I(-s)=\frac{(2^s-1)(1-2^{-1-s})}{s(1+s)} .
\end{equation}
Here \(a(0)=c/2\). Put \(G_*(X)=\sum_{n\ge2}\Lambda(n)K(n/X)/n\),
where \(\Lambda(p^j)=\log p\) for \(j\ge1\) and \(\Lambda=0\) elsewhere.
Since \(K(t)\le t\) for \(t>0\),
\(0\le X(G_*(X)-G(X))\le\sum_{p^j\le2X,\,j\ge2}\log p\).
The squares contribute \(O(\sqrt X)\) by summing
\(\sum_{n<p\le2n}\log p\le\log\binom{2n}{n}\le n\log4\) over dyadic \(n\).
For \(j\ge3\) there are \(O(X^{1/3})\) bases and \(O(\log X)\) exponents,
giving \(O(X^{1/3}\log^2 X)=O(\sqrt X)\).
The Dirichlet series below converges absolutely for \(\Re s>0\). Since \(K(n/X)=0\)
for \(n\ge2\) and \(X<1\), substitution \(t=n/X\) and the Euler product give
\begin{equation}\label{eq:prime-transform}
 \int_1^\infty G_*(X)X^{-s}\frac{\dd X}{X}
 =a(s)\sum_{n\ge2}\frac{\Lambda(n)}{n^{1+s}}
 =-a(s)\frac{\zeta'(1+s)}{\zeta(1+s)} .
\end{equation}
By \eqref{eq:bill} and local boundedness of the finite sums, choose \(C\) so that
\(f(X)=c/2+C(1+\log^3 X)/\sqrt X-G_*(X)\ge0\) for all \(X\ge1\).
With \(z=s+1/2\), the transform of \(f\) is
\[
 \frac{c}{2s}+C\left(\frac1z+\frac6{z^4}\right)
                       +a(s)\frac{\zeta'(1+s)}{\zeta(1+s)} .
\]
Integration by parts gives \(\int_0^\infty t^j e^{-zt}\,\dd t=j!/z^{j+1}\)
for \(\Re z>0\). Since \(\zeta'(1+s)/\zeta(1+s)=-1/s+O(1)\)
and \(a(0)=c/2\), the poles at zero cancel.
For \(0<r<1\), pairing terms gives
\((1-2^{1-r})\zeta(r)=\sum_{k\ge1}((2k-1)^{-r}-(2k)^{-r})>0\)
by locally normal convergence for \(\Re r>0\) and continuation from \(\Re r>1\).
Thus the transform extends holomorphically near each real \(s>-1/2\).

Apply Landau's argument~\cite[\S15.1]{mv}. If the abscissa of convergence
\(\sigma_c>-1/2\), choose \(h>0\) so the continuation is holomorphic
in the disc of radius \(4h\) about \(\sigma_c\). At \(s_0=\sigma_c+h\), convergence
at \(s_0-h/2\) allows differentiation under the integral for each fixed order.
At \(s_0-2h\) the Taylor terms are
\[
       \int_1^\infty f(X)X^{-s_0}
          \frac{(2h\log X)^j}{j!}\,\frac{\dd X}{X},\qquad j\ge0.
\]
These terms are nonnegative with finite sum. Monotone convergence
gives convergence at \(\sigma_c-h\), a contradiction. By domination on compacta the integral
is holomorphic on \(\Re s>-1/2\), where it agrees with the meromorphic formula by uniqueness. A zero of \(\zeta(1+s)\) of multiplicity \(r\) in \(-1/2<\Re s<0\)
would give a pole of residue \(r a(s)\ne0\). The functional equation~\cite{dlmf}
excludes zeros in the other half of the strip.
\end{proof}

\proofgroup{sec:observations}{sec:local}{The binary construction of the integer records}
\section{A common table for the two bounds}\label{sec:observations}
From the same integer we must recover independent bits and obtain a
sum of terms accessible at the sites used in each prime test, up to
an error of high order. We specify the two tasks before constructing
the integer.

\subsection{The integers and their receivers}\label{sec:block}\label{sec:k8-digit}
With \(m=2^J\) as in \eqref{eq:start-binary}, use the binary positions
\(m\le j<N\), where \(N\asymp mJ\) is even and will be fixed in \eqref{eq:allocation}.
The positions below \(m\) allow for the order of divisibility we need.
Number the lanes of a square array in row order.
\begin{equation}\label{eq:axis-sites}
  M=m^{121},\qquad n=M^2,\qquad \nu=aM+b,\qquad 0\le a,b<M,\qquad D=(1,0).
\end{equation}
The receiver for lane \(\nu\) is \(b_\nu D\), where
\begin{equation}\label{eq:receiver}
 \chi_\nu=2^{a/M},\qquad d_*=\tfrac12-2/m,\qquad
 b_\nu=(d_*-1/m)/\chi_\nu,\qquad B_0=\sum_\nu b_\nu .
\end{equation}
Thus \(1/5\le b_\nu\le1/2\) for large \(m\) and \(B_0\asymp n\).
As \(a\) increases, \(b_{aM+b}\) decreases. In \(T^+\) the receiver for \(iM+b\)
can therefore copy each \(y_{aM+b}\), \(a\le i\), along its segment
from \(O\). The factor \(1/\chi_\nu\) also scales the cost of the prime
tests. The choice of \(d_*\) comes from the primes in \([x/2,x]\).
We require the entire integer, including the pieces in Section~\ref{sec:word-records}.

\subsection{Label sums and their allowance}\label{sec:record-target}
A label is an independently chosen integer attached to a bit reading.
For group \(\iota\) at position \(j\) put
\begin{equation}\label{eq:aux-sites}
 V_*=m^{24},\qquad P_+=V_*D,\qquad
 Q_\iota=\begin{cases}2&2j<N,\\m^2&2j\ge N.\end{cases}
\end{equation}
Every label in this group ranges over \([0,Q_\iota)\cap\Z\).
Each label is held at the origin and at its own list of sites in Section~\ref{sec:filter}. At \(P_+\), \(T^+\) adds just the sum
of the labels of each group modulo \(Q_\iota\). Their full wire price is the allowance in \eqref{eq:price-question}. In the lower bound we first read
the sums, then the independent choices left after fixing them.

\subsection{Equal sums on opposite rays}\label{sec:rays}

We retain all records. As in Section~\ref{sec:assignment}, we may append
a function of a local record or copy a signal along a segment
between two holders. Iterating gives copies in their convex hull.

For the third operation take two lists of signals in a finite abelian
group \(G\) on a line through \(v\). Suppose that for every assignment
\begin{equation}\label{eq:ray-identity}
 z=\sum_i x_i=\sum_j y_j ,
 \qquad
 \begin{array}{ll}
 x_i&\text{held on the closed left ray from }v,\\
 y_j&\text{held on the closed right ray from }v.
 \end{array}
\end{equation}
Then we may append \(z\) at \(v\). Either list may include terms held at
\(v\) itself. Section~\ref{sub:digitcopy} proves that all three operations preserve price.

\subsection{Divisibility in arrays of polynomial coefficients}\label{sub:guide}

We replace multiplication by an integer \(x\) by two shifts on a padded array.
One application of the error operator may give entries prime to \(p\).
After \(p\) applications every entry is divisible by \(p\).
Write \(v_p(a)\) for the exponent of \(p\) in \(a\in\Z\setminus\{0\}\).

\phantomsection\label{sec:projection}\label{sec:prime-columns}\head{Pascal's rule at a prime}
For an integer \(x\) put
\[
          A(i,j)=[Y^j](x-Y)^i=(-1)^j\binom ij x^{i-j}
                   \qquad(0\le j\le i),
\]
with zero elsewhere. For a prime \(p\), set \(A_p(pi,pj)=A(i,j)\)
and fill all intervening places with zeros. On this array let \(W\)
read the next column \(i+1\) and \(Z\) the preceding row \(j-1\),
reading zero at a negative row. The shifts commute. Pascal's rule gives
\begin{equation}\label{eq:projection}
                    (W^p+Z^p)A_p=x A_p .
\end{equation}
Indeed multiplying by \(x-Y\) adds a column step of length \(p\),
and multiplying by \(Y\) takes a row step of length \(p\).
To see the effect of three successive shifts, take \(p=3\) and \(x=5\) in Figure~\ref{fig:pascal}.

\begin{lemma}\label{lem:projection}
For \(U=x-W-Z\), \(n\ge0\), and any integer polynomial \(F\)
in the shifts,
\begin{equation}\label{eq:valuation}
                     p^{\floor{n/p}}\mid F U^n A_p
                            \quad\text{entrywise}.
\end{equation}
\end{lemma}
\begin{proof}
Modulo \(p\), \(U^p=x-W^p-Z^p\) by the binomial theorem and
\(x^p\equiv x\). Hence \(U^p A_p=pG A_p\) for an integer polynomial
\(G\) in the shifts. Commutation lets us use this for every block
of \(p\) factors. The equality \(W^p+Z^p=x\) here holds on the
padded array and its shifts. At column zero, row \(p\), the two
terms give \(-1\) and \(1\). Dropping the source entry at \((p,p)\)
before the shifts would change their sum.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[atg]
\path[use as bounding box] (0,0)rectangle(438,138);
\node[fs]at(96,131){Padded coefficients for $p=3$, $x=5$};
\node[fs]at(336,131){Coefficients of $(5-W-Z)^3$};
\foreach \offset in {0,238}{
  \begin{scope}[shift={(\offset+43,93)}]
    \foreach \a in {0,...,3}{
      \ifnum\offset=0\relax
        \node[fmath] at(36*\a,15){$\the\numexpr\a+3\relax$};
        \node[fmath]at(-28,-19*\a){$\the\numexpr3-\a\relax$};
      \else
        \node[fmath]at(36*\a,15){$\a$};\node[fmath]at(-28,-19*\a){$\a$};
      \fi
    }
    \foreach \a/\b in {0/0,3/0,0/3}
      \filldraw[fill=hi!12,draw=hi,line width=.72pt,rounded corners=1.8pt]
        (36*\a-13,-19*\b-7.6)rectangle(36*\a+13,-19*\b+7.6);
    \draw[hi,dash pattern=on 2pt off 2pt,line width=.68pt]
       (126,8)--(126,-9.5)--(90,-9.5)--(90,-28.5)--(54,-28.5)--(54,-47.5)--(18,-47.5)--(18,-66)--(-14,-66);
    \ifnum\offset=0\relax
       \foreach \a in {0,...,3}{\foreach \b in {0,...,3}{
         \pgfmathtruncatemacro{\flag}{mod(\a,3)+mod(\b,3)}
         \ifnum\flag>0\relax \node[fmath,text=graphite!68] at(36*\a,-19*\b){$0$};\fi
       }}
       \node at(0,0){$-1$};\node at(108,0){$-10$};
       \node at(0,-57){$5$};\node[text=graphite] at(108,-57){$25$};
       \draw[axis](133,0)--(133,-49) node[below=3pt]{$Z$};
       \draw[axis](1,25)--(107,25)node[right=3pt]{$W$};
    \else
       \foreach \a/\b/\v in {0/0/125,1/0/-75,2/0/15,3/0/-1,0/1/-75,1/1/30,2/1/-3,0/2/15,1/2/-3,0/3/-1}{
          \node at(36*\a,-19*\b){$\v$};
       }
       \node[fmath]at(-31,15){$b\backslash a$};
       \node[fmath,ft]at(62,-52){$a+b\le3$};
    \fi
  \end{scope}
}
\node at(216,70){\large $\times$};
\node at(219,10){$\big((5-W-Z)^3 A_3\big)(3,3)
   =\underbrace{125(-1)}_{(0,0)}+\underbrace{(-1)(-10)}_{(3,0)}
     +\underbrace{(-1)5}_{(0,3)}=-120$};
\end{tikzpicture}\par\vspace{4pt}
\caption{To read the entry at $(3,3)$, multiply each coefficient of $W^a Z^b$ on the right by
$A_3(3+a,3-b)$ at the corresponding position on the left, then sum.
The staircase bounds the shifts with $a+b\le3$. Only the three framed pairs contribute.
The entry $25$ would require six steps.}\label{fig:pascal}
\end{figure}
\head{The weight per power}
On one padded row in one copy, \(r\) factors of \(U^m\) act as \(U^{mr}\).
The guaranteed log divisibility per factor tends to
\(\lim_{r\to\infty}\floor{mr/p}(\log p)/r=m w_p\), even for \(p>m\).
Order \(m\) requires at least \(m\) error factors per monomial.
Form blocks of \(p\) equal errors separately for each row and copy.
Section~\ref{sec:finite-tags} extends the weight rule to new variables.

\section{Integer contributions from products of bits}\label{sec:construction}
The available products of bits depend on the slope \(z\).
We want one integer \(y_\nu\) that works for every slope. Put \(P_z=(1,z)\). If \(O\) and
\(X\) hold a value and \(X\cdot P_z\ge1\), copy it along \(OX\)
to \(X/(X\cdot P_z)\). These copies lie on the line through \(D\)
perpendicular to \(P_z\). A common sum read at \(D\) can then be
copied to \(b_\nu D\).

\subsection{Differences of adjacent sums}\label{sec:word-records}
Fix a lane and suppress its index. Cut the slope range at
\(z_0<\dots<z_f\) into \(I_\ell=[z_{\ell-1},z_\ell]\) and the exteriors
\(I_0=(-\infty,z_0]\), \(I_{f+1}=[z_f,\infty)\).
Choose a positive \(\Lambda_j\mid2^j\), writing \(\Lambda=\Lambda_j\)
when the position \(j\) is fixed.
On each inner interval take products \(xy\) of bits and sum them as integers.
For each pair choose an integer \(\GG\) with two requirements.
We must read \(\GG-\Lambda_j xy\) modulo \(2\Lambda_j\) for binary recovery
and obtain \(\GG\) up to errors of order \(m\) for the prime test.
This order counts error factors as in Lemma~\ref{lem:projection}. Put
\[
 \mathcal Q_{j\ell}=\sum xy,\qquad
 \GG_{j\ell}=\sum\GG,\qquad
 \mathcal C_{j\ell}=\GG_{j\ell}-\Lambda_j\mathcal Q_{j\ell}.
\]
Use one free bit \(q_{*,j}\) per position and lane on both exteriors,
with \(\mathcal Q_{j\ell}=q_{*,j}\),
\(\GG_{j\ell}=\Lambda_j q_{*,j}\) and \(\mathcal C_{j\ell}=0\).
Sum over positions on this common grid.
\begin{equation}\label{eq:selected-sums}
 a_j=2^j/\Lambda_j,\qquad G_\ell=\sum_{m\le j<N}a_j\GG_{j\ell},
 \qquad G_0=G_{f+1}=\mathcal E=\sum_{m\le j<N}2^j q_{*,j}.
\end{equation}
Since \(a_j(\GG_{j\ell}-\mathcal C_{j\ell})=2^j\mathcal Q_{j\ell}\), to read the parity
of \(\mathcal Q_{j\ell}\) we need the correction \(\mathcal C_{j\ell}\) only modulo \(2^{j+1}/a_j=2\Lambda_j\).
Write \(\partial_i F=F_i-F_{i+1}\).
At each boundary choose \(R_i\) freely and determine \(S_i\) by
\begin{equation}\label{eq:delta-read}
 R_i-S_i=\partial_iG\quad(0\le i\le f),\qquad
 \text{so}\quad\sum_{i\ge\ell}(R_i-S_i)=G_\ell-\mathcal E .
\end{equation}
Define \(y_\nu\) by the first sum. Telescoping gives the second on any \(I_\ell\) (Figure~\ref{fig:boundary}).
\begin{equation}\label{eq:full-poly}
             y_\nu=\mathcal E+\sum_i R_i
                  =\sum_{i<\ell} R_i+G_\ell+\sum_{i\ge\ell}S_i .
\end{equation}
\par\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,117);
\node[fs]at(95,110){The four expressions in \eqref{eq:full-poly}};
\node[fs]at(327,110){One change of interval};
\draw[rule](203,5)--(203,114);
\begin{scope}[shift={(40,86)}]
\foreach \x in {0,...,3}{
 \node[fmath]at(-24,-23*\x){$\ell=\x$};
 \filldraw[draw=lo,fill=lo!8,rounded corners=1.4pt,line width=.65pt]
   (31*\x-8.7,-23*\x-8)rectangle(31*\x+8.7,-23*\x+8);
 \foreach \d in {14.7,46.5,78.3} \node[text=graphite]at(\d,-23*\x){$+$};
 \node at(113,-23*\x){$=$};\node at(131,-23*\x){$15$};
}
\foreach \r/\s/\v in {0/0/4,0/1/7,0/2/2,0/3/2,
  1/0/2,1/1/9,1/2/2,1/3/2,
  2/0/2,2/1/8,2/2/3,2/3/2,
  3/0/2,3/1/8,3/2/1,3/3/4}
 \node at(31*\s,-23*\r){$\v$};
\draw[hi,line width=.74pt,rounded corners=2pt] (20,-12) rectangle (73,-57);
\end{scope}
\begin{scope}[shift={(327,0)}]
 \node at (-51,88){$G_1+S_1$};\node at(51,88){$R_1+G_2$};
 \node at (0,88){$=$};
 \node at(-51,70){$\textcolor{lo}{9}+2$};\node at(51,70){$8+\textcolor{lo}{3}$};
 \node at(0,70){$=$};
 \foreach \y/\a/\b/\w/\p/\q in {40/9/2/144/lo/graphite,17/8/3/128/graphite/lo}{
  \fill[\p!13](-88,\y-8)rectangle(-88+\w,\y+8);
  \fill[\q!13](-88+\w,\y-8)rectangle(88,\y+8);
  \draw[\p,line width=.6pt](-88,\y-8)rectangle(-88+\w,\y+8);
  \draw[\q,line width=.6pt](-88+\w,\y-8)rectangle(88,\y+8);
  \node at(-88+.5*\w,\y){$\a$};\node at(.5*\w,\y){$\b$};
 }
 \draw[hi,line width=.79pt,<-](40,4)--(56,4);
\end{scope}
\end{tikzpicture}
\caption{An example of \eqref{eq:delta-read} with \(\mathcal E=4\),
\(R=(2,8,1)\) and \(S=(7,2,2)\). The small boxes select $G_\ell$. Take the first $\ell$ terms of $R$
to the left and the remaining terms of $S$ to the right.
The large frame encloses the only two terms that change from $\ell=1$ to $\ell=2$.
Both bars have length $11$ because $G_1-G_2=R_1-S_1=6$.}
\label{fig:boundary}
\end{figure}
\keepspace{6}
\phantomsection\label{par:cut-plane}\head{The two sites of a cut}
Place \(R_i,S_i\) at distance \(L\) from \(2D\)
along \(\pm Y_{z_i}\), respectively, with \(Y_{z_i}=(-z_i,1)\).
Both sites satisfy \(X\cdot P_{z_i}=2\) for every \(L\). For \(z\in I_\ell\),
the sign of \(Y_{z_i}\cdot P_z=z-z_i\) gives \(X\cdot P_z\ge2\)
for the pieces in \eqref{eq:full-poly}, \(R_i\) for \(i<\ell\)
and \(S_i\) for \(i\ge\ell\).

\par\keepspace{11}
For \(T\), sending one bit to each site from \(O\) costs the sum of
the distances in units of \(\log 2\).
When pricing \(T^+\), earlier choices fix \(R_i-S_i\), so either piece
determines the other. The price now depends on the triangle.
For a finite nonempty set \(S\), write \(W(S)\) for half the perimeter
of its convex hull, counting a segment twice and a point as zero.
Section~\ref{sec:letter-proof} derives the following formula from
Theorem~\ref{th:prefix}(i)--(iii) alone. For the pair in Appendix~\ref{sec:from-atg}
it follows from the direct sum rule.
\begin{equation}\label{eq:finlabels}\ATGpoint{eq:finlabels}
            F(D_S(q))=W(S)\log q .
\end{equation}
Figure~\ref{fig:placement} compares the two charges for \(q=2\).
\begin{figure}[!htbp]\centering
\pic{dim/.style={font=\small\sffamily},leg/.style={draw=ink,line width=.92pt},
  cutedge/.style={draw=accent,line width=1.35pt}}
\coordinate (oo) at (13,41);
\coordinate (up) at (41.5,79);
\coordinate (lo) at (41.5,3);
\draw[leg] (up)--(oo)--(lo);
\draw[cutedge](up)--(lo);
\draw[graphite,dashed,line width=.5pt](oo)--(37.5,41);\draw[graphite,line width=.5pt](37.5,41)--(41.5,41);
\draw[graphite,line width=.45pt](37.5,41)--(37.5,45)--(41.5,45);
\foreach \p in {oo,up,lo}{\fill[ink](\p) circle(2.05pt);}
\node[anchor=east] at (11,41){\(O\)};
\node at (18,63){\(r_L\)};
\node at (18,19){\(r_L\)};
\node[text=accent]at(50,60){\(L\)};
\node[text=accent]at(50,22){\(L\)};
\node[anchor=west]at(45,79){\(R_i\) at \((2,L)\)};
\node[anchor=west]at(45,3){\(S_i\) at \((2,-L)\)};
\node[anchor=west]at(45,41){\(2D\)};
\node at(105,41){\(z_i=0\)};
\draw[ln](137,0)--(137,82);
\begin{scope}[shift={(150,0)}]
\node[dim,anchor=west]at(0,74){Separate};
\node[dim,anchor=west]at(0,48){Shared};
\fill[graphite!13](62,66)rectangle(282,82);
\draw[ink,thin](62,66)rectangle(282,82) (172,66)--(172,82);
\node at(117,74){\(r_L\)};
\node at(227,74){\(r_L\)};
\fill[graphite!13](62,40)rectangle(172,56);
\fill[accent!14](172,40)rectangle(260,56);
\draw[ink,thin](62,40)rectangle(260,56) (172,40)--(172,56);
\draw[growthink,densely dashed,line width=.56pt](282,66)--(282,53);
\draw[growthink,line width=.85pt](260,53)--(260,43) (260,48)--(282,48) (282,53)--(282,43);
\node at(117,48){\(r_L\)};
\node[text=accent]at(216,48){\(L\)};
\draw[growthink,line width=.70pt](271,48)--(271,14)--(257,14);
\node[anchor=west]at(0,14){\(r_L=\sqrt{L^2+4}\)};
\node[dim,text=growthink,anchor=east]at(253,14){Excess \(r_L-L=4/(r_L+L)\xrightarrow{L\to\infty}0\)};
\end{scope}
\stoppic
\caption{The boundary \(z_i=0\). At left the triangle is drawn with \(L=8/3\). At right the two bars compare independent transmissions with a shared bit, in units of \(c\). Their difference tends to zero as \(L\) increases.}
\label{fig:placement}
\end{figure}

On the horizontal line, sites at \(a,b\ge2\) would leave an excess
\(a+b-\max(a,b)\ge2\). Equation~\eqref{eq:splitcost} treats all slopes
and the unequal ranges. Section~\ref{sec:lower} reads the sum of the \(R_i\)
over all boundaries and selected lanes modulo successive powers of two.
Only after recovering all raw bits do we read the individual \(R_i\).

\subsection{Two expansions after translation}\label{sec:factorization}
For direct multiplication, Section~\ref{sec:filter} places both
bits at one site of projection above \(3/2\) throughout the interval.
In this case set \(\GG=\Lambda xy\).
For every other pair let \(A\) now denote the label of the
first bit, \(0\le A<Q=Q_\iota\) as in \eqref{eq:aux-sites}.
Take \(r\ge m\) rows and a power of two \(\Gamma\ge2\) with
\(Q\mid\Gamma\) and \(\Gamma^r\mid2^j\). Put
\begin{equation}\label{eq:pad}
              L_x=\Gamma x+A,\qquad \Lambda=\Gamma^r .
\end{equation}
A cut \(s_1-d_1=L_xy\) gives \((s_1-Ay)-d_1=\Gamma xy\).
At a prime we will use \(L_x=B+C+V\), where \(V\) counts as
one error. Then \((s_1-By)-(d_1+Cy)=Vy\). To reach order \(m\)
we need the corresponding calculation on powers.

Start with \(s_0=d_0=y\). For \(1\le i\le r\) cut
\begin{equation}\label{eq:digit-convolution}
 s_i-d_i=-\sum_{k<i}\binom ik(-L_x)^{i-k}s_k
\end{equation}
using one integer on each side. Choose \(s_i\) freely.
The previous rows and \(L_x\) fix the difference. For example \(s_2-d_2=2L_xs_1-L_x^2y\). Set \(v=T-L_x\) in the
formal variable \(T\). Extend \(\mathcal L(T^i)=s_i\) linearly
through degree \(r\), giving
\begin{equation}\label{eq:row-table}
 d_i=\mathcal L(v^i),\qquad c_i(t)=\mathcal L((v+t)^i).
\end{equation}
For \(L_x=B+C+V\) and \(1\le i\le r\) use the two expressions
\begin{equation}\label{eq:row-translations}
 \sum_{k\le i}\binom ik(-B)^{i-k}s_k
 -\sum_{0<k<i}\binom ik V^{i-k}c_k(C)
 =c_i(C)+V^iy,\qquad
 c_i(C)=\sum_{k\le i}\binom ik C^{i-k}d_k .
\end{equation}
Indeed \(T-B=v+C+V\), and the omitted \(k=0\) term is \(V^iy\).
Modulo \(V^i\) it vanishes. Knowing each earlier \(c_k(C)\) modulo \(V^k\)
suffices since it is multiplied by \(V^{i-k}\).
For the binary calculation use \(B=A,\ C=0,\ V=\Gamma x\),
so the same two sums agree modulo \(\Gamma^i\).

\head{The size of a translated product}
For \(m\le i\le r\) the prime calculation can use \(s_i\) with
fixed coefficients and \(d_i\) with coefficients depending on \(x,A\).
At \(j=m\), \(2\mid\Gamma,\ r\ge m,\ \Gamma^r\mid2^m\)
force \(\Gamma=2,\ r=m\). The choice \(\GG=s_m-d_m\)
then uses only the two degree-\(m\) entries.

In \eqref{eq:selected-sums} each translated product is multiplied by \(2^j/\Lambda\).
Near \(N\), a correction exponentially larger than \(\Lambda\) would exhaust the \(O(J)\) extra bits permitted by the size bound.
Yet the row cuts in Section~\ref{sec:clock} allow
\(s_i=(\Gamma H^{14})^i/H^{13}\), where \(H=m^{10^6}\).
Take \(x=1,\ A=y=0\), with \(s_{m-1}\) equal to this value
and all other first pieces zero. For \(r=m\), \eqref{eq:digit-convolution}
gives
\[
       (s_m-d_m)/\Gamma^m=mH^{14m-27}.
\]
Increasing \(\Gamma\) alone leaves this ratio unchanged.

\head{Cancellation at both bit values}
For the late positions we will keep the first \(m\) powers of the
label, starting at degree zero. The discarded terms will then each
contain at least \(m\) factors of the small label in place of
row variables. To remove the intermediate powers \(1,\ldots,m-1\)
of \(v\) as well, we want the polynomial at \(0\) and at \(\Gamma\)
to be constant through degree \(2m-2\). The binomial expansion
below achieves this in degree \(4m-3\). Use the following parameters,
where \(h_0\) is the largest retained label degree.
\begin{equation}\label{eq:allocation}
 \begin{array}{c|ccc}
   &r&\Gamma&h_0\\ \hline
 2j<N&m&2&0\\
 2j\ge N&4m-3&H^{128}&m-1
 \end{array}
 \qquad 2^{N/2}=H^{128(4m-3)} .
\end{equation}
Then \(64m\le N<2^{36}m\lgz m\), and \(\Lambda\) is \(2^m\)
or \(2^{N/2}\) respectively.

Use the part of \((T+(\Gamma-T))^r\) containing the high
powers of \(T\) \cite[Lemma~19.3]{dedekind}. Expand again to
allow up to \(h_0\) factors of the label, writing
\begin{equation}\label{eq:shifted-output}
 f(T)=\sum_{k=m+h_0}^r\binom rk T^k(\Gamma-T)^{r-k},\qquad
 p(u)=\left.(f(u+z)\bmod z^{h_0+1})\right|_{z=A}.
\end{equation}
Retain the high powers of \(v\) on the other side as well.
\begin{equation}\label{eq:row-G}
 p(\Gamma x+v)=\sum_i p_i v^i,\qquad
 \GG=\mathcal L\Big(f(T)-\sum_{i\ge m} p_i v^i\Big).
\end{equation}
For \(2j<N\), \(p(u)=u^m\), giving \(s_m-d_m\).
Figure~\ref{fig:cutoff} shows the two cutoffs for \(m=4\).
For \(2j\ge N\), \(f(\Gamma x+u)-\Lambda x\) is divisible by \(u^{2m-1}\).
Indeed at zero each retained term contains \(T^{2m-1}\).
At \(\Gamma\) each term omitted from the full sum \(\Gamma^r\)
contains \((\Gamma-T)^{2m-1}\).
Only powers of \(v+z\) of degree at least \(2m-1\) remain
besides the constant. Truncation in \(z\) thus leaves no terms
of degrees 1 to \(m-1\) in \(v\).
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,146);
\draw[rule](210,0)--(210,146);
\node[fs]at(101,140){Splitting the binomial sum};
\node at(101,117){\(\displaystyle \Gamma^{13}=\sum_{k=0}^{13}\binom{13}k T^k(\Gamma-T)^{13-k}\)};
\begin{scope}[shift={(3,83)}]
 \foreach \j in {0,...,13}{
 \ifnum\j<7
  \fill[hi!11](14*\j,0)rectangle++(13.5,17);
 \else
  \fill[lo!15](14*\j,0)rectangle++(13.5,17);
 \fi
 \node[fmath]at(14*\j+6.8,8.5){\(\j\)};
 }
 \draw[graphite,line width=.72pt](97.7,-3)--(97.7,20);
 \node[fmath,text=hi]at(49,-17){\(\displaystyle\frac{\Gamma^{13}-f(T)}{(\Gamma-T)^7}\in\Z[T]\)};
 \node[fmath,text=lo]at(147,-17){\(\displaystyle\frac{f(T)}{T^7}\in\Z[T]\)};
\end{scope}
\node at(102,32){\(f(\Gamma x+v+z)-\Gamma^{13}x\)};
\node[fi]at(102,13){Every term has total degree at least \(7\).};
\node[fs]at(327,140){Discard label degrees \(a\ge4\)};
\begin{scope}[shift={(243,20)},x=13pt,y=13pt]
 \fill[graphite!7](-.5,3.5) rectangle(7.5,7.5);
 \fill[lo!9](3.5,-.5)rectangle(7.5,3.5);
 \foreach \j in {0,...,8}{
  \draw[graphite!27,line width=.3pt](\j-.5,-.5)--(\j-.5,7.5) (-.5,\j-.5)--(7.5,\j-.5);}
 \foreach \i in {0,...,7}{
  \node[fmath]at(\i,-1.13){\(\i\)};
  \node[fmath]at(-1.05,\i){\(\i\)};
  \foreach \a in {0,...,7}{
   \ifnum\numexpr\i+\a\relax>6
    \ifnum\numexpr\i+\a\relax<14
     \ifnum\a>3 \node[ring,draw=graphite!62,minimum size=3.9pt]at(\i,\a){};
     \else \node[figdot,fill=lo,minimum size=4.1pt]at(\i,\a){};\fi
    \fi
   \fi
  }
 }
 \draw[lo,line width=.8pt](-.5,3.5)--(7.5,3.5);
 \draw[hi,line width=.8pt](4,3)circle[radius=4.5pt];
 \node[fmath]at(-1.1,8.02){\(a\)};
 \node[fmath]at(8.04,-1.13){\(i\)};
 \node[fmath,fill=white,inner sep=1.4pt]at(1.5,1.55){\(i+a\le6\)};
 \draw[hi,line width=.5pt](4.25,3.23)--(4.5,3.5)--(4.5,5.5)--(8.2,5.5);
 \node[ft,text=hi]at(8.45,5.5){\(v^4z^3\)};
 \node[fi,ft]at(8.45,4.03){first retained\\power of \(v\)};
 \node[fi,ft]at(8.45,1.53){\(\textcolor{lo}{\bullet}\)\quad retained\\[3pt]\(\circ\)\quad discarded};
\end{scope}
\end{tikzpicture}
\caption{The late formula with \(m=4\), \(r=13\). The grid plots the terms
\(v^iz^a\) of the difference on the left, restricted to \(0\le i,a\le7\).
Below the horizontal line, \(a\le3\) forces \(i\ge4\) for every nonzero
term. At \(x=0\) the marked term gives \(p_4=\binom{13}{7}\binom73\Gamma^6 A^3\).}
\label{fig:cutoff}
\end{figure}

In both cases \(p_0=\Lambda x\) and \(2\Lambda\mid p_i\Gamma^i\)
for \(0<i<m\). For \(2j<N\) this uses the evenness of \(\binom mi\)
by \(J\) squarings modulo two.
Since \(\Gamma x+v=T-A\), we have
\(\mathcal L(p(T-A))=\Lambda xy+\sum_{k>0}p_k d_k\).
Substitution in \eqref{eq:row-G} gives
\begin{equation}\label{eq:row-bit}
 \GG-\Lambda xy=\mathcal L(f(T)-p(T-A))+\sum_{0<i<m}p_i d_i .
\end{equation}
The first term uses only \(A\) and the \(s_i\).
For the second, \(d_i\bmod\Gamma^i\) will suffice modulo \(2\Lambda\).

For this late cutoff the degree \(4m-3\) is necessary.
If \(p(\Gamma x+v)-\Lambda x\) is divisible by \(v^m\) for
both bits \(x\) and \(m^2\) labels, the coefficients below degree \(m\) in \(v\)
vanish even before substituting \(z=A\), by interpolation in \(z\).
Each power \((v+z)^k\) with \(k\le2m-2\) has a surviving term
of total degree \(k\). Thus \(f\) and \(\Lambda-f\) must have
zeros of order \(2m-1\) at zero and \(\Gamma\) respectively.
Hence \(f'\ne0\) has two zeros of order at least \(2m-2\),
giving \(\deg f\ge4m-3\).

\subsection{Slope intervals and sites for the input bits}\label{sec:angles}

In each part of the slope range we arrange the input bits in
columns with two sides. A \emph{packet} contains \(n\) independent bits,
one per lane. In one column pair every packet on one side with
every packet on the other. For a fixed lane the sum of the matching
products is the product of the two column totals,
\[
             \sum_{P,P'} x_P y_{P'}=\Big(\sum_P x_P\Big)\Big(\sum_{P'}y_{P'}\Big).
\]
Here \(x_P,y_{P'}\) belong to the same lane. Summing over columns gives
the inner product modulo two that we want to recover.
The products in \eqref{eq:q-product} mix lanes. After differencing in \eqref{eq:one-product},
every nonmatching product involves at least one higher lane.
Section~\ref{sec:row-cost} makes the parity agree across parts by restricting assignments.

Use a common grid for all positions. Only the coordinates are
shared. Each position has its own free bits, labels and row pieces.
Set
\begin{equation}\label{eq:precision}
             T_0=m^2,\qquad k=v=64J,\qquad \delta=m^{-6}.
\end{equation}
Here \(T_0\) cuts off large slopes, \(k\) counts columns, and \(2v\)
is the length of a side's grid. With \(H=m^{10^6}\) use
\begin{equation}\label{eq:binary-room}
 h=m^{-1400},\qquad \Delta_0=H^{-6},\qquad
 \rho=m^{-100},\qquad \Delta_0\ll h\ll\rho\ll\delta.
\end{equation}
\head{The slope intervals}
Around a slope \(t\), use the orthogonal vectors
\[
    F=\frac{(1,t)}{1+t^2},\qquad G=\frac{(-t,1)}{1+t^2},
    \qquad |F|=|G|=c_t,\qquad G_s=sG\quad(s=\pm1).
\]
On a closed interval of midpoint \(t\) we require
\[
  (|t|+3v)|z-t|/(1+t^2)<1/100 .
\]
This keeps the projections of \(F\) near one and
\(vG\) near zero on \(P_z\). To cover \([-T_0,T_0]\)
use \([0,1]\) and consecutive dyadic intervals \([b,2b]\) from
\(1\) to \(T_0\), reflected also about zero.
Divide each into \(\ceil{10^4(2+v/b)}\) equal parts
using \(b=1\) on \([0,1]\). The bound follows from
\(b\le t\le2b\) on a positive dyadic interval and directly on
\([0,1]\). There are \(O(J)\) parts since \(\sum_{i\ge0}2^{-i}=2\).
Each of the original intervals has length at least one and
contains at most \(m^2\) parts.
Subdivide each part into equal intervals \(I=[l,u]\), rounding
its length divided by \(h\) up to get the number. Since each part
has length at least \(h\), the new lengths lie in \([h/2,h]\).
List the fine endpoints in order \(z_0=-T_0<\cdots<z_f=T_0\).
Record \(q_*\) at \(O\) and both sites \((0,\pm2/T_0)\).
On each exterior interval the site with the sign of \(z\)
projects to \(2|z|/T_0\ge2\).
Place the two pieces of each cut at
\begin{equation}\label{eq:interval-sites}
 B_i^\pm(L)=2D\pm L Y_{z_i}/|Y_{z_i}|,
\end{equation}
with \(L=H\) at every boundary.

\head{The input holders}
In each part tile \([-v-st,v-st]\) by cells \([p-h,p]\)
on side \(s\). Since \(D-pG_s=F-(p+st)G_s\), both sides use
the symmetric coordinate \(p+st\) from \(-v\) to \(v\).
Each of the \(n_c=2v/h\) cells has \(k\) packets,
one per column. Three holders common to them are
\begin{equation}\label{eq:packet}
   \{O,\mathsf L_{p-h},\mathsf R_p\},\qquad
   \mathsf L_a=H^8(-D+(a+\Delta_0)G_s),\quad
   \mathsf R_b=H^8(D-(b-\Delta_0)G_s).
\end{equation}
On \(n_s(x)=(x,tx+s(1+t^2))\) we have
\(D\cdot n_s(x)=x,\ G_s\cdot n_s(x)=1\).
Thus the maximum of the three projections vanishes for
\(p-h+\Delta_0\le x\le p-\Delta_0\) and is at least \(H^2\)
outside the cell. A sufficient test for \(B\) to lie in this triangle is
\[
 -H^8(h-2\Delta_0)/2\le B\cdot n_s(x)\le0
                   \qquad(p-h\le x\le p).
\]
Indeed, in the coordinates \((-B\cdot n_s(p-h),-B\cdot n_s(p))\)
the test gives the square \([0,S_h/2]^2\), with \(S_h=H^8h-2H^2\),
since the projection is affine in \(x\).
The tips have coordinates \((-H^2,S_h+H^2)\) and its reverse.
Their segment crosses each positive axis at \(S_h\), so the
triangle with \(O\) contains the square, as in Figure~\ref{fig:holders}.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box] (0,0)rectangle(438,152);
\draw[rule](217,3)--(217,149);
\node[fs]at(102,145){Largest projection in the cell};
\node[fs]at(329,145){Convex hull of the three holders};
\begin{scope}[shift={(45,49)}]
  \fill[lo!7](0,0)rectangle(126,65);
  \draw[axis](-35,0)--(160,0)node[right=1pt]{$\omega$};
  \draw[guide](-15.75,0)--(-15.75,38)(141.75,0)--(141.75,38);
  \draw[rule](0,0)--(0,69)(126,0)--(126,69);
  \draw[guide](-15.75,15.75)--(141.75,15.75);
  \draw[hi,line width=1.16pt](-31,31)--(0,0)(126,0)--(157,31);
  \draw[lo,line width=1.45pt](0,0)--(126,0);
  \node[figdot,fill=hi] at(-15.75,15.75){};
  \node[figdot,fill=hi] at(141.75,15.75){};
  \node at(-16,49){$\mathsf L_{p-h}$};\node at(142,49){$\mathsf R_p$};
  \node[fmath]at(-15.75,-10){$-\varepsilon$};\node[fmath]at(1,-10){$0$};
  \node[fmath]at(124,-10){$1$};\node[fmath]at(147,-10){$1+\varepsilon$};
  \node[fill=white,inner sep=1.6pt]at(63,15.75){$\varepsilon$};
  \node[text=lo]at(63,39){$O$ gives $0$};
  \draw[line width=.5pt,graphite]( -15.75,60)--++(0,5)--(141.75,65)--++(0,-5);
  \node[fi,fill=white,inner xsep=3pt]at(63,65){$p-h\le x\le p$};
  \node at(63,-34){$\max\{0,-\omega,\omega-1\}$};
\end{scope}
\begin{scope}[shift={(274,28)}]
 \fill[graphite!6](0,0)--(-11,99)--(99,-11)--cycle;
 \filldraw[fill=lo!15,draw=lo,line width=.88pt](0,0)rectangle(44,44);
 \draw[axis](-20,0)--(125,0)node[right=2pt]{$\xi$};
 \draw[axis](0,-17)--(0,107)node[right=3pt]{$\upsilon$};
 \draw[line width=.84pt,graphite](0,0)--(-11,99)--(99,-11)--cycle;
 \foreach \x/\y in {-11/99,99/-11,0/0} \node[figdot]at(\x,\y){};
 \node[figdot,fill=lo]at(44,44){};
 \node[fmath,fe]at(-14,96){$\mathsf L_{p-h}$};
 \node[fmath,ft]at(103,-12){$\mathsf R_p$};
 \node[fe]at(-4,-8){$O$};
 \node[fmath,ft] at(3,92){$1$};\node[fmath] at(90,8){$1$};
 \node[fmath]at(44,-15){$1/2$};\node[fmath,fe]at(-11,44){$1/2$};
 \node[fi,text=lo]at(22,21){$[0,\tfrac12]^2$};
 \node at(78,74){$\xi+\upsilon=1$};
 \draw[graphite,line width=.48pt](66,67)--(56,32);
\end{scope}
\end{tikzpicture}
\caption{Two tests from \eqref{eq:packet}. Divide projections by $S_h$, put
$\varepsilon=H^2/S_h$ and $\omega=(x-p+h-\Delta_0)/(h-2\Delta_0)$.
The left plot shows where the largest projection is zero.
On the right $(\xi,\upsilon)=-(B\cdot n_s(p-h),B\cdot n_s(p))/S_h$.
The square fits in the triangle because its far corner lies on the segment
between the tips. Both panels enlarge $\varepsilon$ to $1/8$.}
\label{fig:holders}
\end{figure}

\head{The lists for a column}
To multiply all opposite pairs in a column we give its packets
additional holders. On side \(\sigma=\pm1\) start with the list
\(C=\{O,V_\sigma,\delta G_\sigma\}\), \(V_\sigma=6(2F-vG_\sigma)\).
At each symmetric boundary \(x=-v,-v+h,\ldots,v\) make two copies of
the current list, adding respectively
\(\widehat R_x=\mathsf R_{x-\sigma t}\) and
\(\widehat L_x=\mathsf L_{x-\sigma t}\). Finish the first list
and continue with the second. A list finished at \(x>-v\) holds
the packet for \([x-h,x]\), including the copies at
\(O,\widehat L_{x-h},\widehat R_x\) in \eqref{eq:packet}.
The first and last lists hold two further independent packets,
one on the list finished at \(-v\), one on the list left after \(v\).

\subsection{A common list of horizontal scales}\label{sec:filter}
Use every pair of opposite packets in a column. Give the packets
of each cell its symmetric upper end, and both outside packets
the coordinate \(-v\). For coordinates \(\tau,\tau'\) on sides
\(\sigma,-\sigma\), choose between two calculations.

\head{Direct multiplication}
If \(\tau+\tau'<\delta\), both holder hulls contain
\(B_*=2F+(\tau'-\tau)G_\sigma\).
Indeed \(-2v\le\tau'-\tau\le2v\) and \(\tau'-\tau<\delta-2\tau\).
Except on the last list the upper level \(\delta-2\tau\) at \(2F\)
is reached by \(2H^{-8}\widehat R_\tau+(\delta-2\Delta_0)G_\sigma\),
a convex combination with \(\delta G_\sigma,O\) since
\(\delta H^{-8}\le\Delta_0\).
The first list needs only nonnegative levels, with \(V_\sigma/6\)
below. All later lists contain \(\widehat L_{-v}\), the last
also \(\widehat L_v\). They reach below \(-2v\) and above \(2v\),
respectively, since
\[
 \tfrac23 V_\sigma+6H^{-8}\widehat L_{\pm v}
    =2F+((-4\pm6)v+6\Delta_0)G_\sigma .
\]
On the other side both \(\tau'-\tau\) and \(G_\sigma\) reverse sign.
Thus we can copy the two bits to \(B_*\) and take \(\GG=\Lambda xy\).
Throughout the part the angular bound gives
\(B_*\cdot P_z=2+(2t+\sigma(\tau'-\tau))(z-t)/(1+t^2)>1.98\).

\head{Polynomial translation}
If \(\tau+\tau'\ge\delta\), both packets belong to cells.
Let \(p\ge q\) be their actual upper ends, in decreasing order,
and \(s\) the side of \(p\), taking \(s=+1\) in a tie.
The two shifts cancel, so \(p+q=\tau+\tau'\ge\delta\) and
\(D\cdot n_s(p)=p\ge\delta/2\).
Let \(z\) be the midpoint of a fine interval and \(g_z=G_s\cdot P_z\).
We choose the line carrying \(s_i,d_i\) by two projections.
In \eqref{eq:row-translations} the coefficient of \(s_k\) at degree \(i\)
contains \(i-k\) factors of \(B\). Allow the same amount for each
by decreasing the projection \(\alpha\) on \(P_z\) in equal steps.
Use one horizontal scale \(\gamma\) for all degrees at fixed
pair, interval and lane. Before margins the displacements
in Section~\ref{sec:k9-input} are proportional to
\(\pm(U_\alpha-\gamma D)\). The test after \eqref{eq:packet} requires both projections
on \(n_s(p)\) to be nonpositive. Since they are opposites, both vanish. Thus
\begin{equation}\label{eq:divslope}
 U_\alpha\cdot P_z=\alpha,\qquad U_\alpha\cdot n_s(p)=\gamma p .
\end{equation}
Starting at \(\gamma D\), change only the first projection.
Since \(|pg_z|,|qg_z|<1/100\) by the choice of part, we can use
\begin{equation}\label{eq:ez}
 Z=\frac{D-pG_s}{1-pg_z},\qquad U_\alpha=\gamma D+(\alpha-\gamma)Z .
\end{equation}
Indeed \(Z\cdot P_z=1\) and \(Z\cdot n_{\pm s}(w)=(w\mp p)/(1-pg_z)\).

Index by \(e\) a fine interval \(I(e)\) and a pair of opposite
packets \(i_e,j_e\) in one column of its part.
For direct multiplication put the positive side first and \(d_e=0\).
For a translated pair use the order \(p,q\).
Start at \(1/2\) and drop by \(1/(2r)\) per step before margins.
To use the second bit on both sides of row zero, we want
\(U_{1/2}\) perpendicular to \(n_{-s}(q)\). This gives the scale
\(c_e=\frac{p+q}{2p(1+qg_z)}\). Indeed, throughout the second cell,
\begin{equation}\label{eq:star}
 U_{1/2}\cdot n_{-s}(w)=\tfrac12(1-\gamma/c_e)Z\cdot n_{-s}(w)
                       +\frac{\gamma}{c_e}\frac{w-q}{2(1+qg_z)} .
\end{equation}
Even with the first packet fixed, \(c_e\) varies with its partner.
Each group of labels will use a scale \(\gamma_\iota\).
In
Section~\ref{sec:small-mass} their cost beyond the allowance is
\(O(n+(mJ/X)\sum_\iota\gamma_\iota)\). We use one list of scales
for all partners to keep the sum small.

Recall \(\nu=aM+b\), \(\chi_\nu=2^{a/M}\). For a first-interval
parameter \(u\in[1,2]\) the prime test is centred on the line
\(D\cdot Q=\chi_\nu u\). Rescaling by \(Q=\chi_\nu uP\)
turns the group scale \(\gamma_\beta\) into
\(\gamma=\chi_\nu\gamma_\beta\) in \eqref{eq:k9-seeds}.
To approximate \(c_e\) from below use
\begin{equation}\label{eq:shift-step}
 d_e=\ceil{M\lgz(2/c_e)},\qquad
 \beta=a+d_e,\qquad\gamma_\beta=2^{1-\beta/M}.
\end{equation}
Then \(0\le\lgz(c_e/\gamma)<1/M\), independently of \(a,b\).
Thus \(1-\gamma/c_e\le1/M\le\rho/32\).
Since \(m^{-6}\le p+q\le2p\), \(p\le5m^2\) and
\(|qg_z|\le1/100\), we have \(m^{-10}<c_e<2\) for large \(J\).
Hence \(0\le d_e\le(11J+1)M\), and \(\gamma p>\delta/3\).
Increasing \(a\) decreases the group scale, leaving the product
\(\chi_\nu\gamma_\beta\) unchanged. It also decreases the distance
to the receiver, as required for the next calculation.
\head{Matching the bit numbers}
Write \(y_{P,t}\) for bit \(t\) of packet \(P\), extended
by zero off \(0\le t<n\). We recover lanes in decreasing order. For
\(\nu=i M+b\) we want one term with both numbers \(\nu\), all
others using at least one higher number. For \(0\le\mu<M\) start at \(b-\mu\)
and take \(i\) steps of length \(M+1\). The result
\(\nu+i-\mu\) meets the second number \(\mu M+b\) at \(\mu=i\).

For bits and bit strings, \(\oplus\) denotes XOR, addition modulo two in each coordinate.
For \(\lambda\in\Z\) and \(\beta\ge0\) set
\begin{equation}\label{eq:horizontal-list}
 x_{P,0}(\lambda)=y_{P,\lambda},\qquad
 x_{P,\beta+1}(\lambda)=x_{P,\beta}(\lambda)\oplus x_{P,\beta}(\lambda+M+1).
\end{equation}
On a fine interval \(I=I_\ell\) all lanes use the same ordered pairs
\((i_e,j_e)\) and shifts \(d_e\). In each lane sum products of these bits
as integers, using fresh row cuts for each translated occurrence \((e,\mu)\).
The displayed factors are \(x,y\) in that order.
\begin{equation}\label{eq:q-product}
 \mathcal Q_{j\ell}=\sum_{e:I(e)=I}\sum_{\mu<M}
 x_{i_e,a+d_e}(b-\mu)y_{j_e,\mu M+b},\qquad
 q_{a M+b,I}=\mathcal Q_{j\ell}\bmod2 .
\end{equation}
At fixed \(b\) and \(I\), put \(f(a)=q_{aM+b,I}\), \(0\le a<M\).
Write \(\wh q_{i,b,I}=\wh f_i\) for the first entry after \(i\) forward differences in \(a\)
over \(\F_2\), a triangular change with diagonal one. Set \(\nu=i M+b\).
For fixed \(e,\mu\) the second bit stays fixed. Taking the XOR of consecutive first
readings cancels the repeated bit in \eqref{eq:horizontal-list}, advancing the argument by \(M+1\).
Thus
\begin{equation}\label{eq:one-product}
 \wh q_{i,b,I}=\bigoplus_{e:I(e)=I}\bigoplus_{\mu<M}
 x_{i_e,d_e}(\nu+i-\mu)y_{j_e,\mu M+b}.
\end{equation}
\keepspace{5}
By induction \(x_{P,\beta}(\lambda)\) starts with \(y_{P,\lambda}\) and
uses only larger numbers thereafter. Thus each pair gives both
numbers \(\nu\) once. In every other term a number exceeds \(\nu\),
the first if \(\mu<i\), the second if \(\mu>i\). When \(\mu=i\),
all terms after the first have a larger first index.
Figure~\ref{fig:indices} traces one pair of packets through this calculation.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box] (0,0)rectangle(440,171);
\node[fs]at(95,165){Indices of a product of two bits};
\begin{scope}[shift={(34,25)},x=7.75pt,y=7.75pt]
 \fill[lo!9](-.5,-.5)rectangle(9.5,9.5);
 \fill[graphite!5](-.5,9.5)rectangle(15.5,15.5);
 \fill[graphite!5](9.5,-.5)rectangle(15.5,9.5);
 \foreach \a in {0,...,16}\draw[graphite!29,line width=.28pt] (\a-.5,-.5)--(\a-.5,15.5)(-.5,\a-.5)--(15.5,\a-.5);
 \draw[lo,line width=.77pt](-.5,9.5)--(9.5,9.5)--(9.5,-.5);
 \foreach \i in {0,4,9,13,15}{
  \node[fmath] at(\i,-1.45){$\i$};
  \node[fmath,fe] at(-1.13,\i){$\i$};
 }
 \draw[graphite!60,line width=.55pt,densely dashed](11,1)--(8,13);
 \foreach \x/\y in {10/5,9/9,8/13}{
  \draw[edge,shorten <=5.8pt,shorten >=3.9pt](\x,\y)--++(5,0);
  \node[ring,draw=hi,line width=1pt,minimum size=5pt]at (\x+5,\y){};
 }
 \foreach \x/\y in {11/1,10/5,8/13}
  \node[figdot,minimum size=4.7pt] at(\x,\y){};
 \node[figdot,fill=lo,minimum size=5.5pt]at(9,9){};
 \draw[lo,line width=.65pt](9,9)circle[radius=3.45pt];
 \node[fi]at(7.5,-2.75){first bit index};
 \node[fi,rotate=90]at(-3.55,7.5){second bit index};
 \node[fmath,text=lo]at(4.1,4.6){both $\le9$};
\end{scope}
\draw[rule](185,5)--(185,169);
\node[fs]at(316,165){One pair of packets, $\nu=2\cdot4+1=9$};
\node at(312,143){$\wh q_{2,1,I}=q_{1,I}\oplus q_{9,I}$};
\begin{scope}[shift={(210,120)}]
 \node at(0,0){$\mu$};
 \node[figdot]at(29,0){};
 \node at(76,0){$(11-\mu,4\mu+1)$};
 \node[ring,draw=hi]at(143,0){};
 \node[fi]at(187,0){first index $+5$};
 \draw[rule](-11,-10)--(220,-10);
 \fill[lo!8](-11,-50.6)rectangle(220,-37.4);
 \foreach \mu/\a/\b/\x in {0/11/1/16,1/10/5/15,2/9/9/14,3/8/13/13}{
   \node at(0,{-16-14*\mu}){$\mu$};
   \node at(76,{-16-14*\mu}){$(\a,\b)$};
   \ifnum\mu=0\relax
     \node[fmath,text=graytext] at(187,-16){$(16,1)$ outside};
   \else
     \node at(187,{-16-14*\mu}){$(\x,\b)$};
   \fi
 }
 \draw[rule](-11,-67)--(220,-67);
\end{scope}
\node[ft]at(199,28){With both indices restricted to $0,\ldots,9$,\\[2pt]
only $\textcolor{lo}{y_{P,9}y_{Q,9}}$ remains for the pair $P,Q$.};
\end{tikzpicture}
\caption{To illustrate \eqref{eq:one-product} alone, take \(M=4,\ i=2,\ b=1\)
and set \(d_e=1\) independently of \eqref{eq:shift-step}.
In the second difference \(q_{5,I}\) occurs twice and cancels under XOR.
Solid dots are unshifted terms. Open circles shift the first index by \(5\).
Larger shifts exceed index \(15\).
The shaded square retains exactly the product of the two bits numbered $9$.}
\label{fig:indices}
\end{figure}

\head{One residue per group}
A group \(\iota\) at this position specifies a part, side, column and
\((\beta,\lambda)\) with \(0\le\beta<(11J+2)M\),
\(1-M\le\lambda\le M\). Its scale is \(\gamma_\beta\).
We use the same splits for labels as for packets. Start with
\(\{O\}\) alone and add the same tips in the same order.
On each final list \(l=0,\ldots,n_c+1\), including the two
tails, put an independent \(0\le A_{\iota l}<Q_\iota\).
Thus every tip for this label also holds the packet of that list.
The request at \(P_+\) is
\begin{equation}\label{eq:labels-list}
                  \Bigl(\sum_{l=0}^{n_c+1} A_{\iota l}\Bigr)\bmod Q_\iota.
\end{equation}
For the packet \(P\) of list \(l\), take \(x_l=x_{P,\beta}(\lambda)\).
A translated first bit uses the cell label with
\((\beta,\lambda)=(a+d_e,b-\mu)\), in range by \eqref{eq:shift-step}.
The prime test will isolate \(L_x=\Gamma x+A\) in
\begin{equation}\label{eq:group-integer}
        X_\iota=\sum_{l=0}^{n_c+1}(\Gamma x_l+A_{\iota l}),
\end{equation}
by subtracting the other terms. The residue gives
\eqref{eq:labels-list} since \(Q_\iota\mid\Gamma\).
Each cell contributes once to \(X_\iota\). All occurrences with
the same group and cell use the same \(x_l,A_{\iota l}\), even
when the second bit changes. The cuts remain separate.

The first \(M\) terms sum to at most \(2M\). Since
\(\gamma_{\beta+M}=\gamma_\beta/2\), each successive block has half
the preceding sum. Thus \(\sum_{\beta\ge0}\gamma_\beta\le4M\).
For a part and column the two sides and \(2M\) indices \(\lambda\)
give \(4n(11J+2)\) groups, of total scale at most \(16n\).
There are \(O(mJ)\) positions and \(O(J^2)\) part and column
pairs per position. Consequently
\begin{equation}\label{eq:counts}
  \#\{\iota\}=O(nmJ^4),\qquad
  \sum_\iota\gamma_\iota=O(nmJ^3).
\end{equation}
Each side of one column has \(2v/h+2\le m^{1401}\) packets.
Since every interval has length at least \(h/2\),
\(f\le 4T_0/h\le16m^{1402}\le m^{1403}\).
As \(k\le m\) and \(M=m^{121}\), each lane uses
at most \(m^{1403+2\cdot1401}k M\le m^{4500}\) products at this position.

In particular \(0\le X_\iota\le H^{130}\) since
\(\Gamma\le H^{128}\) and \(2v/h+2\le m^{1401}\).

\subsection{Placement of the integer pieces}\label{sec:clock}

At row zero use projections \((1\mp\rho)/2\) for the two copies of
the second bit. The margin \(\rho/2\) covers the shortfall in
\eqref{eq:star}. Reserve twice the difference \(\rho\) in the last
row to cover it and the displacement loss in Section~\ref{sec:k9-input}.
Take \(r\) equal steps down from the smaller projection,
\begin{equation}\label{eq:levels}
 \Delta=\frac{1-5\rho}{2r},\qquad \alpha_i=\frac{1-\rho}{2}-i\Delta
       \quad(0\le i\le r),\qquad \alpha_r=2\rho .
\end{equation}
Thus \(\Delta>1/(10m)\) since \(r<4m\), and
\(U_{\alpha_k}-U_{\alpha_i}=(i-k)\Delta Z\).

Centre the row cuts at \(2Z\) and the endpoint cuts at \(2D\).
Both centres project to \(2\) on \(P_z\).
Use a single cut on each row \(1\le i\le r\), with sites
\begin{equation}\label{eq:lines}
 C_\alpha(\lambda)=2Z+\lambda U_\alpha,\qquad
 C_{\alpha_i}(H)\text{ holds }s_i,\quad C_{\alpha_i}(-H)\text{ holds }d_i.
\end{equation}
\head{Lengths and ranges}
A cut at distance parameters \(\pm L\) has difference
bounded in absolute value by an integer \(T\). Choose the
first piece in \([0,M_c)\) and allow the second in \([-T,M_c+T)\),
where \(2TL^3\le M_c\) and \(M_c\) is a power of two.

On row \(i\) take \(L=H,\ w_*=\Gamma H^{14}\) and
\(T_i=w_*^i/H^{13},\ M_c=2T_iH^3\). Since \(0\le s_k\le w_*^k\) and
\(L_x<2\Gamma\), \eqref{eq:digit-convolution} gives
\[
 |s_i-d_i|/w_*^i\le(1+2/H^{14})^i-1\le H^{-13}
\]
since \(i<4m\). Thus \(|s_i-d_i|\le T_i\) and \(|d_i|\le w_*^i\).

We can now check the size of the correction in
\eqref{eq:row-bit} with these ranges.
Let \(K_0=2^{N/2}\). We claim that
\(|\GG-\Lambda xy|\le K_0/H^6\) for each product.
Early, use
\(T_m+\Lambda\le K_0/H^6\) by \eqref{eq:allocation}.
Late, only the terms discarded in \(z\) contribute to \eqref{eq:row-bit}.
Give \(T,z\) weight \(w_*\) and sum absolute coefficients.
In \(f(T-A+z)\) the two factors have weights at most
\(3w_*,4w_*\). Restoring \(A<H\) in at least \(m\) places gives
\[
 |\GG-\Lambda xy|/K_0\le(H/w_*)^m(7w_*/\Gamma)^r
            \le(7^4H^{-85})^m < H^{-6}.
\]
Hence \(|\GG|\le2K_0\), and \(a_j\le K_0\) at every position.
There are at most \(m^{4500}\) products per lane and position,
so \(|\partial_iG|\le4Nm^{4500}K_0^2\le2^N H\) for large \(m\).
For the common cut \eqref{eq:delta-read} take
\begin{equation}\label{eq:terminal-sites}
 L=H,\quad T_e=2^NH,\quad M_e=2^NH^5,\quad
 0\le R_i<M_e,\quad -T_e\le S_i<M_e+T_e .
\end{equation}
Choose all packet bits, exterior bits, labels and first pieces freely.
Record the entire assignment at \(O\) and the prescribed pieces
as tuples where their sites coincide. There are at most \(m^{1404}\)
endpoints and \(0\le \mathcal E<2^N\), so
\begin{equation}\label{eq:cut-sum}
             0\le y_\nu<q_0=2^N H^8,\qquad \log q_0=Nc+O(J).
\end{equation}
This is where we spend the extra \(O(J)\) bits. One common
precision suffices even for the last position.
For \(|p+st|\le v\), \eqref{eq:ez} gives
\(|Z|\le2(v+1)\), \(|U_\alpha|\le6(v+1)\) for \(0\le\alpha\le1\).
On \([l,u]\) their projections vary from the midpoint values by
at most \(6(v+1)h<\rho\), so \(2Z\cdot P_w>1\)
and \(U_{\alpha_i}\cdot P_w>0\) there.

\keepspace{8}
\subsection{Reading the correction}\label{sub:position}
In Section~\ref{sec:row-cost} the label copies in the next
proposition are available only after the labels have been read.
\begin{proposition}\label{prop:records}
For a translated pair suppose the positive row sites of degrees
\(0\le k\le r-h_0-1\) also hold \(A\).
By the rules of Section~\ref{sec:rays} we can append terms
at fixed sites projecting above one throughout the interval
whose sum is \(\GG-\Lambda xy\bmod 2\Lambda\).
For a direct pair this correction vanishes.
\end{proposition}
\begin{proof}
For direct products there is nothing to read.
For a translated pair, on the first cell, \(p-h\le w\le p\), we have
\(-2h\le Z\cdot n_s(w)\le0\), so its triangle contains \(2Z\).
Also for \(0\le\alpha\le1\),
\[
 |U_\alpha\cdot n_s(w)-\gamma w|
 \le|\alpha-\gamma|\,|Z\cdot n_s(w)|\le4h<\rho\gamma w/32 .
\]
Here \(\gamma w\ge\gamma p-2h>\delta/4\).

The second packet gives \(y\) at both row-zero sites
\[
 C_{(1\mp\rho)/2}(\pm H)=\pm H U_{1/2}-(H\rho/2-2)Z .
\]
On \(q-h\le w\le q\), \(z'=Z\cdot n_{-s}(w)>\delta/3\).
By \eqref{eq:star} we have
\(\lvert U_{1/2}\cdot n_{-s}(w)\rvert\le \rho z'/64+h\).
Both projections are therefore negative, with magnitudes
at most \((H+1)m^4\), passing the test after \eqref{eq:packet}.

All positive row sites and \(2Z\) project above one.
In the first term of \eqref{eq:row-bit} the coefficient of \(s_k\)
depends only on \(A\). The discarded powers of \(z\) start
at \(h_0+1\), leaving degree at most \(r-h_0-1\) in \(T\).
Append each product at its positive site.
For \(2j\ge N\) the second sum vanishes. For \(2j<N\), \(\Gamma=2\) and the three
holders in \eqref{eq:packet} share both \(x,A\),
so we may copy both to \(2Z\).
For \(1\le i<m\) in increasing order use \eqref{eq:row-translations}
modulo \(\Gamma^i\) with \(B=A,\ C=0,\ V=\Gamma x\).
At \(2Z\) we have \(x\), so each \(d_k\bmod\Gamma^k\) already determines
\((\Gamma x)^{i-k}d_k\bmod\Gamma^i\) in the subtracted sum.
The positive terms with \(s_k\) lie on the required ray after
contraction from \(O\), since
\[
 \lambda C_{\alpha_k}(H)=2Z+\lambda H U_{\alpha_i},\qquad
 \lambda=2/(2+H(i-k)\Delta)\in(0,1] .
\]
The negative end has \(d_i\). Thus \eqref{eq:ray-identity}
gives \(d_i\bmod\Gamma^i\) at \(2Z\).
Since \(2\Lambda\mid p_i\Gamma^i\), this supplies the second sum
of \eqref{eq:row-bit} modulo \(2\Lambda\).
\end{proof}

\section{The ranks of the records across cuts}\label{sec:local}
\subsection{Line cuts}\label{sec:matrices}
We first isolate a distinction between grouping the sites of a tensor
and applying local maps. Compare \(T\) with \(T^y\), leaving out the
auxiliary residues. Write \(\operatorname{rk}_\ell\) for the matrix
rank obtained by separating the sites by a line \(\ell\), placing
all sites on the line on the same side.
\begin{corollary}\label{cor:rank}
For either \(F=\HH\) or \(F=\JJ\), using the corresponding field,
\begin{equation}\label{eq:separation}
 \begin{aligned}
   \operatorname{rk}_\ell(T^y)&=\operatorname{rk}_\ell(T)
                                       &&\text{for every line }\ell,\\
   (N-m)c-O(1)&\le\frac{F(T^y)-F(T)}{B_0}\le Nc+O(J).
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
For the upper bound transmit each integer from \(O\) on a wire
of length \(b_\nu\) with \(q_0\) letters, using \eqref{eq:cut-sum}.
For the lower bound use \eqref{eq:reduction} on \(T\) or \(T^y\)
and send the group sums separately. Proposition~\ref{prop:assembly}
gives
\[
 F(T^y)-F(T)\ge\JJ(T^y)-\HH(T)
       \ge\JJ(T^+)-\BB-\HH(T)\ge B_0\big((N-m)c-O(1)\big).
\]

Group the sites of a centred table into two sets.
Use the distinct tuples of records on the side containing \(O\)
as rows and those on the other side as columns. Each row is one
assignment. Put its single \(1\) in the column of that assignment.
One row per column gives an identity submatrix, so the rank
over any field counts the columns.
Divide the sites by any line, assigning all sites on the line
to the same side. For each lane \(\nu\) the original records on the side containing
\(b_\nu D\) jointly determine \(y_\nu\).
If \(O\) is there this is immediate. Otherwise a normal pointing
toward \(b_\nu D\) has positive first coordinate. Normalize it
to \(P_z=(1,z)\). All sites with projection at least one are then on
the receiver's side since \(b_\nu\le1/2\).
Use \eqref{eq:full-poly} on the interval containing \(z\).
The selected cut pieces and, on an exterior interval, one copy of
each \(q_{*,j}\) project to at least two.
For each direct product
in \(\GG_{j\ell}\) the packet hulls meet at a point projecting above
\(1.98\) by Section~\ref{sec:filter}. Thus each packet has at least
one holder on the receiver side.

For each translated product both right tips project beyond \(1\)
on \(P_z\) by \eqref{eq:packet} and the angular bound in Section~\ref{sec:angles}.
For \(0\le i\le r\) we have \(U_{\alpha_i}\cdot P_z\ge U_{\alpha_r}\cdot P_z>0\)
by Section~\ref{sec:clock}. Thus
\(C_{\alpha_i}(H)\cdot P_z\ge2Z\cdot P_z>1\).
These sites give \(x,y,A\) and all the
intermediate first pieces. Apply \(\mathcal L\) directly in the
\(T\)-basis of \eqref{eq:row-table} to get \(\GG\) in \eqref{eq:row-G}.
This gives each \(\GG_{j\ell}\), then \(G_\ell\) by
\eqref{eq:selected-sums}, and finally \(y_\nu\) by \eqref{eq:full-poly}.
Adding all the integers therefore preserves each line rank, even
if receivers are on different sides.
\end{proof}
Since \(N\asymp mJ\), the ratio of the actual increase to
\(B_0Nc\) tends to one. Yet each line can use its own decoder
(Figure~\ref{fig:cuts}). A restriction instead has to act at the
individual sites.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(440,177);
\draw[rule](220,4)--(220,173);
\foreach \xa/\z/\ell in {0/-.5/1,222/.5/2}{
 \begin{scope}[shift={(\xa,0)}]
  \ifnum\ell=1
   \node[fs]at(109,169){\(z=-1/2\) in \(I_1\)};
  \else
   \node[fs]at(109,169){\(z=1/2\) in \(I_2\)};
  \fi
  \fill[lo!6](61,45)rectangle(214,153);
  \draw[densely dashed,graphite](61,43)--(61,154);
  \draw[axis](3,98)--(212,98);
  \node[fi,fe]at(212,107){\(X\cdot P_z\)};
  \foreach \k in {0,1,2}{
   \pgfmathsetmacro{\xx}{95+76*(\z+1-\k)/sqrt(1+(\k-1)^2)}
   \pgfmathsetmacro{\yy}{44/sqrt(1+(\k-1)^2)}
   \draw[graphite!47,thin](\xx,{98+\yy})--(190-\xx,{98-\yy});
   \ifnum\k<\ell\relax
     \node[figdot,fill=lo,minimum size=4.9pt]at(\xx,{98+\yy}){};
     \node[ring]at(190-\xx,{98-\yy}){};
   \else
     \node[ring]at(\xx,{98+\yy}){};
     \node[figdot,fill=lo,minimum size=4.9pt]at(190-\xx,{98-\yy}){};
   \fi
   \ifnum\k=1
     \node[fmath,fe]at(\xx-4.5,{98+\yy+2}){\(R_1\)};
     \node[fmath,fe]at(185.5-\xx,{98-\yy-2}){\(S_1\)};
   \else
     \node[fmath,above=3pt]at(\xx,{98+\yy}){\(R_{\k}\)};
     \node[fmath,below=3pt]at(190-\xx,{98-\yy}){\(S_{\k}\)};
   \fi
  }
  \fill[ink](57,98)circle(1.6pt);
  \fill[links](65,98)circle(1.8pt);
  \fill[ink](95,98)circle(1.6pt);
  \node[fe]at(55,92){\(O\)};
  \node[fmath,ft,text=links]at(66,105){\(bD\)};
  \node[fmath,ft,fill=lo!6]at(100,92){\(2D\)};
  \ifnum\ell=1
   \node at(109,28){\(R_0+\textcolor{lo}{G_1}+S_1+S_2\)};
   \node at(109,10){\(2+\textcolor{lo}{9}+2+2=15\)};
  \else
   \node at(109,28){\(R_0+R_1+\textcolor{lo}{G_2}+S_2\)};
   \node at(109,10){\(2+8+\textcolor{lo}{3}+2=15\)};
  \fi
 \end{scope}}
\end{tikzpicture}
\caption{Two line cuts for Figure~\ref{fig:boundary}. Plot each site \(X\)
using \(X\cdot P_z\) horizontally and \(X_2\) vertically.
Take \(z_0=-1,z_1=0,z_2=1\), \(L=4\) in \eqref{eq:interval-sites}
and an illustrative receiver at \(b=8/19\).
The shaded half-plane \(X\cdot P_z\ge4/19\) contains the receiver and
the selected cut pieces (filled green circles). The records used to
compute \(G_\ell\) are omitted. The middle choice changes from
\(S_1\) to \(R_1\).}
\label{fig:cuts}
\end{figure}

\keepspace{13}
\subsection{Arbitrary bipartitions}\label{sec:everycut}
Fix the union $S$ of all sites under consideration. Give finitely
many lines nonnegative weights so that the weight separating any two sites
equals their distance. Subdivide the upper unit semicircle
at the extrema of \(P\mapsto e\cdot P\) for every nonzero site difference \(e\).
For each successive chord vector \(d\) and consecutive distinct
values \(a<b\) of \(d\cdot x\) at sites \(x\), give
\(d\cdot x=(a+b)/2\) weight \((b-a)/2\).
Summing the gaps gives \(\frac12\sum_d|e\cdot d|=|e|\), since the
projection runs monotonically from one endpoint value to an extremum
of absolute value \(|e|\), then to the opposite endpoint value.

The lines cutting any nonempty $K\subseteq S$ have total weight $W(K)$,
since each crosses two boundary edges of the hull, counting a
segment twice. Thus on every shared letter the weighted sum of log
ranks gives exactly the price~\eqref{eq:finlabels}.

\begin{corollary}[Ranks across arbitrary bipartitions]\label{cor:everycut}
There are products of shared indices $A_0,A_1$ of equal price
such that $TA_0$ and $T^yA_1$ have equal matrix ranks across every
bipartition of $S$. The same products work over both fields.
The price gap in~\eqref{eq:separation} is unchanged.
\end{corollary}
\begin{proof}
Put $I=S\setminus\{O\}$. For $B\subseteq I$ let $r_B$ be the rank
of $T^y$ divided by that of $T$ across $B\mid S\setminus B$, so
$r_\varnothing=1$. These rational numbers are independent of the
field by the tuple count. A letter on $\{O\}\cup K$ contributes its
alphabet size to the rank exactly when $K\cap B\ne\varnothing$.

Use subset inversion, as for coverage functions~\cite[\S1.1]{coverage}.
In order of increasing $|K|$, choose positive rationals $a_K$ so that
\[
 \prod_{\varnothing\ne L\subseteq K}a_L=\frac{r_I}{r_{I\setminus K}}
     \quad(K\subseteq I).
\]
At each nonempty $K$ only $a_K$ remains to be determined. Divide the
identity for $I$ by that for $I\setminus B$ to get
$\prod_{K\cap B\ne\varnothing}a_K=r_B$. Write $a_K=u_K/v_K$ in positive
integers. Use alphabet sizes $u_K$ in $A_0$ and $v_K$ in $A_1$, on
$\{O\}\cup K$. Multiplicativity of rank gives the asserted equality.

For a line cut $r_B=1$, so $A_0,A_1$ themselves have equal ranks
there. Taking the weighted sum of their log ranks gives equal prices,
by additivity and the shared-letter calculation above.
\end{proof}
Here $A_0,A_1$ may differ. On $T,T^y$ themselves we used
rank equality only across lines.

\head{The auxiliary records}
Adding the label sums in \(T^+\) can increase the log rank across
a line only if it separates \(O\) and \(P_+\). Each tuple on the
side opposite \(O\) splits into at most \(\prod_\iota Q_\iota\) tuples.
Thus the weighted increase, including the integers, is at most
\(\BB\). Proposition~\ref{prop:assembly} puts the actual price
increase above this allowance.
\head{Keeping the old table}
Even a single independent bit cannot be extracted while retaining the
entire old table. To see this, group \(O\) against all other sites and
write \(r(U)\) for the resulting rank. The line with first coordinate
\(1/10\) separates \(O\) from every receiver, so the joint records outside
\(O\) determine all the \(y_\nu\). They determine all the labels as well.
Each label has a tip in \eqref{eq:packet}, even on a tail, and its
projection on \((1,t)\) is \(\pm H^8\). Hence \(r(T^+)=r(T)\).
For a bit wire \(U\) from \(O\) to any receiver and any \(k\ge1\),
\begin{equation}\label{eq:no-wire}
 r\big((T^+)^{\otimes k}\big)=r(T)^k
     < 2r(T)^k=r\big(T^{\otimes k}\otimes U\big).
\end{equation}
Local maps cannot increase this rank in either field.
We will instead bound the price of successive readings.

\proofgroup{sec:sharing}{sec:sharing}{A lower bound from binary digit recovery}
\keepspace{11}
\section{The price of binary recovery}\label{sec:sharing}
For Proposition~\ref{prop:assembly} we restrict the assignments at
\(O\) once. On that restriction the integers allow successive readings.
The new record at each step depends only on the current choice.
Convexity lets us charge it even if earlier choices are supplied
temporarily to read it.

\subsection{Reading on two rays}\label{sub:digitcopy}
\begin{proposition}\label{prop:knowledge}\label{prop:partition}
For either price the operations of Section~\ref{sec:rays} are free.
More precisely take any map from a finite nonempty assignment
set to the old one and a centred table \(W\) whose local records
determine the corresponding old ones. Appending the stated results
to \(W\) preserves price, even after forgetting intermediate signals.
\end{proposition}
\begin{proof}
Local maps append a function at any of its holders.
Convexity bounds the price of an extra index throughout their hull by the
price at the holders, even for a letter fixed on the support of a tensor.
Forgetting the index gives equality. Outside the hull a wire from
any holder suffices, by matching its value there.
It remains to price one equal sum \(z\) in \eqref{eq:ray-identity} at \(v\).
Enclose its summands between endpoints \(P,Q\) on the two rays.
Adjoin the local factor \(\sum_{a\in G}e_a\) at \(v\).
Keep \(a\) there and send it along each ray, subtracting the terms
in order of distance, including any at \(v\).
The wires cost at most
\((|P-v|+|Q-v|)\log|G|\).

Both endpoints now hold \(a-z\), so copy it freely to \(v\)
and recover \(z\). Erase the initial \(a\) and all partial sums. Keep \(W,z\)
and both endpoint copies of \(a-z\).
\ATGgeom{rays}{wire}{Wire price}For each assignment \(a\mapsto a-z\) is bijective. The returned wire is independent and
costs \(|P-Q|\log|G|\). Since \(v\) lies between \(P,Q\), its price cancels
both transmissions by additivity. Forgetting \(z\) gives the reverse bound.
\end{proof}

\subsection{Reading the records in order}\label{sec:equation}
Take independent bits \(x,y\) at \(O\), with \(x\) at \(P\)
and \(x\oplus y\) at \(R\).
Given \(x\) at \(R\) we can read \(y=(x\oplus y)\oplus x\) there.
We will obtain a lower bound of \((|P|+|R|)\log 2\) without paying to send
\(x\) all the way to \(R\).

Let \(T\) be a centred table on a product of finite nonempty
sets \(E_1\times\cdots\times E_d\).
At step \(i\), allow copies of the earlier choices at finitely
many specified sites. Suppose the rules of Section~\ref{sec:rays}
then let us append records depending only on choice \(i\).
Write \(W_i\) for their table with that choice at \(O\).
\ATGgeom{read}{convexity}{Convexity}For either price \(Q\), writing \(bW\) for dilation of all sites
about \(O\), we have
\begin{equation}\label{eq:read-order}
 Q(bW_i)\ge b c_i\quad(1\le i\le d,\ 0<b\le1)
 \quad\Longrightarrow\quad Q(T)\ge\sum_{i=1}^d c_i .
\end{equation}
In the example, first read \(x\), then use it to recover \(y\) at \(R\).
The two bounds are wire prices. They add even when retaining the
old table prevents separate wire extraction, as in \eqref{eq:no-wire}.

Let \(A\) be any centred table on the first \(i-1\) choices.
Write \(Q(A,bT)\) for the price of both records with the same prefix.
A tensor product would choose the prefixes independently. We prove
\[
 Q(A,bT)\ge Q(A)+b\sum_{j\ge i}c_j
 \qquad (0<b\le1).
\]
For \(i=d+1\) forget \(bT\). Otherwise copy the first \(i-1\)
choices to the specified sites scaled by \(ab\), where \(0<a<1\).
Call the extension \(A_a\), defining \(A_1\) in the same way.
Hold it fixed. The function \(F(t)=Q(A_a,tbT)\) is convex.
At zero all indices of \(T\) are at \(O\). A local linear map
sends each prefix basis vector there to the sum over all completions
of its own choices, so \(F(0)\le Q(A_a)\). At \(t=a\)
the copies meet the sites needed for step \(i\). Dilation preserves
the segments and the order on each ray. Append
\(abW_i\) freely, keeping all of \(abT\).
The longer prefix now has independent table
\(A_a\otimes abW_i\). Induction at \(i+1\) and scale \(ab\) gives
\[
 Q(A_a)+ab\sum_{j\ge i}c_j
 \le \ATGtext{F(a)\le(1-a)Q(A_a)+aF(1)}.
\]
Thus \(F(1)\ge Q(A)+b\sum_{j\ge i}c_j\), since copies may be forgotten.
For the other inequality move just the extra copies from \(O\) to their sites
at scale \(b\). Convexity at fraction \(a\) gives
\[
 F(1)\le (1-a)Q(A,bT)+a Q(A_1,bT).
\]
Let \(a\downarrow0\). Start the resulting bound at \(i=1\)
with the empty prefix and \(b=1\).

\subsection{Excess width from two separate additions}\label{sec:planar-label}
Use the weighted lines from Section~\ref{sec:everycut}.
Width means half-perimeter as in \eqref{eq:finlabels}.
For \(O\in C\) put \(W(C,L)=W(C\cup\{L\})\).
The excess from adding \(L,R\) separately is
\begin{equation}\label{eq:min}
 0\le W(C,L)+W(C,R)-W(C)-W(C,L,R)
 \le\tfrac12(|L|+|R|-|L-R|).
\end{equation}
Only lines separating both points from \(C\) count, once each.
Keeping only \(O\) gives the upper bound. For \(L=B+Y,R=B-Y\)
the quadratic mean bounds it by \(|B|^2/(2|Y|)\) when \(Y\ne0\).
For both packet and label tips at symmetric coordinate \(x\)
this gives at most
\begin{equation}\label{eq:children}
 \frac{|H^2G_\sigma|^2}{2H^8|F-xG_\sigma|}\le c_t/(2H^4)
\end{equation}
since the tips are \(H^2G_\sigma\pm H^8(F-xG_\sigma)\).

\subsection{Parity recovery by subtraction at the receiver}\label{sec:lower}
\phantomsection\label{sec:assembly}\phantomsection\label{sec:common-read}
Measure \(\prc=\JJ/c\) in bits, \(c=\log2\). The first pieces
\(R_i\) in \eqref{eq:full-poly} can affect every bit of the output.
We will remove their sum to read a parity without yet taking any of
them as an independent choice in Section~\ref{sec:equation}.

Fix a position \(j\) and a lane \(\nu\). Take a set \(S\) of lanes whose
receivers are at least as far along \(OD\) as \(b_\nu D\).
Write \(\Sigma_S y=\sum_{\mu\in S} y_\mu\) and similarly for other records.
These integer sums retain carries. Work modulo \(2^{j+1}\).
Copying from \(O\) and the selected receivers to \(b_\nu D\) gives
\begin{equation}\label{eq:budget}
                   \Sigma_S y=\Sigma_S\mathcal E+\sum_i\Sigma_S R_i .
\end{equation}
We still need its two parts separately. Suppose that the labels and all
choices at earlier positions are available where needed.
For each interval put
\begin{equation}\label{eq:kernel}
 F_\ell=\Sigma_S G_\ell-\Sigma_S\mathcal E
       =\sum_{t=m}^{N-1}
          \left(a_t\Sigma_S\mathcal C_{t\ell}
               +2^t(\Sigma_S\mathcal Q_{t\ell}-\Sigma_S q_{*,t})\right).
\end{equation}
Both exterior values vanish. Suppose on each inner interval this is a
sum of terms held at sites \(X\) with \(X\cdot P_z\ge1\) throughout
the interval. Use the same decomposition at both ends. Write \(F_\ell^+\)
for the terms with \(X_2\ge0\) and \(F_\ell^-\) for the others,
setting both to zero on the exteriors.

At \(z=z_i\) put \(P=P_z,\ Y_z=(-z,1)\). The origin holds the entire
assignment. Move a copy of the term along the segment to
\[
          \frac{X}{X\cdot P}=D+\frac{X_2}{X\cdot P}Y_z .
\]
Move the two pieces to \(B_i^\pm(H)/2\) since the original
sites have projection two. The two sums below can now be read on
opposite rays. By \eqref{eq:delta-read} they satisfy
\begin{equation}\label{eq:visible}
         \Sigma_S R_i-\partial_i F^+
                  =\Sigma_S S_i+\partial_i F^- .
\end{equation}
\par\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1pt,y=1pt,every node/.style={font=\small,inner sep=1pt},
 thinpath/.style={line width=.45pt,draw=graphite!50},
 ray/.style={line width=1pt,draw=accent,-{Stealth[length=4pt,width=4pt]}},
 copy/.style={draw=graphite,line width=.62pt,-{Stealth[length=4pt,width=3.3pt]},shorten >=3pt,shorten <=2pt},
 site/.style={inner sep=0,minimum size=4.4pt,fill=white,draw=ink,line width=.65pt},
 cut/.style={fill=ink,draw=ink,inner sep=0pt,minimum size=5pt}]
 \draw[thinpath,-Stealth](8,0)--(224,0) node[right]{\(X\cdot P\)};
 \draw[thinpath,densely dashed](190,-55)--(190,55);
 \draw[ray](100,0)--(100,57);
 \draw[ray](100,0)--(100,-57);
 \node[left,text=accent]at(97,49){\({+Y_z}\)};
 \node[left,text=accent]at(97,-49){\({-Y_z}\)};
 \foreach \s/\t in {1/\Sigma_S R_i,-1/\Sigma_S S_i}{
   \draw[thinpath](10,0)--(100,{\s*25});
   \draw[copy](190,{\s*50})--(100,{\s*25});
   \node[cut]at(190,{\s*50}){};
   \node[cut,draw=accent,fill=accent]at(100,{\s*25}){};
   \node[right]at(194,{\s*50}){\(\t\)};
   \draw[thinpath](10,0)--(100,{\s*10.667});
   \draw[copy](145,{\s*16})--(100,{\s*10.667});
   \node[circle,site]at(145,{\s*16}){};
   \node[circle,site,draw=accent]at(100,{\s*10.667}){};
 }
 \node[right] at (149,21) {\(X\)};
 \node[right] at (149,-21) {\(X'\)};
 \foreach \xx/\lab in {10/O,190/{2D}}{
  \fill[ink](\xx,0)circle(1.6pt);\node[anchor=north,fill=white]at(\xx,-5){\(\lab\)};}
 \fill[ink](100,0)circle(1.6pt);
 \node[anchor=west,inner sep=.5pt]at(106,-5){\(D\)};
 \fill[ink](43,0)circle(1.6pt);
 \draw[thinpath,densely dashed](43,-2)--(43,-17);
 \node[below]at(43,-17){\(b_\nu D\)};
 \draw[copy,accent] (100,0)--(43,0);
 \draw[hair](260,-53)--(260,53);
 \node[anchor=west,font=\small\sffamily\bfseries,text=accent]at(273,39){Positive ray};
 \node[anchor=west]at(273,17){\(\Sigma_S R_i-F_i^++F_{i+1}^+\)};
 \node[anchor=west,font=\small\sffamily\bfseries,text=accent]at(273,-17){Negative ray};
 \node[anchor=west]at(273,-39){\(\Sigma_S S_i+F_i^--F_{i+1}^-\)};
\end{tikzpicture}
\caption{The horizontal coordinate is projection on \(P\), the vertical coordinate
is the second component. Squares mark cut pieces and circles mark
terms from the adjacent intervals. The sums \(\Sigma_S\) keep carries across lanes.
The horizontal arrow takes the result at \(D\) to the receiver. Distances are schematic.
}\label{fig:rays}
\end{figure}
Read \eqref{eq:visible} by \eqref{eq:ray-identity} and sum over the
boundaries. Since \(\sum_i\partial_i F^+=0\), this gives
\(\sum_i\Sigma_S R_i\) at \(D\). Add the earlier contributions
\(\sum_{m\le t<j}2^t\Sigma_S q_{*,t}\) there. Use integer sums here.
Two ones at \(j-1\) have even sum but contribute \(2^j\).
Copy the result to \(b_\nu D\) and subtract it from \(\Sigma_S y\)
in \eqref{eq:budget}. Terms above \(j\) vanish modulo \(2^{j+1}\),
leaving \(2^j\Sigma_S q_{*,j}\). Section~\ref{sec:row-cost} chooses \(S\) and
supplies the terms required in \eqref{eq:kernel}.

\subsection{The cost of imposing one inner product}\label{sec:increment}\label{sec:cyclic}
To use the preceding calculation we will impose one equation per
part. The inner product of the column totals must equal the
transformed exterior bit. The two initial lists of a part contain \(O,V_+\) and \(O,V_-\), respectively. We need nearly
the full price of independent bits on these two wires even after
imposing one equation at \(O\).

Let \(A\) be a nonempty table whose joint records distinguish
its assignments. Suppose a record at \(O\) determines a bit \(s\).
Add independent \(k\)-bit words \(x,y\) on the two wires and
retain just \(x\cdot y=s\) over \(\F_2\) at \(O\), giving \(T_s\).
\begin{proposition}\label{prop:binary}
For the sites of one part,
\(\prc(T_s)\ge\prc(A)+2k|V_+|-96km^{-32}\).
\end{proposition}
\begin{proof}
At \(O\) the mask is \(f(x,y)=1+s+\sum_i x_i y_i\) in \(\F_2\).
For the \(i\)th unit vector \(e_i\), flipping bit \(i\) gives the difference
\(\Delta_{x_i}f=f(x\oplus e_i,y)+f(x,y)\). Then
\[
            \Delta_{x_i} f=y_i,\qquad
            \Delta_{y_j}\Delta_{x_i} f=\ind_{i=j}.
\]
The matrix is the same on all inputs (see page~\pageref{par:mixed}).
Let \(\Xi\) exchange zero and one on a wire.
A factor \(x_i\) changes its identity matrix \(I\) to
\(B=\operatorname{diag}(0,1)\).
Sum the two choices of end to flip. In \(\F_2\), \(1+1=0\), so
\[
       \Xi I+I\Xi=0,\qquad \Xi B+B\Xi=\Xi .
\]
Thus one flip on each side
restores all independent wires up to these flips if the chosen
columns agree, and gives zero otherwise.

In \(r\) copies index the \(d=rk\) entries on each side by copy
and column. Fix \(r\le b\le d\). Of the \(b\) selected entries, \(r\) specify flips.
The full \(b\)-element set will label the returned wire.
On side \(\sigma\) send subsets
\(A_\sigma,C_\sigma\) of combined size \(b\) from \(O,V_\sigma\),
respectively, to \(Z_\sigma=V_\sigma-12F\).
There reject intersections and keep their union \(S_\sigma\).
Sum over all splits of \(b\) before applying the flips.
At \(O\) sum over \(B'\subseteq A_+\cap A_-\) of size \(b-r\),
retaining \(B'\) in a new index. Flip the ends at \(O\) on
\(A_\sigma\setminus B'\) and at \(V_\sigma\) on \(C_\sigma\).
The latter rule is local since valid \(C_\sigma\) miss \(B'\).
Sum out the sent sets.

For fixed \(S_+,S_-,B'\), each entry outside \(B'\) in either
union could have come from either sender. Summing these choices
implements the two displayed identities. In every term of the
test expansion at most one entry per copy per side has a factor
\(B\). Each side has \(r\) flips, so each copy must use one
flip per side in the same column. In particular the constant
part of each test vanishes. The survivors have
\(S_+=S_-=S\), with \(S\setminus B'\) choosing one entry per copy.

Copy \(S\) freely to the midpoint \(O\). To avoid counting \(S\)
more than once, require the
chosen entries to be the first members of \(S\) in their
respective copies, then flip back at \(O\) and erase \(B'\)
and the midpoint copy. This selects exactly one \(B'\) for
each \(S\) meeting every copy (Figure~\ref{fig:flip}). The output is \(A^r\), the
independent bit wires, and a wire of length \(2R\) carrying
one of these \(N_b\) sets, where \(R=|Z_\sigma|=6kc_t\).

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,99);
\foreach \dx/\title in {0/{One choice in each copy},142/{No choice in copy 2}}{
\begin{scope}[shift={(\dx+50,51)}]
\node[fs]at(22,41){\title};
\foreach \col in {1,...,4}\node[fmath]at(22*\col-22,24){$\col$};
\foreach \row in {1,...,3}{
 \node[fe,fi]at(-15,18-18*\row){copy $\row$};
 \foreach \col in {1,...,4}{
  \draw[graphite!45,line width=.48pt](22*\col-31,11-18*\row) rectangle ++(18,14);
 }}
\end{scope}}
\begin{scope}[shift={(50,51)}]
\foreach \col/\row in {2/1,1/2,1/3}{
 \filldraw[fill=lo!16,draw=lo,line width=.68pt](22*\col-31,11-18*\row) rectangle ++(18,14);
 \node[figdot,fill=lo,minimum size=4.4pt]at(22*\col-22,18-18*\row){};
}
\foreach \col/\row in {4/1,3/3,4/3}
 \filldraw[fill=graphite!18,draw=graphite,line width=.53pt](22*\col-31,11-18*\row) rectangle ++(18,14);
\end{scope}
\begin{scope}[shift={(192,51)}]
\foreach \col/\row in {1/1,2/1,4/1,2/3,3/3,4/3}
 \filldraw[fill=graphite!18,draw=graphite,line width=.53pt](22*\col-31,11-18*\row) rectangle ++(18,14);
\draw[hi,line width=.7pt,densely dashed,rounded corners=1.3pt](-11.5,-26.7)rectangle (77.5,-9.3);
\end{scope}
\draw[rule](284,5)--(284,97);
\node[fs]at(366,92){Subsets of size six};
\node[ft]at(299,73){All sets};
\node[fe]at(434,73){$\binom{12}6=924$};
\node[ft]at(299,51){Miss a copy};
\node[fe]at(434,51){$3\binom86=84$};
\draw[rule](299,39)--(434,39);
\node[ft]at(299,23){Meet all three};
\node[fe,text=lo]at(434,23){$N_6=840$};
\end{tikzpicture}
\caption{For $r=3$ and $k=4$, each shaded cell belongs to $S$.
On the left six choices of one member per copy are possible.
Keeping the first in each row selects the three dots and fixes $B'$ as the
other three members. On the right no flip can act in the second copy.
A six-element set cannot miss two copies, so the three exclusions are disjoint.}
\label{fig:flip}
\end{figure}
For \(j=|C_\sigma|\), the two subset wires on this side cost
at most
\[
 R\lgz\binom d{b-j}+a\lgz\binom dj
 \le Rb+dR\lgz(3/2)+da\lgz(1+2^{-R/a}),\qquad a=12c_t ,
\]
by the binomial theorem. On each side first sum the subset arrays over \(j\) in a common
subset basis, padding with zeros. \ATGrule{flips}{binsum}{Add in pairs}At the fixed sites \(O,V_\sigma,Z_\sigma\),
\eqref{eq:binsum} costs only \(O(\log(d+1))\) for the whole sum.
Multiply the two sums by \(T_s^r\) before applying the flips.
Choose \(b\) maximizing \(2^{-b}N_b\). Summing these weights
over \(b\) gives \(((3/2)^k-1)^r\), so
\[
 \lgz N_b\ge b+d\lgz(3/2)+r\lgz(1-(2/3)^k)-\lgz(d+1).
\]
Subtract \(2R\lgz N_b\) for the returned wire, divide by \(r\)
and let \(r\) increase. The loss is at most
\[
 -2R\lgz(1-(2/3)^k)+2ka\lgz(1+2^{-k/2})\le96km^{-32}
\]
since \(c_t\le1\), \((2/3)^k\le2^{-k/2}\le m^{-32}\)
and \(-\lgz(1-z)\le4z,\ \lgz(1+z)\le2z\) on \(0\le z\le1/2\).

Under a common dilation by \(\lambda>0\), the same proof gives
\(\prc(\lambda T_s)\ge\prc(\lambda A)+
\lambda(2k|V_+|-96km^{-32})\).
Indeed \(R,a\) both scale by \(\lambda\), so \(R/a\)
and the subset counts are unchanged.
The cost of the sums per copy tends to zero for each fixed \(\lambda\).
\end{proof}

Appendix~\ref{par:mixed} gives a binary constraint for which every mixed
difference matrix is invertible but this price bound fails.

\subsection{A lower bound for the enlarged table}\label{sec:row-cost}
Let \(P_*\) be the sum of the widths of the original holder lists,
one width per packet bit or label bit. Include also, for every cut with
first piece in \([0,M_c)\), the width of the triangle formed by \(O\)
and the two ends, counted \(\lgz M_c\) times.
\begin{theorem}\label{th:cycle}
\(\prc(T^+)\ge P_*+\BB/c+B_0(N-m)-O(n)\).
\end{theorem}
\begin{proof}
Project at \(O\) onto the following assignments. This can only lower the price. In lane \(\nu\) let \(X_p,Y_p\)
be the two vectors of column sums modulo two in part \(p\), including the tail packets. Require
\(X_p\cdot Y_p=s_\nu\) over \(\F_2\) with the same bit in all parts of
this position \(j\). We suppress \(j\) in \(s_{j,\nu}\). Either value is attained using one column per part.
For fixed \(b\), apply the same forward differences as in
\eqref{eq:one-product} to the exterior bits \(q_{*,a M+b}\).
Require the \(i\)-th difference at \(a=0\) to be \(s_{i M+b}\).
The triangular map has diagonal one, so the packet totals
determine the exterior bits uniquely.

Apply \eqref{eq:read-order} in the following order. Each reading retains
the original records and works after any common contraction.
At scale \(0<b\le1\), \eqref{eq:finlabels} and Proposition~\ref{prop:binary}
multiply the lower bounds by \(b\).

\head{The order of recovery}
Take all label group sums first. They form a wire on \(O,P_+\)
of size \(\prod Q_\iota\) and price \(\BB/c\).
Split these totals down to the labels as below. Only now may we
use temporary copies of all labels at the positive sites of
Proposition~\ref{prop:records}, by Section~\ref{sec:equation}.
Take positions in increasing order, lanes in decreasing order.
Treat the joint solution \(s_\nu,(X_p,Y_p)_p\) as one choice. Before proceeding to the next
lane, split all these totals down to the individual packet bits.
Finish each position by taking the row first pieces in
increasing order of degree. Only after all positions do we take
the endpoint first pieces \(R_i\). Their differences involve all
positions. At each cut the preceding choices now fix the
difference, so both ends read its first piece. Each independent
piece contributes its full triangular width per bit.
\head{Splitting label sums and packet totals}
A list \(C\) with sum \(\beta\) modulo \(q\) gives child lists
\(C\cup\{R'\},C\cup\{L'\}\) with totals \(u,\beta-u\).
Here \(q=Q_\iota\) for labels and \(q=2\) for packets.
Taking \(u\) at each split from the root down is a bijective
parametrization given the root totals. Thus these choices
remain independent, as do the joint solutions in distinct
lanes. Each child list holds all letters below it, so given
\(\beta\) we can read \(u\) throughout the union.
The new choice contributes \(W(C,L',R')\lgz q\).
By \eqref{eq:min}--\eqref{eq:children} this pays for the increase
in widths up to \(c_t/(2H^4)\) per bit. Intermediate widths
cancel. Label lists start at \(\{O\}\), of width zero. Each group
loses at most \((n_c+1)\lgz Q_\iota/(2H^4)\) bits, totalling
\(o(n)\) by \eqref{eq:counts} and \(n_c+1\le m^{1402}\).

\head{Reading the joint solution}\phantomsection\label{par:lane-separation}
The column totals are at \(O,V_\sigma,\delta G_\sigma\) on their
respective sides.
Pascal's rule gives \(\wh f_i=\sum_{a=0}^i\binom ia f(a)\)
over \(\F_2\). At \(\nu=i M+b'\) take
\(S=\{a M+b':0\le a\le i,\ \binom ia\text{ odd}\}\)
using the grid at \(j\). Then \(\Sigma_S q_{*,j}\equiv s_\nu\bmod2\).
Since \(\chi_{aM+b'}\le\chi_\nu\),
every required receiver lies at least as far as \(b_\nu D\).
The \(q_{*,t}\) at \(t<j\) are determined by earlier choices,
as the prescribed differences determine the entire list.

\phantomsection\label{par:ray-update}In \eqref{eq:kernel}, terms with \(t<j\) are known from those
choices and can be placed at \(D\). For \(t\ge j\) the
corrections suffice modulo
\(2\Lambda_t\) since \(2^{j+1}\mid 2\Lambda_t a_t\).
Only these terms remain for \(t>j\). At \(j\) write \(\Sigma_S\mathcal Q_{j\ell}\bmod2\)
from \eqref{eq:one-product} as the bilinear form \(R(X,Y)\) in
the two full packet vectors on the positive and negative sides,
respectively, regardless of factor order.
With all lanes above \(\nu\) set to zero, giving \(x,y\), the matching
terms alone remain. Each column uses every opposite pair once,
so its sum is the product of its two totals. Summing over columns
gives \(R(x,y)=X_p\cdot Y_p=s_\nu\). The two copies of \(R(X,y)\) cancel in \(\F_2\), giving
\[
   R(X,Y)\oplus s_\nu
       =R(X,Y\oplus y)\oplus R(X\oplus x,y).
\]
The XORs \(Y\oplus y\) and \(X\oplus x\) erase the lanes up to \(\nu\).
The higher lanes are known, so \(V_+\) computes the first term from \(X\),
and \(V_-\) the second from \(Y\). Since \(2^j a\bmod 2^{j+1}\) depends only on the parity of \(a\),
the two bits multiplied by \(2^j\) sum modulo \(2^{j+1}\) to
\(2^j(\Sigma_S\mathcal Q_{j\ell}-\Sigma_S q_{*,j})\) in \eqref{eq:kernel}.
For midpoint \(t_0\), the deviation
of \(V_\sigma\cdot P_z\) from 12 throughout the part is at most
\((12|t_0|+6v)|z-t_0|/(1+t_0^2)<.12\).
Together with Proposition~\ref{prop:records} this supplies all
terms of \eqref{eq:kernel}. Thus Section~\ref{sec:lower} reads
\(2^j s_\nu\) modulo \(2^{j+1}\) at \(b_\nu D\), determining \(s_\nu\).
\head{Price per lane}\phantomsection\label{par:one-lane}
First price the column sums and \(s_\nu\) within each packet block.
Start with \(s_\nu\) on
\(O,b_\nu D\) at cost \(b_\nu\). Add \(X_p,Y_p\) on \(O,V_\sigma\)
for each part subject to their inner product equalling the same \(s_\nu\).
They contribute their widths up to \(96km^{-32}\) by
Proposition~\ref{prop:binary}. Add \(\delta G_\sigma\), losing
at most \(\delta c_t\) per bit relative to its new width.

The other widths are paid by the splits. In each part
the loss from the sum of the packet widths is at most
\begin{equation}\label{eq:split-total}
             k(96m^{-32}+2\delta+(n_c+1)/H^4)\le3km^{-6}.
\end{equation}
Here \(n_c+1\le m^{1402}\) gives
\((n_c+1)/H^4\le m^{-7}\) since \(H=m^{10^6}\).
There are \(O(J)\) parts and \(k=64J\). The loss per lane over
all positions is \(O(NJ^2m^{-6})=o(1)\). Summing the costs of
the common bits gives \((N-m)B_0\).
\end{proof}

\subsection{Cancellation of the common widths}\label{sec:incremental}
\phantomsection\label{sec:split-costs}
\begin{proof}[Proof of Proposition~\ref{prop:assembly}]
Use the unrestricted table to bound \(\HH(T)\). Each packet bit and label bit costs
at most its original width in bits. Each exterior bit costs at most
\(4/T_0=4/m^2\) bits for its two copies.
For each row or endpoint cut at \(X_\pm=C\pm L V\) send
independent integers from \(O\) in \([0,M_c)\) and \([-T,M_c+T)\). Impose the cut equations at \(O\).
Each second piece is unique and in range, so each assignment occurs once.
In natural units, \eqref{eq:min} with just \(O\) and \(2T/M_c\le L^{-3}\)
bound the excess over \(W(O,X_+,X_-)\log M_c\) by
\begin{equation}\label{eq:splitcost}
 \frac{|C|^2\log M_c}{2L|V|}
 + |X_-|\log(1+L^{-3})
 =O(m^{12}\log M_c/L).
\end{equation}
Here \(|C|,|V|\le m,\ |V|\ge m^{-10}\). On rows use
\(U_{\alpha_i}\cdot n_s(p)=\gamma p>\delta/3\) and
\(|n_s(p)|\le m^3\) since \(p=\tau-st\) gives \(n_s(p)=(p,t\tau+s)\).
Endpoints use unit vectors.
Per lane there are at most \(4mNm^{4500}+m^{1404}\) cuts,
all of length parameter \(H\), with \(\log M_c=O(N)\). Their excess
is \(o(1)\), as is the exterior bit cost \(4N/m^2\).
\ATGrule{width}{finlabels}{Share a bit}Both fields give the same price per shared bit. By Theorem~\ref{th:cycle},
\begin{equation}\label{eq:digitwidth}
 \HH(T)\le \ATGtext{cP_*}+O(n),\qquad
 \JJ(T^+)\ge \ATGtext{cP_*}+\BB+B_0(N-m)c-O(n).
\end{equation}
Subtract, deduct \(\BB\) and use \(B_0\ge n/5\).
\end{proof}

\proofgroup{sec:wire-sums}{sec:auxiliary-account}{An upper bound from divisibility of coefficients}
\keepspace{12}
\section{Powers and coefficient arrays}\label{sec:wire-sums}\label{sec:reconstruct}
To prove Proposition~\ref{prop:table-upper} we keep the unrestricted
records of \(T\). We first price the transmission of powers over \(\Q\).
We reduce the resulting integral tensor in Section~\ref{sec:extraction}.
\subsection{Fixed totals in a coefficient array}\label{sec:output-rows}
Take rows on the output integers \(y_\nu\) and on the group sums
\(X_\iota\) of \eqref{eq:group-integer}. Row \(i\) uses one integer
\(z_i\) and one formal variable \(Y_i\). Define
\[
        A_z(d,e)=[Y^e](z-Y)^d .
\]
On each assignment multiply the \(A_{z_i}(d_i,e_i)\),
retaining all records of \(T\). Incompatible records give zero.
Even rows on the same integer have distinct variables.

Take \(k\ge1\) copies and prescribe the total \(D_j\)
for each power and extraction index \(j\).
The index at
its site records the ordered list of \(k\) nonnegative integer degrees
with that total. The individual degrees may vary. Retain all the ordinary records in each copy.
Multiply the single-copy entries, using zero for incompatible
records. Call the resulting finite array a \emph{sector}.

For a nonzero sector \(U\) give index \(j\) score \(\omega_j\) per degree.
We compare the rates
\begin{equation}\label{eq:pressure}
         r_Q(U)=\frac1k\left(Q(U)+\sum_j \omega_jD_j\right).
\end{equation}
In the application take \(Q=\HH\) over \(\Q\) or \(Q=\JJ\) over \(\F_2\).
The wire calculation needs only (i)--(iii) of Theorem~\ref{th:prefix}, allowing length
to be any seminorm \(L(v)\) of the displacement \(v\).
Section~\ref{sec:quadratic-form} uses it to prove the metric is Euclidean.
Here \(L(v)=|v|\) in the application to primes.
At the same \(k\), rates add on products with separate indices.
For a fixed sector we may interpolate bounds by joint convexity
in the positions and linearity in the scores.

\begin{lemma}\label{lem:sector}
In a fixed sequence of local matrices applied in each copy,
suppose each input degree is bounded by a constant times one
plus the sum of the output degrees, even in terms that cancel.
For requested totals \(O(k)\) every earlier total is \(O(k)\).
To bound price plus score, bound it on all inputs, add the possible
increases in score and allow \(O(\log(k+1))\) in all for grouping.
\end{lemma}
\begin{proof}
Sum the degree bounds over copies, working backwards.
At each step group by input totals. Each group is a local
image of a single sector. A nonzero group has a contributing term,
so its score comparison applies. The number of steps and indices is fixed, so there are only
polynomially many groups. \ATGrule{groups}{binsum}{Add in pairs}Pair terms using \eqref{eq:binsum}. A star of wires supplies a shared
bit at bounded cost, so all rounds cost \(O(\log(k+1))\).
For interpolation take a common upper bound over the endpoints.
\end{proof}

\subsection{The charge of a wire}
A pair \(A=(x,b)\) specifies a site and an intercept.
At scale \(t>0\), a power at \(A\) supplies \(X^n\) with score \(bn/t\).
A row at \(B=(y,c)\) extracts \([X^j]\) with score \(-cj/t\).
Since \([X^j]X^n=\ind_{j=n}\), the lists must match entry by entry.
For total \(m\) they have \(M_k(m)=\binom{k+m-1}m\) choices by
inserting \(k-1\) dividers among \(m\) marks.

Write \(A-B=(v,-a)\), \(a>0\), and \(d=L(v)\).
For \(d>0\) put \(z=e^{-a/(td)}\).
\ATGgeom{wire}{wire}{Wire price}The matched lists form one \(M_k(m)\)-letter wire. Its rate is
\begin{equation}\label{eq:hingevalue}
     \frac{\ATGtext{d\log M_k(m)}-am/t}{k}
        =\frac dk\log\big(M_k(m)z^m\big).
\end{equation}
For a fixed cutoff \(K\), choose \(m\le kK\) maximizing this weight.
Restricting each degree to \(0,\ldots,K\) gives at most \(kK+1\)
totals. Removing the restriction gives
\begin{equation}\label{eq:wire-list}
   \frac{(1+z+\cdots+z^K)^k}{kK+1}\le M_k(m)z^m\le(1-z)^{-k}.
\end{equation}
Every rate is therefore at most
\begin{equation}\label{eq:hinge}\ATGpoint{eq:hinge}
     \phi(v,-a)=d\,b_t(a/d),\qquad b_t(s)=-\log(1-e^{-s/t}).
\end{equation}
The chosen rate falls short by at most
\(-d\log(1-z^{K+1})+d\log(kK+1)/k\).
Choose \(K\) large, then \(k\) large. This works uniformly for
\(0<d\le B\) by using \(B\) in both error terms.
At \(d=0\) take total zero and charge zero.
The charge is positively homogeneous in \((v,-a)\).

\head{Powers at different scales}
For a line \(F(s)=as+h\), taking a \(p\)-th power multiplies the
intercept by \(p\). More generally a sum or maximum of heights
transforms by \(f(s)\mapsto p f(s/p)\) when each constituent line
is transformed this way. For any bounded Borel function \(f\) supported
on a compact subset of \((0,\infty)\),
\begin{equation}\label{eq:invariance}
        \int_0^\infty p f(s/p)\frac{\dd s}{s^2}
               =\int_0^\infty f(u)\frac{\dd u}{u^2}.
\end{equation}
Suppose a locally finite positive Borel measure \(\mu\) satisfies
\eqref{eq:invariance} for every prime \(p\) and every such \(f\).
Interval indicators give \(\mu(pI)=\mu(I)/p\).
Iteration and inversion extend this to positive rationals.
Summing over \([2^j,2^{j+1})\), \(j\ge0\), gives \(C=\mu([1,\infty))<\infty\).
Thus \(\mu([x,\infty))=C/x\) for positive rational \(x\), hence for
all \(x>0\) by monotonicity. Subtract tails to get \(\dd\mu=C\dd s/s^2\).
Section~\ref{sec:area} derives the weight directly from \eqref{eq:hinge}.

\subsection{Powers and sums}\label{sec:sectors}\label{sec:reads}
For an assignment \(\ell\) of a centred table use powers of
polynomials \(u_j(\ell,Y)\) at pairs \(A_j\) and extract in the
variables \(Y_i\) at \(B_i\). Write \(A(P)=x\cdot P+b\) for
the height of \(A=(x,b)\). In one copy with compatible records use
\begin{equation}\label{eq:bosearray}
 [Y^{\mathbf d}]\prod_j u_j(\ell,Y)^{n_j},\qquad
 \text{score }\frac1t\left(\sum_j A_j(0)n_j-\sum_i B_i(0)d_i\right).
\end{equation}
Multiply before extraction. Each copy has separate variables.
Exponent zero gives one. For integer coefficients extraction commutes
with reduction.

To \emph{supply} a polynomial at a pair is to append its powers while
retaining the old indices. A cost \(c\) turns a common bound \(R\) on
input rates into \(R+c+o(1)\) on output rates.
Zero cost preserves the bound in the limit, even for interpolation.
A sum \emph{reaches} a height on a region if each term has a fixed
pair attaining at least that height throughout the region.
A positive margin is a uniform positive lower bound on the excess.

Fix sites, intercepts, scale and operations before increasing \(k\).
For totals \(O(k)\), grouping costs \(O(\log(k+1)/k)\) per copy.
For finitely many returned wires the errors in \eqref{eq:wire-list}
can be made arbitrarily small at all sufficiently large lengths.

\begin{lemma}\label{lem:taps}
We can supply the following at zero cost.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A polynomial available at \(A_1,\ldots,A_s\) can also be supplied at
\(A\) if \(A(P)\le\max_j A_j(P)\) for every direction \(P\).
\item A row variable at its own pair.
\item A linear combination at a common pair, including zero at any pair.
\item A product at a common site, with the intercepts added.
\item Any function of a record at its site with intercept zero.
\end{enumerate}
\end{lemma}
\begin{proof}
Add the exponents to duplicate a power.
\ATGgeom{place}{convexity}{Convexity}Joint convexity in the sites and linearity of the score give the
same bound throughout the hull of the pairs. We may lower the power intercept.
For (i) add the downward ray to this hull. If the target \(c\) were outside,
choose its nearest point \(a\) in the sum by minimizing over the compact
hull after the optimal downward shift. Differentiating squared distance
towards any point \(b\) of the sum gives \((c-a)\cdot(b-a)\le0\).
The separating normal \(c-a\) has last coordinate nonnegative
because of the ray. If zero, increase it slightly, retaining strict
separation from the finite list. Normalize to \((P,1)\), contradicting
domination.

For (ii) subtract the power exponent from the degree to be extracted,
using zero for negative indices. Addition uses \(r+s=n\) with
coefficient \(\binom nr\), multiplication uses \(r=s=n\), and scaling
by \(c\) multiplies by \(c^n\), also when \(c\) is a recorded value
in (v). Scores agree and the degrees used grow at most linearly, as required by
Lemma~\ref{lem:sector}.
\end{proof}
Rule (v) continues through segment and local instructions.
On a segment apply (i) to the same function at both ends.
For a function of two local records use
\(g(x,y)=\sum_a\ind_{x=a}g(a,y)\) over the finite range of \(x\),
then (iii),(iv).

\subsection{Sending powers and returning a row}
To send \(x\) from \(B\) to several destinations, use an independent
\emph{matching row} with powers of \(Y\) there and extraction at \(B\).
If the requested exponents sum to \(j\) in one copy, match the extraction
index with a copy of the power index for \(x\) at \(B\).
This gives \(\sum_e x^e[Y^e]Y^j=x^j\). The scores at \(B\) cancel.
Pay the rate of the matching row with extraction total equal to the
sum of the requested totals. For one destination \(A\) of lower
intercept this costs at most \(\phi(A-B)\).

\begin{lemma}\label{lem:refund}
Suppose a fresh row \(Y\) at \(B\) has powers of \(Y\) on a list
and of \(Y+x\) on a second list, with \(x\) independent of \(Y\).
We may keep \(x\) on the second list and return the matching row
on the first, prescribing its totals.
\end{lemma}
\begin{proof}
Keep just these additions. For example \(Y(Y+x)=Y^2+xY\)
returns \(x\) at degree one. For exponent sums \(i,j\),
\([Y^d]Y^i(Y+x)^j\) vanishes for \(d<i\) and gives \(x^j\) for
\(d=i\). Take the same total for \(d\) and \(i\).
Every nonzero entry then has equality in each copy.
The sector is the desired product, so deduct the actual rate of
the returned row.
\end{proof}

\subsection{Keeping both parts of a sum}\label{sec:masks}
Take \(B(0)>C(0)>A(0)\) and suppose \(u\) is supplied at \(C\).
Send a fresh variable \(Y\) from \(B\) to \(C\), then \(u-Y\) from
\(C\) to \(A\). This keeps both parts at \(C\).
The power index for \(u-Y\) at \(A\) is the \emph{head}.
Keeping only the fresh row and the head among the new indices
gives at \(u=0\) a \emph{reference} wire, since
\([Y^d](-Y)^h=(-1)^h\mathbf1_{d=h}\) with fixed sign per sector.

\begin{lemma}\label{lem:two-transfers}
Let \(B(0)>C(0)>A(0)\).
If \(u=u_A+u_B\) is supplied at \(C\) and its parts at \(A,B\), we may
supply both at \(C\) \ATGgeom{return}{product}{Additivity}for at most
\begin{equation}\label{eq:relay}
                \phi(C-B)+\phi(A-C)\mathbin{\ATGtext{-}}\ATGtext{\phi(A-B)}.
\end{equation}
\end{lemma}
\begin{proof}
With a fresh row \(Y\) at \(B\) send \(u_B+Y\) to \(C\), then
\(u-(u_B+Y)=u_A-Y\) to \(A\). Subtract it from \(u_A\) there. Thus \(Y\) is available at \(A\), while
\(u_B+Y\) is at \(C\). Lemma~\ref{lem:refund} returns the wire from \(B\)
to \(A\) using \eqref{eq:wire-list} and gives \(u_B\) at \(C\).
Subtract to obtain \(u_A\) there.
\end{proof}
The charge vanishes for proportional displacements in the same direction.

\head{Splitting at distant sites}
In the Euclidean plane move the endpoints far apart to make
this excess small at several pairs \(C\) at once.
Fix an affine function \(q\) with \(q(0)<0\), a pair \(J\)
and a finite list of old pairs \(C\). Put
\[
                 A=J+Mq,\qquad B=J-Mq .
\]
For large \(M\), every \(C\) satisfies \(A(0)<C(0)<B(0)\).
As \(M\) grows, \eqref{eq:relay} tends to zero for each \(C\). Indeed the
displacements are \(Mq\pm(C-J)\), so by homogeneity and
differentiability at \(q\) the linear terms cancel.
At zero spatial displacement use \(\phi(x,-c)\le t|x|^2/c\) since
\(\log(1+1/(e^a-1))\le1/a\) for \(a>0\).

Choose \(M\) before increasing \(k\). Through the first \(C\)
we pay the charge \(\phi(A-B)\) of one reference plus
\eqref{eq:relay}. The two parts
are now available at \(A,B\). At each further pair use a fresh
temporary row for the same parts and return its wire,
paying only \eqref{eq:relay}.

\section{Prime bounds on a common coefficient array}\label{sec:heights}
\subsection{One integer array at all primes}\label{sec:height}
For a nonzero integer \(u\), the identity
\(\sum_p v_p(u)\log p=\log|u|\) counts its size only once.
An integer array can have no common prime divisor and still lose
rank modulo several primes. We will bound the combined loss by
decomposing the same array in a different way at each prime.

\begin{theorem}[Simultaneous prime bounds]\label{th:rough}
There is a pair \(\HH,\JJ\) as in Theorem~\ref{th:prefix} with the
following additional property. Take a nonzero integer tensor \(U\)
on a finite nonempty set \(S\) and fix \(\lambda>0\).
For each of finitely many primes choose a possibly empty product \(G_p\)
of wires on \(S\) and a decomposition
\begin{equation}\label{eq:expansion-at-p}
                    X_p=UG_p=\sum_{i=1}^{\ell_p}R_{pi}
\end{equation}
into nonzero rational tensors. Write \(v_p(R)\) for the minimum
\(p\)-adic valuation of a nonzero entry of \(R\), with \(v_p(p)=1\).
Put
\begin{equation}\label{eq:local-saving}\ATGpoint{eq:local-saving}
 d_p=\min_i\{\ATGtext{\HH(X_p)-\HH(R_{pi})+\lambda v_p(R_{pi})\log p}\}
                             -W(S)\log\ell_p .
\end{equation}
Then, summing over the selected primes,
\begin{equation}\label{eq:rsum}\ATGpoint{eq:rsum}
                \ATGtext{\sum_p d_p\le\lambda\log\|U\|_1} .
\end{equation}
Here \(\|U\|_1=\sum_\alpha |U_\alpha|\) sums over all entries. As in \eqref{eq:finlabels},
\(W(S)\) is half the convex hull perimeter, counting a segment twice and a point as zero.
\end{theorem}

\ATGrule{local}{local-saving}{Add before minimizing}Add the two contributions in \eqref{eq:local-saving}
for each term \emph{before} taking the minimum.
A term of low valuation may still have low price.
For a single term and no wires, \(d_p=\lambda v_p(U)\log p\).

The wires and the decomposition may vary with \(p\).
The array \(U\), the price \(\HH\) and the multiplier \(\lambda\) stay fixed.
Section~\ref{sec:finite-comparison} proves \eqref{eq:rsum} by combining congruences.
Appendix~\ref{sec:from-atg} derives it from adelic comparison.

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{A matrix with unit entries at two primes.}\enspace
At two sites a unit distance apart the geometric price of a matrix
of rank $r$ is $\log r$, by local equivalence to a wire.
With $u=(1,1,1,1)^\top$, $v=(1,-1,1,-1)^\top$, take
\[
 \begin{aligned}
 U&=6I_4+3uu^\top+2vv^\top\\
  &=3uu^\top+2(3I_4+vv^\top)
   =2vv^\top+3(2I_4+uu^\top).
 \end{aligned}
\]
Its entries are $1,5,11$ (Figure~\ref{fig:matrix}). \ATGrule{product}{rsum}{Count the size~once}At $p=2$ use the first decomposition into
two terms, at $p=3$ the second. The rank-one term costs zero and has
valuation zero. The other term has full rank and valuation one.
Since $U$ also has full rank, with $\lambda=2$ we obtain
\[
 d_p=\min\{\log4,\,2\log p\}-\log2=\log2
 \qquad(p=2,3).
\]
Together these two \(d_p\) contribute \(2\log2\) to the left of
\eqref{eq:rsum}, although \(v_2(U)=v_3(U)=0\). Appendix~\ref{sec:from-atg} computes the exact local losses.
\end{minipage}\par\smallskip

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,128);
\foreach \x/\side/\lab in {50/2/{U\bmod 2=uu^{\mathsf T}},219/0/U,388/3/{U\bmod 3=2vv^{\mathsf T}}}{
 \begin{scope}[shift={(\x,91)}]
   \node at(0,26){$\lab$};
   \foreach \i in {0,...,3}{
    \foreach \j in {0,...,3}{
     \pgfmathtruncatemacro{\val}{\i==\j?11:(mod(\i+\j,2)==1?1:5)}
     \ifnum\side>0\relax
       \pgfmathtruncatemacro{\val}{mod(\val,\side)}
     \fi
     \ifnum\val=11\relax\def\tile{graphite!27}\else
      \ifnum\val=5\relax\def\tile{graphite!13}\else
       \ifnum\val=2\relax\def\tile{hi!19}\else
        \def\tile{white}
       \fi
      \fi
     \fi
     \filldraw[fill=\tile,draw=rulegray,line width=.38pt](-40+20*\j,-9-18*\i)rectangle++(20,18);
     \node at(-30+20*\j,-18*\i){$\val$};
    }}
   \draw[graphite,line width=.65pt](-40,9)rectangle(40,-63);
   \ifnum\side=0\relax
    \node[fi] at(0,-78){rank $4$ over $\Q$};
   \else
    \node[fi] at(0,-78){rank $1$ over $\F_{\side}$};
   \fi
 \end{scope}
}
\draw[edge] (168,64)--(102,64)node[midway,above=5pt]{$p=2$};
\draw[edge] (270,64)--(336,64)node[midway,above=5pt]{$p=3$};
\end{tikzpicture}
\caption{Reduce the central matrix at two different primes. The rows agree on the left
and alternate in sign on the right.
Every entry of $U$ is a unit at both primes. In each decomposition the
term of valuation zero has rank one over $\Q$, so it already has price zero
before reduction.}\label{fig:matrix}
\end{figure}

\subsection{Changing both intercepts of a row}\label{sec:exceptional}\label{sec:degree-cost}
Fix a scale \(\kappa>0\), the parameter \(t\) of \eqref{eq:bosearray}.
In \(k\) copies of the array of Section~\ref{sec:output-rows} fix the totals
\(A_i,E_i\) of the power and extraction indices on each row \(i\).
Write \(D_i=A_i-E_i\). A nonzero sector \(\mathcal U\) has
\(D_i\ge0\) and uses exactly \(D_i\) factors of \(z_i\), since each
nonzero entry uses \(d-e\) in a copy with indices \(d,e\).
For a direction \(P\), write \(s=D\cdot P\). Specify a power pair
\(F_i\) and an extraction pair \(G_i\) by affine functions of \(s\),
so that the site is the slope times \(D\). Take the rate and its supremum
\begin{equation}\label{eq:rv}
 r_0(\mathcal U)=\frac1k\left(\HH(\mathcal U)+
 \frac1\kappa\sum_i\big(F_i(0)A_i-G_i(0)E_i\big)\right),
 \qquad R_0=\sup_{\mathcal U} r_0(\mathcal U)
\end{equation}
over nonzero sectors of all lengths. A simultaneous increase \(h\) of
both intercepts adds \(hD_i/(k\kappa)\). We assign row \(i\) a size
allowance \(H_i\) and a deduction \(C_i\) from primes.
For tested rows we will pay for exactly \(D_i\) factors.

Use \(L=H^2\), \(\epsilon=L^{-3}\). Set \(H_i=H_y=Nc+C_yJ\)
for outputs and \(H_i=H_A=C_AJ\) for auxiliary rows. Take the absolute
constants \(C_y,C_A\) large enough that
\(|z_i|e^{-H_i}\le\epsilon e^{-\epsilon}\) for all assignments.
This is possible by \eqref{eq:cut-sum}, \(X_\iota\le H^{130}\)
and \(\log(1/\epsilon)=O(J)\). In particular
\begin{equation}\label{eq:allow}
  |z_i|e^{-H_i}+e^{-\epsilon}\le(1+\epsilon)e^{-\epsilon}<1 .
\end{equation}
Indeed, for one copy of the row, the weighted sum of absolute entries is
\[
 \sum_{e=0}^d |A_{z_i}(d,e)|e^{-H_i(d-e)-\epsilon e}
       =\big(|z_i|e^{-H_i}+e^{-\epsilon}\big)^d.
\]
By \eqref{eq:allow} we may sum over \(d\), multiply over rows and sum over the
finitely many assignments. Let \(C_0\) be the logarithm of the result.
In \(k\) copies the weight is constant on each sector. Thus
\[
       \log\|\mathcal U\|_1\le kC_0+\sum_i(H_iD_i+\epsilon E_i).
\]
Define \(r_1,R_1\) by \eqref{eq:rv}, keeping the sites and arrays but taking
\begin{equation}\label{eq:reprice}
        F_i'=F_i+H_i-C_i,\qquad G_i'=G_i+H_i-C_i-\epsilon .
\end{equation}
Thus the change of score is
\(\kappa^{-1}\sum_i((H_i-C_i)D_i+\epsilon E_i)\).
Here \(\epsilon E_i\) pays for the binomial coefficients.
We prove \(R_0\le R_1+O(1/\kappa)\) for fixed rows.
The original scores allow recovery. The new scores bound the cost in terms of \(G(X)\).

\subsection{The auxiliary rows}\label{sec:row-allocation}
Use one row for each \(X_\iota\), with \(C_i=0\).
At a near centre \(u\in[1,2]\), the prime test uses \(X<pu<2X\).
The interval \([l,R]\) of the group must bracket
\(pu/(2m\gamma_\iota)\) for the early positions. For late ones a
larger ratio is needed in \eqref{eq:lift-cut}. Take
\begin{equation}\label{eq:initial-bands}
 [l,R]=\begin{cases}
 [X/(2m\gamma_\iota),X/(m\gamma_\iota)] & 2j<N,\\
 [X/(16m\gamma_\iota),mX/(16\gamma_\iota)]&2j\ge N .
 \end{cases}
\end{equation}
Both choices have \(R=Q_\iota l\). For \(V=V_*\) take
\begin{equation}\label{eq:aux-tent}
       F_i=Vs-(V-256m)l,\qquad G_i=(V+256m)R-Vs.
\end{equation}
At the power site \(VD\) we shall recover \(X_\iota\bmod Q_\iota\).
The intercepts give the identity
\(Q_\iota(V-256m)l+(V+256m)R=2VR\).
The cost beyond the residue allowance will depend on
\[
      \sum_\iota 1/l_\iota
             \le(16m/X)\sum_\iota\gamma_\iota=O(nm^2J^3/X)
\]
by \eqref{eq:counts}.

\subsection{The two lists for each output}\label{sec:row-nodes}
Use two finite lists on \(y_\nu\). Put \(\chi=\chi_\nu\).
The two lines of each row meet at a centre \(s_i\) with height \(h_i\).
\begin{equation}\label{eq:long-lines}
        F_i=h_i+L(s-s_i),\qquad G_i=h_i-L(s-s_i).
\end{equation}
At a prime requested by this row write \(n_{ip}\) for the order.
All unspecified orders are zero.

\head{Near rows}
Take \(u=1+j/(32L)\), \(0\le j\le32L\), with
\[
 s_i=\chi u,\quad h_i=3u/4,\quad
 n_{ip}=m\ \ (X<pu<2X),\qquad C_i=mS_X(u).
\]
This list samples the interval of integration in \eqref{eq:triangle}.
The order \(m\) will be supplied by translated rows on the integer table.

\head{Distant rows}
Taking \(a=1,b=2\) in Section~\ref{sec:scales} gives
\(\sum_{x/2\le p\le x}\log p\sim x/2\).
Fix \(m,X,H_y\). Choose \(A>4X\) so that for every \(x\ge A\)
the sum is at least \((1/2-1/m)x\) and \(H_y\le x/m\). Thus
\begin{equation}\label{eq:far-funds}
              \sum_{x/2\le p\le x}\log p\ge H_y+d_*x,\qquad d_*=\tfrac12-2/m.
\end{equation}
No rate is needed. Put \(k_{\rm f}=1+\lceil 2Lm(q_0-1)\rceil\) and
enlarge \(A\) to at least \(k_{\rm f}\). Place \(k_{\rm f}\) equally spaced
points on \([A,q_0A]\), including both ends.
Consecutive points satisfy \(2L(x'-x)\le A/m\le x/m\).
Use
\[
 s_i=\chi x,\quad h_i=d_*x,\quad n_{ip}=p\ \ (x/2\le p\le x),
                      \qquad C_i=H_y+d_*x .
\]
Raising near powers to \(p\) will supply these orders. The two lists
use disjoint sets of primes. Hence all rows tested at a fixed \(p\)
use one order \(n_p\), either \(m\) or \(p\), and
\begin{equation}\label{eq:heavy}
                      C_i\le\sum_p n_{ip}w_p .
\end{equation}
The endpoint ratio of \([A,q_0A]\) gives the modulus \(q_0\)
needed to extract a whole output. After \eqref{eq:reprice} the two
lines there are \(L(s-\chi x)\) and \(L(\chi x-s)-\epsilon\).
Their minimum is everywhere negative.
Figure~\ref{fig:power} shows the roles of the two intervals.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,153);
\draw[rule](218,6)--(218,86) (218,102)--(218,148);
\node[fs]at(102,144){Near row at \(u=x/p\)};
\node[fs]at(329,144){Distant row at \(x\)};
\begin{scope}[shift={(14,42)}]
 \draw[axis](0,0)--(183,0) node[right=2pt]{\(s\)};
 \draw[guide](40,0)--(40,45);
 \fill[lo!11](10,0)--(40,45)--(70,0)--cycle;
 \draw[draw=lo,line width=1.15pt](10,0)--(40,45)--(70,0);
 \node[figdot,fill=lo]at(40,45){};
 \node[fmath,text=lo]at(40,57){\(3u/4\)};
 \node[fmath]at(40,-11){\(\chi u\)};
 \node[ft,fi]at(90,20){slope \(\pm L\)};
 \draw[edge] (55,52)--(226,52);
 \node[fi,fill=white,inner sep=3pt]at(149,52){\(F(s)\mapsto pF(s/p)\)};
\end{scope}
\begin{scope}[shift={(232,42)}]
 \draw[axis](0,0)--(184,0)node[right=2pt]{\(s\)};
 \draw[guide](88,0)--(88,79);
 \draw[lo,line width=1.05pt](38,0)--(88,75)--(138,0);
 \fill[hi!13](58,0)--(88,45)--(118,0)--cycle;
 \draw[hi,line width=1.02pt](58,0)--(88,45)--(118,0);
 \node[figdot,fill=lo]at(88,75){};
 \node[figdot,fill=hi]at(88,45){};
 \node[fe,fmath,text=lo]at(78,77){\(3x/4\)};
 \node[fmath,text=hi]at(145,34){\(d_*x\)};
 \node[fmath]at(88,-11){\(\chi x\)};
 \draw[guide](88,75)--(145,75)(90,45)--(145,45);
 \draw[graphite,{Stealth[length=3pt]}-{Stealth[length=3pt]}](145,45)--(145,75);
 \node[ft,fi]at(150,60){margin};
\end{scope}
\node[fmath]at(105,9){\(Y_u\ \text{and}\ y-Y_u\ \text{available}\)};
\node[fmath]at(329,9){\((y-Y_u)^p+Y_u^p\equiv y\pmod p\)};
\end{tikzpicture}
\caption{The green lines at the right are the two near heights after taking
\(p\)-th powers. They have the required slopes and exceed the distant
heights (brown). The diagram uses separate local scales and shows an exact
match \(u=x/p\). Section~\ref{sec:adjacent-powers} bounds the loss on
rounding to the grid. The prime testing the distant row is outside the
near test list.}
\label{fig:power}
\end{figure}

In both lists and in the auxiliary rows, both before and after
\eqref{eq:reprice}, the power intercept is negative and the extraction
intercept positive. Indeed \(L\gg H_y\), the near sums are
\(O(\log X)\) by counting all integers, and \(l\gg X/m\).
Two wires from \(O\) per row therefore bound both suprema. Send the two
degree lists separately and form the actual coefficients at \(O\),
which holds the assignment. The zero totals give a nonzero sector.
All parameters so far precede the choice of \(\kappa\).

\section{Combining price and divisibility at each prime}\label{sec:divisibility}
Fix a listed prime \(p\). Only rows in \(I_p=\{i:n_{ip}>0\}\)
are tested. They all use \(y_\nu\) for some lane, with the same order
\(n_p\). A near test may use the auxiliary rows. A distant test may
use the near rows. In either case a replacement uses no tested row
variable.

\subsection{Orders of the errors}\label{sec:finite-tags}
At a near prime pad each auxiliary array with zeros as in
\eqref{eq:projection}, dividing both intercepts by \(p\).
We recover a prescribed coefficient at indices \(pd,pe\).
Every nonzero padded input sector has the original score and price,
by relabelling. At padded indices \((d,e)\), the action \(W^a Z^b\)
reads \((d+a,e-b)\), with negative indices giving zero.
The input score minus the target score is
\((aF_i(0)+bG_i(0))/(p\kappa)\). This is precisely the score of
the two powers at the pairs with divided intercepts. Use identities on the full arrays before restricting
input totals. The shifts commute with one another and with recorded
values. Multiplication by a fresh variable acts by shifting the
extraction index backwards. The operations of Section~\ref{sec:reconstruct}
therefore apply, with the total input degrees bounded linearly by
the output degrees and the numbers of requested shifts.

For divisibility, expand in formal variables \(U=X_\iota-W-Z,Z\)
for each auxiliary row, of weights one and zero. A new variable
introduced by splitting a sum will be given a nonnegative integer
weight. An expression has order at least \(a\) if every nonzero
monomial after expansion on each assignment has weight at least \(a\).
Write \(u\equiv_a v\) when their difference has this property.
All polynomials used for this test have integer coefficients.
If a new variable of weight \(b\) is extracted to degree \(j\), it
accounts for \(bj\) of the weight. For the remaining order \(a'\),
Lemma~\ref{lem:projection} gives
\[
              p\,v_p(\text{nonzero entry})\ \ge\ a'-h_p(p-1),
\]
where \(h_p\) counts auxiliary rows. Indeed take complete blocks of \(p\)
in each \(U\), separately for each row and copy. At a distant prime
we need no padding or new variables. Order \(p\) there means ordinary
coefficientwise divisibility by \(p\), so we take \(h_p=0\).

\subsection{The local input to the comparison}\label{sec:local-multiplicity}
At each prime we will supply actions \(u_i,v_i\) for \(i\in I_p\)
on the untested data. They must work together, retaining all
original indices. We require
\begin{equation}\label{eq:local-replacement}
     z_i\equiv_{n_p}u_i+v_i,\qquad
     u_i\ \text{at }F_i+\delta_{ip},\qquad
     v_i\ \text{at }G_i+\delta_{ip},\qquad \delta_{ip}>0 .
\end{equation}
Here \(z_i=y_\nu\). Margins are fixed before \(\kappa\).
Allow added variables \(Z_j\) of weight \(b_j\), retained with
heads \(w_j-Z_j\), where \(w_j\) has order at least \(b_j\)
and uses only the untested data and earlier new variables.
The permitted cost is the sum of the head reference charges plus
arbitrarily small positive excess, for every \(\kappa\).
Section~\ref{sec:k9-input} establishes these conditions.

\begin{theorem}\label{th:finite-tag}
Under \eqref{eq:local-replacement} with these costs,
\begin{equation}\label{eq:k9-joint}
                R_0\le R_1+O(1/\kappa).
\end{equation}
\end{theorem}
\begin{proof}
Choose a single \(\theta>0\) with \(\theta n_pw_p\le\delta_{ip}\)
on all requests. Lower the margins to these values. Put
\(\lambda=\theta/\kappa\). Fix any nonzero sector \(\mathcal U\) of length \(k_0\)
and put \(r=r_0(\mathcal U)\). For a multiple \(k\) of \(k_0\),
scale the totals proportionally and let \(B\) be the whole resulting
integer sector. Projecting to the chosen totals on consecutive blocks
of length \(k_0\) recovers a tensor power of \(\mathcal U\).
Hence \(r_0(B)\ge r\). All primes use this \(B\).

Fix \(\eta>0\). Before \(k\) grows, fix the extensions at excess \(\le\eta\) per prime.
Let \(S\) contain the sites of \(B\) and all extensions.
Use equal totals in \eqref{eq:wire-list} for each head and its extraction,
with joint shortfall at most \(\eta\) per copy at \(p\).
Write \(G_p\) for the product of these matching wires,
\(F_{\rm ref}\) for their total charge and \(D_p=\sum_{i\in I_p}D_i\).

\head{One polynomial with two evaluations}
Use one indeterminate \(t\) at \(p\). In every copy of each tested row
write \(z=z_i,\ u=u_i,\ v=v_i\) and replace \(A_z(d,e)\) by the following
polynomial. Its base is \(z\) at \(t=1\) and has order \(n_p\) at \(t=0\). For \(d\ge e\),
\begin{equation}\label{eq:mark}
\begin{split}
 A_{z+(t-1)(u+v)}(d,e)
 &=(-1)^e\binom de\big(z-u-v+t(u+v)\big)^{d-e}\\
 &=\sum_{\substack{h,j\ge0\\h+j\le d-e}}
 \binom dh\binom{e+j}e(t-1)^{h+j}
               u^h(-v)^j A_z(d-h,e+j).
\end{split}
\end{equation}
Expand \((z-(Y-(t-1)v)+(t-1)u)^d\) in \(u\), then extract \(Y^e\).
For \(e>d\) both sides vanish. The two sites read \(d-h,h\) and \(e+j,j\)
respectively, truncating \(h,j\) and their totals independently at \(A_i\).
Nonzero terms require \(e+j\le d-h\) in each copy. Thus all four
degrees are at most \(d\) without a test across sites.
For fixed \(\kappa,\eta\), sector and extensions, the input totals
are \(O(k)\) by Lemma~\ref{lem:sector}.

Multiply the replacements and the retained heads, apply all shifts
to the full untested rows and extract the new variables. Write
\(B_{p,s}\) for the coefficient of \(t^s\) in the resulting array.
At \(t=1\) the last new variable remains only in its head.
Its extraction degree cannot exceed the head exponent in any copy.
Equal totals force equality throughout, returning a matching wire
up to a fixed sign. Repeat in reverse order and absorb the signs.
Thus \(BG_p=\sum_{s=0}^{D_p}B_{p,s}\). Only the sum has to return the wires.

\head{The two estimates on a coefficient}
For \(R=B_{p,s}\ne0\), the first line of \eqref{eq:mark} leaves
\(D_p-s\) factors of \(z-u-v\). For each head the order contributed
by its powers cancels the weight spent extracting the new variable,
since their totals coincide. Summing over copies gives
\begin{equation}\label{eq:order-split}
 v_p(R)\log p\ge n_pw_p(D_p-s)-k h_p(p-1)w_p .
\end{equation}
At distant primes each residual factor contributes one factor \(p\).
At near primes apply the block rule to the reassembled shift expressions.
Each of the \(kh_p\) padded rows can leave at most \(p-1\) unpaired
powers of its own \(U\). This accounts for the error in \eqref{eq:order-split}.
Restricting the source totals first could destroy divisibility, as
at column zero in Lemma~\ref{lem:projection}.

For price use the second line. Let \(s'\) be the total score of \(B\),
the prescribed heads and their extractions.
Group by the totals of \(h,j\) on the separate sites. If their grand
total is \(l\), the scalar is \([t^s](t-1)^l\), so only \(l\ge s\)
can contribute. This grouping uses polynomially many lists. The original
intercepts cancel by
\[
  (d-h)F_i(0)-(e+j)G_i(0)+hF_i(0)+jG_i(0)=dF_i(0)-eG_i(0).
\]
The gain in score is \(\lambda n_pw_p l\). Group also by input totals,
using rate \(\le R_0\) for each original sector. Reserve half the excess
for \eqref{eq:wire-list} on temporary wires. With cutoffs fixed, Lemma~\ref{lem:sector} gives
\[
\begin{aligned}
 \HH(R)+s'+\lambda n_pw_p s
   &\le k(R_0+F_{\rm ref}+\eta)+O_{\kappa,\eta}(\log(k+1)),\\
 \HH(BG_p)+s' &\ge k(r+F_{\rm ref}-\eta).
\end{aligned}
\]
The second line uses \(r_0(B)\ge r\) and the chosen wire totals.

\head{The sum over primes}
Subtract the bounds and add \(\lambda\) times \eqref{eq:order-split}
for the \emph{same} \(R=B_{p,s}\). This gives
\[
 \ATGtext{\HH(BG_p)-\HH(R)+\lambda v_p(R)\log p}
 \ge \lambda n_pw_pD_p-k(R_0-r+2\eta+\lambda h_p(p-1)w_p)
       -O_{\kappa,\eta}(\log(k+1)).
\]
Here \(s+(D_p-s)=D_p\) before minimization (Figure~\ref{fig:price}).
With at most \(D_p+1\) groups on fixed sites, all grouping costs fit
within \(k\eta\) per prime for large \(k\). \ATGrule{combine}{rsum}{Count the size~once}Apply \eqref{eq:rsum} once to \(B\)
for all listed primes \(\mathcal P\).
\[
 \lambda\sum_i C_i D_i
 \le\lambda\sum_p n_pw_p D_p
 \le\ATGtext{\lambda\log\|B\|_1}+k\lambda\sum_p h_p(p-1)w_p
       +k|\mathcal P|(R_0-r+3\eta).
\]
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,136);
\node[fs]at(97,130){Contributions of one group};
\draw[rule](210,4)--(210,135);
\begin{scope}[shift={(32,26)}]
  \fill[lo!13] (0,0)--(148,0)--(148,78)--cycle;
  \fill[hi!10](0,0)--(0,78)--(148,78)--cycle;
  \draw[axis](0,0)--(165,0)node[right=1pt]{$\alpha$};
  \draw[axis](0,0)--(0,91);
  \draw[graphite,line width=.78pt](0,78)--(148,78)--(148,0);
  \draw[line width=.68pt,graphite](0,0)--(148,78);
  \draw[lo,line width=3.6pt,line cap=butt](55.5,0)--(55.5,29.25);
  \draw[hi,line width=3.6pt,line cap=butt](55.5,29.25)--(55.5,78);
  \node[ring,minimum size=4.8pt]at(55.5,29.25){};
  \node[fmath,fe]at(-4,78){$\lambda$};
  \node[fmath]at(-4,-8){$0$};
  \node[fmath]at(148,-9){$1$};
  \node[fmath]at(55.5,-10){$3/8$};
  \node[fi,text=hi]at(28,66){valuation};
  \node[fmath,text=hi]at(28,52){$\lambda(1-\alpha)$};
  \node[fi,text=lo]at(114,31){price saving};
  \node[fmath,text=lo]at(119,14){$\lambda \alpha$};
  \node[fmath,text=hi]at(77,60){$5\lambda/8$};
  \node[fmath,text=lo]at(77,13){$3\lambda/8$};
\end{scope}
\node[fs]at(326,130){Add before minimizing};
\node[ft]at(224,108){Add the two terms for each group,};
\node[ft]at(224,94){then take the minimum.};
\node at(327,73){$\displaystyle\min_{0\le \alpha\le 1}\{\textcolor{hi}{\lambda(1-\alpha)}+\textcolor{lo}{\lambda \alpha}\}=\lambda$};
\draw[rule](224,54)--(434,54);
\node[ft]at(224,39){Separate minima give only};
\node at(327,17){$\displaystyle \min_{0\le \alpha\le 1}\textcolor{hi}{\lambda(1-\alpha)}
     +\min_{0\le \alpha\le 1}\textcolor{lo}{\lambda \alpha}=0$};
\end{tikzpicture}
\caption{For a fixed prime, omit the errors common to all groups
and divide by \(n_pw_pD_p\) for \(D_p>0\).
Here \(\alpha=s/D_p\) for the group \(R=B_{p,s}\). The bar shows \(\alpha=3/8\).
The same \(s\) determines the price saving and the guaranteed
valuation. The minimum of their sum keeps the whole gain.}
\label{fig:price}
\end{figure}

Use \(\log\|B\|_1\le kC_0+\sum_i(H_iD_i+\epsilon E_i)\)
from Section~\ref{sec:exceptional}. Divide by \(k\lambda\) and let \(k\) increase through multiples
of \(k_0\). The original ratios \(A_i/k,E_i/k\) stay fixed. By \eqref{eq:reprice},
\[
 \kappa(r-R_1)\le \kappa(r_0(\mathcal U)-r_1(\mathcal U))
 \le C_0+\sum_p h_p(p-1)w_p+
      \frac{|\mathcal P|}{\lambda}(R_0-r+3\eta).
\]
Let \(\eta\downarrow0\), then take \(r\) arbitrarily close to \(R_0\)
at fixed \(\kappa\). The last term vanishes. The remaining constants
are independent of \(\kappa\).
\end{proof}

\section{Multiplicity for the translated integer rows}\label{sec:k9-input}
We verify \eqref{eq:local-replacement}, first on the strip
where the translated rows are available, then at the two sites
needed for coefficient extraction.
\subsection{Moving the terms of two sums}\label{sec:power-decomposition}
\begin{lemma}\label{lem:split}
Fix a nonnegative integer \(a\).
Let \(s_+\equiv_a s_-\) be sums, with a finite nonempty list
of available pairs for each term. Fix affine \(J,q\), \(q(0)\ne0\).
Every term can be split into two parts available respectively at
\(J\pm Mq\) for large \(M\), both retained at every old pair of that term.
The sums of corresponding parts still agree to order \(a\).
The cost is at most the sum of the reference wire charges plus
any positive excess.
\end{lemma}
\begin{proof}
Negate \(q\) if necessary so \(A=J+Mq\) has lower intercept than \(B=J-Mq\).
If both lists of terms are empty there is nothing to prove.
Otherwise write \(\Delta=s_+-s_-=\sum_{j=1}^r u_j\), signs included.
Split \(u_j=(u_j-v_j)+v_j\).
We need order \(a\) only for the signed sum of the \(v_j\),
so we reserve one row for that sum.
At \(B\) use fresh rows \(v_j\) of weight zero for \(j<r\)
and \(T\) of weight \(a\). Put \(v_r=T-\sum_{j<r}v_j\).
The two signed sums \(\Delta-T,T\) then have order at least \(a\).

Send each \(v_j\) to one old pair of \(u_j\) and the difference to \(A\).
The last old pair needs only \(u_r\) and the incoming \(v_r\).
At \(A\) retain as heads the first \(r-1\) differences and their sum
with the last, \(\Delta-T\). Keep only these heads in the product.
Even when \(\Delta=0\), keep the head \(-T\).
Set the temporary power indices at the old pairs to zero.
At \(A\) recover the last difference by subtracting the preceding
heads from \(\Delta-T\). Section~\ref{sec:masks} charges one reference
and an arbitrarily small excess per new row. Apply \eqref{eq:relay}
to retain both parts at every old pair of \(u_j\).
Each use takes a fresh temporary row and returns its wire. Only
the heads kept in the product still require reference wires below.
\end{proof}

\head{Selecting one part from each sum}
If \(q(0)>0\), negate \(q\) and interchange the sums.
Take the part of \(s_\sigma\) at \(J-\sigma Mq\), \(\sigma=\pm1\).
Their sum agrees with \(s_-\) to order \(a\), since corresponding parts agree.
From each old pair \(C\) interpolate with any \(b\ge0\) to
\begin{equation}\label{eq:common-sites}
 \frac{MC+b(J-\sigma Mq)}{M+b}
       =\frac{M(C-\sigma bq)+bJ}{M+b}.
\end{equation}
Suppose \(s_\sigma\) reaches \(J\) with positive margin where \(\sigma q\ge0\)
in a region with coordinates \((x,q)\) closed under setting \(q=0\).
For a term with \(C-J=L(x)+cq\), take \(b=(\sigma c)_+\).
Then \(C-\sigma bq-J\) retains this margin everywhere in the region,
since the slope is cancelled or the term improves across the line.
When \(q(0)=0\), keep the regions fixed and use \(q-\varepsilon_0\)
in \eqref{eq:common-sites}. This adds \(\sigma b\varepsilon_0\)
before the factor \(M/(M+b)\) is applied. Fix
\(\varepsilon_0>0\) with every \(b\varepsilon_0\) below half the margin,
then choose \(M\). The selected sum now beats \(J\) throughout.
Figure~\ref{fig:split} shows the slope cancellation.
\par\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0)rectangle(438,138);
\draw[rule](215,0)--(215,137);
\node[fs] at(101,131){Height above $J$ at fixed $x$};
\node[fs] at(334,131){Interpolating the affine functions};
\begin{scope}[shift={(101,42)}]
 \fill[lo!7](-79,22)--(-79,66)--(0,22)--cycle;
 \fill[hi!8](0,22)--(79,66)--(79,22)--cycle;
 \draw[axis](-88,0)--(95,0)node[right=2pt]{$q$};
 \draw[axis](0,-26)--(0,73);
 \draw[guide](-79,22)--(79,22);
 \draw[lo,line width=1pt](-79,66)--(0,22);
 \draw[hi,line width=1pt](0,22)--(79,66);
 \draw[lo,dashed,line width=.72pt](0,22)--(79,-22);
 \draw[hi,dashed,line width=.72pt](-79,-22)--(0,22);
 \node[figdot]at(0,22){};
 \node[fmath]at(0,-8)[fill=white,inner sep=1pt]{$0$};
 \node[fmath]at(-80,-8){$-1$};
 \node[fmath]at(80,-8){$1$};
 \node[fmath]at(-87,22){$1$};
 \node[fmath,text=lo]at(-33,65){$1-2q$};
 \node[fmath,text=hi]at(33,65){$1+2q$};
 \node[fi]at(0,-34){Each solid half has margin at least $1$.};
\end{scope}
\begin{scope}[shift={(332,38)}]
 \draw[axis](-91,0)--(93,0)node[right=2pt]{$d$};
 \draw[axis](0,-10)--(0,76)node[right=2pt]{$g$};
 \draw[guide](-40,0)--(-40,60)--(40,60)--(40,0);
 \draw[hi,line width=.99pt](-80,0)--(40,60);
 \draw[lo,line width=.99pt](80,0)--(-40,60);
 \foreach \x/\ink in {-40/lo,40/hi}{
    \node[figdot,fill=\ink,minimum size=4.7pt]at(\x,60){};
    \node[ring,draw=\ink,line width=.85pt,minimum size=4.9pt]at(-2*\x,0){};
 }
 \node[figdot,minimum size=5pt]at(0,40){};
 \node[fmath,text=lo]at(-44,71){$(-2,1)$};
 \node[fmath,text=hi]at(44,71){$(2,1)$};
 \node[fmath,text=hi]at(-76,-10){$(-4,0)$};
 \node[fmath,text=lo]at(76,-10){$(4,0)$};
 \node[fmath]at(-67,51){$(0,2/3)$};
 \draw[graphite,line width=.49pt](-47,49)--(-4,41);
 \node[fi]at(1,-30){$(d,g)$ represents the gap $g+dq$.};
\end{scope}
\end{tikzpicture}
\caption{Cancellation of the slope in \eqref{eq:common-sites}.
For each sign, a selected part is available at its old pair (solid dot)
and at $J-\sigma M q$ (open circle). Interpolating with $b=2$ gives gap
$[M(1+2\sigma q)-2\sigma M q]/(M+2)=M/(M+2)$ everywhere.
The drawing uses $M=4$ to show the interpolation alone.
Lemma~\ref{lem:split} permits sufficiently large $M$.}
\label{fig:split}
\end{figure}
\keepspace{11}

\subsection{The order on a receiver strip}
\begin{theorem}[Multiplicity on a receiver strip]\label{th:digit-tag}
Fix a lane \(\nu\), a near row at \(u\), and a prime \(p_*\)
with \(X<p_*u<2X\). At any scale we can supply a sum equal
to \(y_\nu\) to order \(m\), using only the original records and
the auxiliary rows. Each term reaches \(D\cdot Q\)
throughout \(|(D\cdot Q)/(\chi_\nu u)-1|\le1/H\).
The operations retain all original indices, work after earlier
extensions and cost at most the new reference wires plus any
positive excess.
\end{theorem}
\begin{proof}
Write \(Q=\chi_\nu uP\) and divide intercepts and \(\kappa\) by
\(\chi_\nu u\). Sites and ratios of intercepts to scale are unchanged.
Put \(z_*=p_*u\) and \(\nu=aM+b\).
For each translated occurrence \((e,\mu)\) in \eqref{eq:q-product}
use the group of its part, side and column with
\((\beta,\lambda)=(a+d_e,b-\mu)\). Fix one position. For a fine
interval \([l,u']\) of midpoint \(z\), write
\(P=\xi P_{z'}\), \(|\xi-1|\le1/H\), \(l\le z'\le u'\).
We seek each \(\GG\) to order \(m\) with every term above \(3/2\).
Direct pairs use the intersection in Section~\ref{sec:filter},
of projection above \(1.98\xi\), for the product \(\Lambda xy\).
Each factor comes from its own packet at zero intercept,
so Lemma~\ref{lem:taps}(v),(i),(iv) supplies the product there.
For a translated pair use its first packet and label group
of \eqref{eq:group-integer}. Write \(p\) for the first cell's upper
end, \(s\) for its side, and \(\mathcal K\) for the three
holders in \eqref{eq:packet}. Every site of \(\mathcal K\)
holds \(x,A\), since label and packet use the same tips. Use the local parameters
\(m,h,\rho,v\) of \eqref{eq:precision}--\eqref{eq:binary-room}
and let \(\sigma=\pm1\) denote a sign within this proof.

\head{Separating one summand of the group}
We need \(L_x=B+C+V\) with \(V\equiv_1 0\).
To multiply by arbitrary coefficients of the first packet,
we require powers of all three at zero intercept at every
requested finite set of points in \(\Pi=\conv\mathcal K\).
To multiply by the pieces on the two rays we also need
\(B,C\) at two horizontal pairs.

Write the endpoints of \eqref{eq:initial-bands} as
\(z_*\mu_-/\gamma_\iota,z_*\mu_+/\gamma_\iota\).
Since \(X<z_*<2X\), early we have
\(\mu_-\le1/(2m)\le\mu_+\). Late we have
\(\mu_-\le1/(16m)\) and \(\mu_+\ge m/32\).
Write \(Z'\) for its row shift, reserving
\(Z\) for the vector in \eqref{eq:ez}. The pairs of \(W,Z'\) use
\eqref{eq:aux-tent} with intercepts divided by
\(p_*\chi_\nu u\). Thus for \(\gamma=\chi_\nu\gamma_\iota\)
the pairs \(D_+,D_-\) for \(B,C\) have sites \(\pm V_*D\) and
\begin{equation}\label{eq:k9-seeds}
   D_\sigma(0)=-\sigma(V_*-\sigma256m)\mu_{-\sigma}/\gamma.
\end{equation}
For this row \(W+Z'\equiv_1 X_\iota\) by Section~\ref{sec:finite-tags}.
We use \(T\) here, before recovering any group residue at \(P_+\).
Remove the chosen index only, retaining repeated values at other indices.
In \(L_x\equiv_1W+Z'-\sum L'\) subtract all other group terms, tails included. Assign \(Z'\) to \(D_-\) and the rest to \(D_+\).
Each term has a pair \(A'\) with
\(D_\sigma\le\max(A',\max\mathcal K)\) everywhere, identifying
holders with pairs of intercept zero. For \(W,Z'\) use their
own pairs. For \(-L'\) take its facing tip, which holds its
label and packet. With the opposite tip of the chosen cell this gives
\[
 \mathsf R_b+\mathsf L_a=H^8(a-b+2\Delta_0)G_s,\qquad a\ge b .
\]
Use \(a=p-h\) for an earlier list and \(b=p\) for a later one.
Their hull with \(O\) therefore contains \(H^2G_s\).
With \(\mathsf R_p\) it contains
\(V_*D=(V_*/H^8)\mathsf R_p+V_*(p-\Delta_0)G_s\)
since \(p\ge\delta/2>\Delta_0\) and
\(V_*/H^8+V_*p/H^2<1\). Now \(D_+(0)<0\).

Begin with \(L_x\) and the sum \(W+Z'-\sum L'\). For each of the six choices of \(E=D_\pm,K\in\mathcal K\), split both
remaining expressions to order one at \(E\pm M(K-E)\), taking \(M>1\)
anew since \(E(0)\ne K(0)\). Assign the minus part of the left
expression to \(E\). It retains all three holders and interpolates
with \(K\) to reach \(E\). Continue with both plus parts.

Replace the last left part by the remaining right sum to order one.
Each term retains \(A'\) and all plus pairs. For this term fix
its assigned end \(E\), namely \(D_-\) for \(Z'\) and \(D_+\) otherwise.
Where \(A'<E\),
some \(K\in\mathcal K\) reaches \(E\), hence \(E+M(K-E)\ge K\).
\ATGgeom{cover}{convexity}{Convexity}The maximizing pair can depend on the direction. Lemma~\ref{lem:taps}(i)
supplies the \emph{same} pair \(E\) for all directions, then each \(K\)
on the segment from \(E\) to \(E+M(K-E)\). Summing at the two ends gives \(B,C\). Hence \(V=L_x-B-C\equiv_1 0\) also has powers on \(\Pi\).

\head{Two expressions on each row}
Put \(\xi=D\cdot P,\ \eta=Z\cdot P,\ q_i=U_{\alpha_i}\cdot P\).
The errors of \(\eta,q_i\) from \(1,\alpha_i\) on the cell
are at most \(1/H+12(v+1)h<\rho/16\) by \eqref{eq:ez}.

Read \eqref{eq:row-translations} at order \(i\), in increasing
order \(1\le i\le r\). We construct \(\widetilde c_i\equiv_i c_i(C)\)
whose terms reach \(3/2\) throughout the cell at sites in \(\Pi\). In the first sum replace
all earlier \(c_k(C)\) by \(\widetilde c_k\), valid since
\(V\equiv_1 0\). Each \(V^{i-k}\widetilde c_k\) retains
its height by the zero-intercept powers on \(\Pi\).

Use the interpolation identity \eqref{eq:common-sites} with \(J=(O,3/2)\),
\(q'=q_i-1/(128H)\) and signs \(+,-\) for the left sum and the
expansion in \(d_k\). We check the entire cell directly.
For each old pair \(A'\), the shifted pair \(A'-\sigma b'q'\) below has site
in \(\Pi\) and height above \(3/2\). So does its \(M:b'\) average with \(J\).
Take \(b'=0\) for the earlier terms above. For \(k=i\), take \(b'=H\).
The shifted site is \(2Z\in\Pi\) at height \(2\eta\pm1/128>3/2\).

For \(k=0\) the second packet gives \(y\) at both row-zero sites
by the triangle in the proof of Proposition~\ref{prop:records}, without additional copies of \(A\).
For \(g=i-k>0\) contract the site towards \(O\)
to \(X=2(H'/H)Z+\sigma H'U_\alpha,\ H'=V_*/16\).
Here \(\alpha=\alpha_k\) except for \(d_0\), when we add \(\rho\).
At \(X\) multiply the piece by \(g\) copies of \(-B\) on the
positive side or \(C\) on the negative. For each factor interpolate at \(X\)
with weight \(\theta=(1+\sigma\rho)\gamma H'/V_*<1/2\)
on \(D_\sigma\) and the rest in \(\Pi\).
Use \(b'=t_\sigma H'\) for the product, with
\(t_+=1,\ t_-=1-\rho/2\).

For \(n_s(w)\) in the first cell write
\(v_\alpha=U_\alpha\cdot n_s(w)\). By Section~\ref{sub:position},
\begin{equation}\label{eq:k9-test}
 (1-\rho)\gamma w\le t_-v_{\alpha_i}\le v_\alpha
          \le v_{\alpha_i}\le(1+\rho)\gamma w .
\end{equation}
Indeed \(\alpha\ge\alpha_i\) and \(Z\cdot n_s(w)\le0\) give \(v_\alpha\le v_{\alpha_i}\).
Both projections differ from \(\gamma w\) by at most \(\rho\gamma w/32\),
and \(t_-(1+\rho/32)\le1-\rho/32\).
Thus \(X-\sigma\theta V_*D\) and \(X-\sigma b'U_{\alpha_i}\)
both project nonpositively. The magnitudes are below
\(64Hm^3\) even on dividing the first by \(1-\theta\),
since \(v_\alpha,\gamma w\le 8m^3\), and
\(64Hm^3\le H^8(h-2\Delta_0)/2\).
By the test after \eqref{eq:packet}, the balance
\((X-\sigma\theta V_*D)/(1-\theta)\) and the shifted site
\(X-\sigma b'U_{\alpha_i}\) belong to \(\Pi\). For \(\sigma=-1\), \(X\) itself is there
since \(v_\alpha>0\).

Put \(\beta_\pm=(1\pm\rho)(1\mp256m/V_*)\mu_\mp\).
By \eqref{eq:k9-seeds} the \(g\) factors contribute
\(g\theta D_\sigma(0)=-\sigma gH'\beta_\sigma\).
The product height after displacement,
apart from the intercept change of at most \(1/128\), is
\begin{equation}\label{eq:lift-coeff}
 2(H'/H)\eta+\sigma H'(U_\alpha\cdot P-t_\sigma q_i-g\beta_\sigma).
\end{equation}
The following bounds make this at least \(2g\).
\begin{equation}\label{eq:lift-cut}
 \beta_++2/H'\le\Delta\eta\le
 (U_\alpha\cdot P-t_\sigma q_i)/g
 \le\Delta\eta+q_m+2\rho\le\beta_--2/H'.
\end{equation}
The middle quotient is \(\Delta\eta\) plus at most
\((\rho\eta+\rho q_i/2)/g\) since \(q_k-q_i=g\Delta\eta\).
For \(i\ge m\), \eqref{eq:lift-cut} also holds for \(t_-=0\)
since \((\rho\eta+q_i)/g\le 2\rho+q_m\).
Early \(\mu_-\le1/(2m)\le\mu_+\), \(q_m<3\rho\)
and \(|\Delta\eta-1/(2m)|<4\rho/m\).
Both margins suffice since \(V_*=m^{24}\), so
\(128/V_*>10\rho+2/H'\).
Late \(\mu_-\le1/(16m),\ \mu_+\ge2\) and
\(1/(10m)<\Delta\eta<1/(2r)\).

Since \(2g-1/128>3/2\), this gives \(\widetilde c_i\) as claimed. For \(i\ge m\) use \(t_-=0\)
in \eqref{eq:lift-cut} to test the unsplit products \(C^{i-k}d_k\)
at \(X\in\Pi\), using \eqref{eq:lift-coeff} without displacement. These too reach \(3/2\), so we may subtract them to get
\begin{equation}\label{eq:shifted-row}
 d_i\equiv_i\widetilde c_i-\sum_{k<i}\binom ik C^{i-k}d_k .
\end{equation}
In \eqref{eq:row-G} use the coefficients \(p_i\), functions
of \(x,A\) on \(\Pi\), and the \(s_i\) at their original sites
of height \(2\eta+Hq_i>3/2\). Both sums start at degree
\(m\) or above, giving the required \(\GG'\equiv_m\GG\).

\head{The endpoint cuts}
On each inner interval sum over pairs and over all positions with
multipliers \(a_j\), obtaining \(F_\ell\equiv_m G_\ell\).
As in \eqref{eq:visible} use one decomposition at both ends.
Assign terms to \(F_\ell^+\) or \(F_\ell^-\) according as their heights
have nonnegative or negative slope in the second coordinate \(\upsilon\)
of \(P=(\xi,\upsilon)\). This time put
\(F_0^-=F_{f+1}^+=\mathcal E\), \(F_0^+=F_{f+1}^-=0\).
The two exterior sites give each term of \(\mathcal E\) height at least
\(2\xi\) on the respective exterior. By \eqref{eq:delta-read},
\begin{equation}\label{eq:pair-lift}
 R_i-\partial_i F^+\equiv_m S_i+\partial_i F^-,
 \qquad \sum_{i=0}^f(R_i-\partial_i F^+)=\sum_{i=0}^fR_i+\mathcal E=y_\nu .
\end{equation}
At \(\omega_i=\upsilon-z_i\xi=0\) all terms exceed \(\xi\) by at least
\(1/4\). The terms from the two cells keep this margin on
\(\omega_i\ge0\) for the left expression and on \(\omega_i\le0\) for the right.
The cut pieces there have height \(2\xi+H|\omega_i|/|Y_{z_i}|\).
Use \eqref{eq:common-sites} at \(J=\xi\) for each boundary, then
add and restore the original units. In the binary calculation we
removed the exterior contribution to read it separately. Here the
sum retains it once.
\end{proof}

\subsection{Supplying both actions on each tested row}\label{sec:adjacent-powers}
\head{Near primes}
Put \(s_0=\chi_\nu u\), \(h_i=3u/4\) and
\(\delta_{ip}=u/16\). First supply two expressions for \(y_\nu\)
to order \(m\), reaching \(F_i+\delta_{ip}\) for \(s\le s_0\)
and \(G_i+\delta_{ip}\) for \(s\ge s_0\), respectively.
On \(s_0(1-1/H)\le s\le s_0\) the strip expression has height
at least \(s\), strictly greater than \(F_i+\delta_{ip}\) with
uniform margin, since \(s_0\ge u\). Farther left use \(y_\nu\)
at \(O\), as \(F_i(s_0(1-1/H))+\delta_{ip}<0\).
Join the two expressions at that boundary by \eqref{eq:common-sites}
in the region \(s\le s_0\). On \(s\ge s_0\) use the same strip and
the origin beyond \(s_0(1+1/H)\), now with target \(G_i+\delta_{ip}\).

The height of each term on the left has slope at most \(L\)
and no transverse component, since it dominates its target on the
whole half-plane. On the right its slope is at least \(-L\).
At \(s_0\) all terms reach \(h_i+\delta_{ip}\).
Split the two expressions by Lemma~\ref{lem:split} at
\(h_i+\delta_{ip}\pm M'(s-s_0)\) for sufficiently large \(M'>L\).
Take the positive-slope part of the left expression, and the
negative-slope part of the right. Their sum still agrees with
\(y_\nu\) to order \(m\). Interpolate each retained term with
its former pair to slope \(L\) on the left and \(-L\) on the right.
Lower the heights at \(s_0\) to \(h_i+\delta_{ip}\).
The two resulting sums give \eqref{eq:local-replacement}.
Use separate fresh variables and divide the excess among the finitely
many operations. All congruences are formal on every assignment.
Only the height comparisons were restricted to strips or half-planes.

\head{Distant primes}
For a distant row at \(x\), \(x/2\le p\le x\), take a near centre
\(u\) with \(|u-x/p|\le1/(32L)\), using its original variable
\(Y_u\). At the two sites take
\[
               u_i=(y_\nu-Y_u)^p,\qquad v_i=Y_u^p .
\]
All coefficients of \(y_\nu-u_i-v_i\) are divisible by \(p\)
by Fermat's congruence and the binomial theorem. By \eqref{eq:dilate}, a near height \(F\) becomes \(pF(s/p)\).
The slope is unchanged, so it suffices to test the height at the new centre.
At \(s=\chi_\nu x\) both heights are at least
\[
       p(3u/4-L\chi_\nu |u-x/p|)
         \ \ge\ \left(\frac34-\frac{3/4+2L}{32L}\right)x
         \ >\ 5x/8.
\]
The slopes already agree with \eqref{eq:long-lines}, so
\(\delta_{ip}=x/16\) suffices. Since \(A>4X\), no near row
is tested at this prime. Duplicating its powers serves every
request at that site. This completes the hypotheses of
Theorem~\ref{th:finite-tag}.

\section{The cost of the two lists after changing the scores}\label{sec:upper-tables}
For the output rows write \(D_\kappa=\sum_i2L b_\kappa(s_i)\)
for the sum of the reference charges before the change. Put
\(U_\kappa=\sum_\iota 2V_* b_\kappa(R_\iota)\), using the right
endpoints in \eqref{eq:initial-bands}. These are the charges returned
with the label residues in Section~\ref{sec:extraction}.
We will prove
\begin{equation}\label{eq:after}
\begin{split}
 R_1-D_\kappa-U_\kappa\le {}&\HH(T)+\BB+
 \sum_\nu\frac1{\chi_\nu}\left(\frac{H_y}2-mG(X)\right)\\
 &+O\left(n(1+m^2J^4/X)\right)+o_\kappa(1).
\end{split}
\end{equation}
In bounding any fixed sector, apply the transfers to arbitrarily
many copies and project back to its totals in each block. This
removes the grouping cost in Lemma~\ref{lem:sector} before taking
the supremum. A transfer always retains \(T\) and the supplied rows.

\subsection{Differences of consecutive variables}\label{sec:output-supply}
In one lane write \(F_i'=L(s-l_i)\) and \(G_i'=L(r_i-s)\).
The new reference charge per row is \(2L b_\kappa((l_i+r_i)/2)\),
with \((l_i+r_i)/2=s_i-\epsilon/(2L)\). Since
\(-b_\kappa'(s)=1/(\kappa(e^{s/\kappa}-1))\le1/s\),
the sum of changes in references per lane is at most
\(2\epsilon\sum_i 1/s_i=O(1)\), uniformly in \(\kappa\).
Indeed there are \(k_{\rm n}=32L+1\) near rows. For the \(k_{\rm f}\)
distant rows the reciprocals sum to at most \(k_{\rm f}/A\le1\).

If \(r_i\le l_i\), transfer \(Y_i\) from its extraction pair to
\(O\) at intercept \(L(r_i-l_i)/2\le0\). There form \(y-Y_i\)
and send it to the power pair. Both transfers have drop per unit
length \((l_i+r_i)/2\), so their total is exactly the new reference.
This treats all distant rows.

Index the near centres \(s_i=\chi_\nu u_i\) in increasing order by
\(1\le i\le k_{\rm n}\). Set
\[
 T_i=3u_i/4+H_y-mS_X(u_i),\qquad
 l_i=s_i-T_i/L,\qquad r_i=s_i+(T_i-\epsilon)/L .
\]
Here \(T_i\asymp N\) uniformly. Counting integers gives
\(S_X(u)\le4\log(2X)\) for large \(X\), and
\(N=256(4m-3)10^6J\) by \eqref{eq:allocation}.
The centre gaps times \(L\) lie between \(1/32\) and \(1/16\).
If \(u,v\in[1,2]\) and \(|u-v|\le1/(32L)\), each endpoint of the
prime interval moves by at most \(2X/(32L)<1\). At most two primes,
both of size \(\asymp X\), can change membership. Thus
\(m|S_X(u)-S_X(v)|\ll m\log X/X=o(1)\).
In particular \(T_{i+1}-T_i=o(1)\), so \(l_i,r_i\) both increase
strictly and \(l_{i+1}<r_i\).

\keepspace{5}
At the negative site form \(Y_i-Y_{i+1}\) at \(G_i'\) and send
it to \(F_{i+1}'\). We may use this same difference at \(O\)
by interpolation, with intercept \(L(r_i-l_{i+1})/2\ge0\).
Send \(Y_{k_{\rm n}}\) to \(O\) at zero intercept. Adding the differences
gives \(Y_1\) there. Send \(y-Y_1\) to \(F_1'\). At the positive
site the old intercept is at least the next one, so successively form
\[
                  y-Y_{i+1}=(y-Y_i)+(Y_i-Y_{i+1}).
\]
\keepspace{6}
\ATGrule{area}{hinge}{Match degrees}The two end wires and the wires for the differences cost at most
\begin{equation}\label{eq:adj-transfer}
 L b_\kappa(l_1)+L b_\kappa(r_{k_{\rm n}})
     +2L\sum_{i<k_{\rm n}} b_\kappa((r_i+l_{i+1})/2).
\end{equation}

\subsection{The prime weight in the cost}\label{sec:area}
The drops per unit length in \eqref{eq:adj-transfer} are
\(a_0=l_1,\ a_{k_{\rm n}}=r_{k_{\rm n}}\) and \(a_i=(r_i+l_{i+1})/2\) for
\(1\le i<k_{\rm n}\). The reference for row \(i\) uses \(t_i=(l_i+r_i)/2\).
Since both endpoint lists increase, \(a_{i-1}<t_i<a_i\).
On \([a_{i-1},a_i]\) put \(\Phi(s)=\min(F'_i,G'_i)=L\min(s-l_i,r_i-s)\).
The pieces meet at the interior knots by \(G'_i(a_i)=F'_{i+1}(a_i)\)
(Figure~\ref{fig:area}).
\begin{figure}[!htbp]\centering
\pic{hint/.style={draw=graphite,dashed,line width=.54pt}}
\fill[growthink!9](8,0)--(98,36)--(148,16)--(198,36)--(288,0)--cycle;
\draw[graphite,line width=.52pt,-Stealth](2,0)--(302,0) node[right]{\(s\)};
\draw[hint](108,0)--(148,16)--(188,0);
\foreach \x/\y/\k/\a in {8/0/{a_0}/{-1},98/36/{t_1}/{+2},148/16/{a_1}/{-2},
  198/36/{t_2}/{+2},288/0/{a_2}/{-1}}{
 \draw[graphite,densely dotted](\x,0)--(\x,\y);
 \node at(\x,-9){\(\k\)};
 \node[text=growthink]at(\x,-23){\(\a\)};
}
\draw[growthink,line width=1.14pt](8,0)--(98,36)--(148,16)--(198,36)--(288,0);
\foreach \x/\y in {8/0,98/36,148/16,198/36,288/0}
  \fill[ink](\x,\y)circle(1.44pt);
\node[above]at(47,19){\(F'_1\)};
\node[above]at(126,28){\(G'_1\)};
\node[above]at(170,28){\(F'_2\)};
\node[above]at(249,19){\(G'_2\)};
\draw[ln](319,-25)--(319,36);
\node[anchor=west,align=left,text width=111pt,font=\small]at(326,6)
  {The solid line shows \(\Phi\) schematically. The numbers below give the coefficients of \(L\log s\) in \eqref{eq:area}.};
\stoppic
\caption{In this two-row example the wire between the rows contributes
\(-2L\log a_1\), and the references contribute \(2L\log t_i\) for each peak.
The dashed segments continue the unused parts of the row heights.}
\label{fig:area}
\end{figure}

For \(b\) twice continuously differentiable on \([a_0,a_{k_{\rm n}}]\),
one integration by parts on each straight segment gives
\begin{equation}\label{eq:curvature}
 \int_{a_0}^{a_{k_{\rm n}}}\Phi(s)b''(s)\dd s
 =-\int_{a_0}^{a_{k_{\rm n}}}\Phi'(s)b'(s)\dd s
 =L\sum_i\big(b(a_{i-1})+b(a_i)-2b(t_i)\big).
\end{equation}
The boundary terms cancel at the joins and \(\Phi\) vanishes at both ends.
For \(b=b_\kappa\) the right side is exactly \eqref{eq:adj-transfer}
minus \(\sum_i2L b_\kappa(t_i)\), the new references. This computes the
excess of the specified transfer bound. We need no optimality assertion.

For fixed \(X\) all knots stay in a compact subinterval of \((0,\infty)\).
Since \(b_\kappa(s)=\log\kappa-\log s+o_\kappa(1)\), the constants cancel.
Using \eqref{eq:curvature} with \(b(s)=-\log s\) gives the limiting excess
\begin{equation}\label{eq:area}
           L\sum_i\log\frac{t_i^2}{a_{i-1}a_i}
             =\int_{a_0}^{a_{k_{\rm n}}}\Phi(s)\frac{\dd s}{s^2}.
\end{equation}
Equivalently, \(b_\kappa''(s)=(2\kappa\sinh(s/(2\kappa)))^{-2}\)
converges uniformly here to \(s^{-2}\). For \(\chi=\chi_\nu\) and
\(s=\chi u\), this gives \(\dd s/s^2=\chi^{-1}\dd u/u^2\).
Normalizing on \(1\le u\le2\) gives the density \(2/u^2\) in \eqref{eq:frequency}.

Since
\(L(2a_i-s_i-s_{i+1})=T_i-T_{i+1}-\epsilon=o(1)\)
and \(L(s_{i+1}-s_i)\ge1/32\), \(a_i\) lies between the adjacent centres.
On piece \(i\) inside \([\chi,2\chi]\) we therefore have
\(|s/\chi-u_i|\le1/(32L)\). By Section~\ref{sec:output-supply},
\(\Phi(s)\le T_i-\epsilon/2\le H_y+2-mS_X(s/\chi)\).
The two outer intervals \([a_0,\chi]\) and \([2\chi,a_{k_{\rm n}}]\) have
length \(O(N/L)\), height \(O(N)\) and cost \(O(N^2/L)=o(1)\).
With \(s=\chi u\), \eqref{eq:triangle} gives the following upper bound for \eqref{eq:area}.
\[
  \chi^{-1}\int_1^2\!\big(H_y+2-mS_X(u)\big)\frac{\dd u}{u^2}+o(1)
  =\chi^{-1}\big(H_y/2-mG(X)\big)+O(1).
\]

\subsection{The cost of the auxiliary rows}\label{sec:small-mass}
For each row in \eqref{eq:aux-tent} send both index lists separately
from \(O\), with the coefficient computed there. Their drops per
unit length are \((1-a)l,(1+b)R\), with
\[
 a=(256m+H_A/l)/V,\qquad b=(256m+(H_A-\epsilon)/R)/V,\qquad V=V_* .
\]
We have \(0<b\le a\le257m/V\). After deducting \(2Vb_\kappa(R)\),
the limiting cost is
\[
 V\log(R/l)-V\log((1-a)(1+b))
     \le V\log Q_\iota+O(J/l+m^2/V).
\]
Indeed \(V(a-b)\le H_A/l\) and the quadratic error is \(O(Va^2)\).
Use \(\sum_\iota1/l_\iota=O(nm^2J^3/X)\) and
\(\#\{\iota\}=O(nmJ^4)\) from \eqref{eq:counts}.
Since \(V=m^{24}\), summing proves \eqref{eq:after}.

\section{Recovering the integers before changing the scores}\label{sec:auxiliary-account}
To complete Proposition~\ref{prop:table-upper} we show
\begin{equation}\label{eq:recoveredpressure}
        \JJ(T^+)\le R_0-D_\kappa-U_\kappa+n+o_\kappa(1).
\end{equation}
At this stage the distant rows have positive heights \(d_*x\). We use
them to produce one row with its power index at the desired receiver.
All the original output rows must return their matching wires.

\subsection{One new row per lane}\label{sec:lower-rows}
Keep the auxiliary rows. For one lane abbreviate \(b=b_\nu\),
\(\chi=\chi_\nu\). List the distant centres as \(s_i=\chi x_i\),
\(1\le i\le k_{\rm f}\), so \(s_1=\chi A\) and \(s_{k_{\rm f}}=q_0s_1\).
Let \(s_*=s_{k_{\rm f}}\) and write \(Y_i\) for the distant variables.
To pass their information to a new variable \(Y\), put its extraction
index at the same site \(-LD\) as that of \(Y_{k_{\rm f}}\). Take
\[
                  F=b(s-s_1),\qquad G=L(s_*-s).
\]
Let \(R_{\rm new}\) be the supremum for the auxiliary and target rows.
The target references cost
\[
 D_{\kappa,{\rm new}}=\sum_\nu (L+b)\,
 b_\kappa\left(\frac{bs_1+Ls_*}{L+b}\right),
\]
where \(b,s_1,s_*\) are taken in lane \(\nu\). We prove
\begin{equation}\label{eq:replace-output}
       R_{\rm new}-D_{\kappa,{\rm new}}\le R_0-D_\kappa .
\end{equation}

The differences \(Y_i-Y_{i+1}\) are available at the negative
site by subtraction and at the positive site by subtracting
\(y-Y_i\) from \(y-Y_{i+1}\). At \(s_i\) all four heights are at least
\[
       d_*x_i-L(s_{i+1}-s_i)\ \ge\ (d_*-1/m)x_i=b s_i> F(s_i).
\]
Lower the intercepts on both sides to reach \(F(s_i)\) exactly
there. Interpolating their slopes \(-L,L\) to \(b\) supplies the
difference at \(F\).

Keep the original rows at their original scores.
Lower the intercepts of copies of the powers of \(Y_1\) and \(y-Y_1\)
until their lines pass through \((s_1,0)\).
The pairs for \(Y_1\), \(y\) at \(O\) and \(y-Y_1\) are now collinear
in site and intercept, with strictly decreasing intercepts.
In Lemma~\ref{lem:two-transfers} the cost \eqref{eq:relay} vanishes
by homogeneity of \(\phi\). Thus \(y-Y_1\) is available at \(O\) with zero
intercept. Interpolate with the positive end to reach \(F\).

The last extraction intercept is \(Ls_*+d_*x_{k_{\rm f}}\ge Ls_*\).
Hence \(Y_{k_{\rm f}}-Y\) is available at \(G\). Send its powers to \(F\)
at the target reference charge. At \(F\) we now have
\[
 y-Y=(y-Y_1)+\sum_{i<k_{\rm f}}(Y_i-Y_{i+1})+(Y_{k_{\rm f}}-Y).
\]
No old output variable occurs in the result. Keep every old head
and prescribe the same near-optimal total \eqref{eq:wire-list} at
both ends of each old row. The extraction degree in each copy is
at most the head exponent, so equal totals force a match in every
copy. This returns all of \(D_\kappa\), including the near rows.
Apply Lemma~\ref{lem:sector} to repetitions of a fixed target sector
and let the number of copies grow to obtain \eqref{eq:replace-output}.

\subsection{Testing a residue before reduction}\label{sec:before-reduction}

Let \(M=2^d,\ Q=2M\) with \(d\ge0\). To test \(z\equiv\rho\bmod Q\),
\(0\le\rho<Q\), omit \(\rho\) from the \(Q\) consecutive roots starting there.
A full block of length \(M\) will select the extraction degree.
\begin{equation}\label{eq:directdigit}
 B_d(X)=\frac{\prod_{0\le a<M}(X-a)}{2^{M-1}},\qquad
 L_{Q,\rho}(X)=\frac{\prod_{1\le a<Q}(X-\rho-a)}{2^{Q-d-2}} .
\end{equation}

\begin{lemma}\label{lem:digittranslate}
At \(X=z+MY\), \(z\in\Z\), both polynomials have integer coefficients.
Modulo two,
\begin{equation}\label{eq:binarytranslation}
 B_d(X)=\floor{z/M}+Y,\qquad
 L_{Q,\rho}(X)=\ind_{\{z\equiv\rho\bmod Q\}}
            +Y\ind_{\{z\equiv\rho\bmod M\}}.
\end{equation}
\end{lemma}
\begin{proof}
For \(h\in\{M,Q\}\) and \(v\in\Z\), divide each factor \(v+MY-a\),
\(0\le a<h\), by the largest power \(2^{e_a}\) dividing both \(v-a\)
and \(M\). Exactly \(h/2^i\) indices have \(e_a\ge i\) for
\(1\le i\le d\). Hence \(\sum_a e_a=\sum_{i=1}^d h/2^i=h-h/M\).
For \(e_a<d\) the quotient has odd constant and even linear coefficient,
so reduces to one. For \(e_a=d\) it is \(Y+(v-a)/M\).

For \(h=M,\ v=z\), only \(a=z\bmod M\) has \(e_a=d\).
Then \((z-a)/M=\floor{z/M}\).
For \(h=Q,\ v=z-\rho\), omit \(a=0\). The remaining exponents sum to
\(Q-2-e_0\ge Q-2-d\). Any excess gives zero modulo two.
Equality holds precisely when \(M\mid v\), and then only \(a=M\) has
\(e_a=d\). Its quotient \(Y+v/M-1\) has odd constant exactly when \(Q\mid v\).
\end{proof}

\subsection{Residues and the cancellation of the two estimates}\label{sec:extraction}
Each integer now has one row. Write its intercepts as \(-\alpha,\beta\),
its distance as \(D'\) and its modulus as \(Q=2M\).
For \(Z=z+MY\), each candidate residue \(\rho\) and \(j\ge0\), form the column
\begin{equation}\label{eq:complete-bit}
 L_{Q,\rho}(Z)\, W_Q(Z)^j,\qquad W_Q=B_d-B_d^2 .
\end{equation}
At the power site use a rational combination of degrees up to
\(Qj+Q-1\), since \(\deg W_Q=Q\). At the extraction site multiply
degree \(e\) by \((-M)^e\), replacing \(z-Y\) by \(z+MY\).
Both maps are independent of the assignment. Their combined
coefficients are integral by Lemma~\ref{lem:digittranslate}.
Modulo two, \(W_Q(Z)=Y+Y^2\), so \(W_Q(Z)^j=Y^j(1+Y)^j\).
Thus \eqref{eq:complete-bit} vanishes below degree \(j\) modulo two,
and its coefficient at \(j\) tests the residue.

Give the new power index intercept \(-Q\alpha\).
The degree bound limits the score increase to \((Q-1)\alpha/\kappa\)
per copy. At fixed \(\kappa\) choose the same near-optimal total
\eqref{eq:wire-list} at both ends, with drop
\((Q\alpha+\beta)/D'\) per unit length.
\par\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg]
\path[use as bounding box](0,0) rectangle(438,129);
\node[fs]at(102,119){Two copies, \(j_1=1,\ j_2=2\)};
\begin{scope}[shift={(33,18)}]
\fill[lo!6](0,0)--(75,0)--(0,48)--cycle;
\fill[lo!11](25,32) rectangle(150,81);
\draw[lo,densely dashed,line width=.56pt](25,81)--(25,32)--(150,32);
\draw[lo,line width=.9pt](0,48)--(75,0);
\foreach \x in {1,2,3,4,5,6} {
 \draw[graphite!23,thin] (25*\x,0)--(25*\x,82);
 \node[fmath]at(25*\x,-8){\(\x\)};}
\foreach \y in {1,2,3,4,5}{
 \draw[graphite!23,thin](0,16*\y)--(151,16*\y);
 \node[fmath]at(-9,16*\y){\(\y\)};}
\node[ft,fmath,text=lo,fill=white,inner sep=1.3pt]at(88,15){\(e_1+e_2=3\)};
\draw[lo,thin](82,15)--(59,10);
\draw[axis](0,0)--(161,0)node[right=2pt]{\(e_1\)};
\draw[axis](0,0)--(0,89)node[above=1.2pt]{\(e_2\)};
\foreach \x in {1,3}\foreach \y in {2,3,4,5}
  \node[figdot] at(25*\x,16*\y){};
\node[figdot,fill=lo,minimum size=5pt]at(25,32){};
\draw[lo,line width=.9pt] (25,32)circle[radius=5pt];
\draw[hi,line width=.9pt] (46,28)--(54,36) (46,36)--(54,28);
\node[fi,fill=lo!11,inner sep=1.9pt]at(115,56){\(e_1\ge1\)\\[2pt]\(e_2\ge2\)};
\end{scope}
\draw[rule](217,5)--(217,124);
\node[fs]at(329,119){Coefficients modulo two};
\node at(329,96){\(Q=2,\ z=\rho=1\) (both residues correct)};
\node at(329,76){\(L_{2,1}=1+Y,\qquad W_2=Y+Y^2\)};
\node at(329,51){\((1+Y)W_2=\textcolor{lo}{Y}+Y^3\)};
\node at(329,32){\((1+Y)W_2^2=\textcolor{lo}{Y^2}+Y^3+Y^4+Y^5\)};
\node[fi,text=hi]at(329,10){The two \(Y^2\) terms in copy 1 cancel.};
\end{tikzpicture}
\caption{Evaluate \eqref{eq:complete-bit} at \(Z=1+Y\). Reduce the coefficients modulo two and add the exponents as integers.
The dots give the support of the product in separate variables \(Y_1,Y_2\).
The cross marks a cancellation. The shaded upper region \(e_i\ge j_i\)
meets \(e_1+e_2=3\) only at \((1,2)\). That dot disappears if either residue is wrong.}
\label{fig:newton}
\end{figure}
\keepspace{13}

Combine the source sectors over \(\Q\) to obtain an integral tensor
\(C\) on \(k\) copies. Modulo two every surviving entry has \(e\ge j\).
Equal totals force \(e=j\) in each copy (Figure~\ref{fig:newton}).
The resulting wires \(\mathcal W\) have the same price in both fields.
\ATGrule{reduce}{reduction}{Reduce mod 2}Apply \eqref{eq:reduction} to \(C\).
The two maps need not reduce separately.
\[
 \bar C=(T^+)^{\otimes k}\otimes\mathcal W,\qquad
 k\JJ(T^+)+\HH(\mathcal W)=\ATGtext{\JJ(\bar C)\le\HH(C)} .
\]
Add the score of \(C\), apply Lemma~\ref{lem:sector} and divide by \(k\).
Each wire on the left now contributes the rate in \eqref{eq:hingevalue}.
Let \(k\to\infty\), then let the shortfall in \eqref{eq:wire-list} tend to zero.
Summing over the rows \(i\) gives
\[
 \JJ(T^+)+\sum_i D'_i b_\kappa\!\left(\frac{Q_i\alpha_i+\beta_i}{D'_i}\right)
 \le R_{\rm new}+\frac1\kappa\sum_i(Q_i-1)\alpha_i .
\]
The auxiliary rows have \(Q\alpha+\beta=2V_*R\) and return \(U_\kappa\).
For a target row \(Q=q_0,\ \alpha=bs_1,\ \beta=Ls_*,\ D'=L+b\).
The residue is \(y_\nu\) by \eqref{eq:cut-sum}. Since \(s_*=q_0s_1\),
the loss from changing the wire charge is at most
\[
 (L+b)\log\frac{(L+b)s_*}{bs_1+Ls_*}
 \le (L+b)\log(1+b/L)\le (L+b)b/L\le1
\]
by Section~\ref{sec:output-supply}, \(L\ge1\) and \(0<b\le1/2\).
This proves \eqref{eq:recoveredpressure} by \eqref{eq:replace-output}, since
\[
 \JJ(T^+)+U_\kappa\le R_{\rm new}-D_{\kappa,{\rm new}}+n+O(1/\kappa)
 \le R_0-D_\kappa+n+O(1/\kappa).
\]

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{proof}[Proof of Proposition~\ref{prop:table-upper}]
With \(X\) and all rows fixed, combine \eqref{eq:recoveredpressure} and
\eqref{eq:k9-joint} in order.
\[
 \JJ(T^+)-n-o_\kappa(1)
   \ATGle{reduce}{mod \(2\)} R_0-D_\kappa-U_\kappa
   \ATGle{combine}{sum over \(p\)} R_1-D_\kappa-U_\kappa+O(1/\kappa).
\]
Use \eqref{eq:after} for the right side. The reference charges
cancel before \(\kappa\to\infty\), leaving
\begin{equation}\label{eq:list-margin}
 \JJ(T^+)-\HH(T)-\BB
 \le\sum_\nu\chi_\nu^{-1}\left(\frac{H_y}2-mG(X)\right)
                  + O\big(n(1+m^2J^4/X)\big).
\end{equation}
Divide by \(B_0=(1/2-3/m)\sum_\nu\chi_\nu^{-1}\ge n/5\).
The factor \(1/\chi_\nu\) in the integral matches that in the receiver
distance. The coefficient of \(-mG(X)\) is at least two, and \(G(X)\ge0\).
Since \(N/m=O(J)\), we have \(H_y/(1-6/m)=Nc+O(J)\).
This gives \eqref{eq:table-upper}.
\end{proof}
\end{minipage}\par

\begin{wholeplate}{\RHmaptitle}{dependencies}
\begin{tikzpicture}[atg,
 result/.style={font=\footnotesize,inner xsep=1.8pt,inner ysep=1.7pt,outer sep=1.4pt},
 use/.style={draw=graphite,line width=.65pt,-{Stealth[length=3.9pt,width=3.7pt]}},
 rec/.style={use,draw=lo,line width=.83pt},
 bill/.style={use,draw=hi,dash pattern=on 2.8pt off 1.5pt,line width=.80pt}]
\path[use as bounding box](0,0)rectangle(440,570);
\newcommand{\stepbox}[5]{\node[result] (#1) at (#2,#3)
 {\textbf{#4}\\[1.5pt]#5};}
\newcommand{\ppp}[1]{Prop.~\ref{#1}}
\newcommand{\lllref}[1]{Lemma~\ref{#1}}
\newcommand{\ttt}[1]{Theorem~\ref{#1}}
\node[fh] at(0,563){\RHmaptitle};
\node[fe,fi] at(440,563){\hyperref[sec:use-atg]{\ATGtext{ATG index, p.~\pageref*{sec:use-atg}}}};
\fill[atgink!5](0,466) rectangle (440,546);
\draw[atgink,line width=1.55pt](0,466)--(0,546);
\node[ft,fs,text=atgink]at(9,535){\hyperref[sec:pair-bounds]{\ATGtext{Arithmetic tensor geometry}}\quad Theorems~\ref{th:prefix} and~\ref{th:rough}};
\node[fe,fi]at(432,535){\hyperref[fig:priceproof]{Proof outline in Figure~\ref*{fig:priceproof}, p.~\pageref*{fig:priceproof}}\qquad\hyperref[sec:from-atg]{Appendix~\ref*{sec:from-atg}}};
\draw[rulegray!70,line width=.4pt](141,526)--(141,472) (266,526)--(266,472);
\stepbox{geom}{71}{515}{Joint convexity}{Free copies in the convex hull}
\stepbox{costbit}{71}{483}{Share a bit \eqref{eq:finlabels}}{\(W(S)\log2\) in both fields}
\stepbox{sum}{204}{515}{Add in pairs \eqref{eq:binsum}}{\(\lceil\lgz r\rceil\) rounds for \(r\) terms}
\stepbox{mod}{204}{483}{Reduce mod 2 \eqref{eq:reduction}}{\(\JJ(\bar C)\le\HH(C),\ \bar C\ne0\)}
\stepbox{each}{353}{515}{Add before minimizing \eqref{eq:local-saving}}{\(\HH(BG_p)-\HH(R_{pi})+\lambda v_p(R_{pi})\log p\)}
\stepbox{product}{353}{483}{Count the size once \eqref{eq:rsum}}{\(\sum_p d_p\le\lambda\log\|B\|_1\)}
\stepbox{data}{220}{443}{\S\S\ref{sec:observations}--\ref{sec:construction}\quad The same integer on every slope interval \eqref{eq:full-poly}}
 {\(\displaystyle y_\nu=\mathcal E+\sum_iR_i=\sum_{i<\ell}R_i+G_\ell+\sum_{i\ge\ell}S_i\)}
\draw[rec] (data.west)--(100,423);
\draw[bill](data.east)--(340,423);
\draw[rule](220,415)--(220,172);
\node[fs,text=lo]at(108,412){Binary recovery\quad\seclink{sec:sharing}};
\node[fs,text=hi]at(332,412){Divisibility of coefficients\quad\S\S\ref{sec:wire-sums}--\ref{sec:auxiliary-account}};
\stepbox{two}{55}{387}{\ATGback{rays}{Read equal sums} \eqref{eq:ray-identity}}{Opposite rays, \ppp{prop:knowledge}}
\stepbox{fix}{164}{387}{Correction mod \(2\Lambda\)}{\(\GG-\Lambda xy\), \ppp{prop:records}}
\stepbox{sup}{276}{387}{\ATGback{wire}{Count degree lists}}{\seclink{sec:wire-sums}, \eqref{eq:hingevalue}--\eqref{eq:hinge}}
\stepbox{rows}{385}{387}{Two scales for \(y_\nu\)}{\seclink{sec:row-nodes}, \eqref{eq:heavy}}
\stepbox{lanes}{55}{348}{Finite differences}{across lanes \eqref{eq:one-product}}
\stepbox{cut}{164}{348}{Subtract \(\sum_i\Sigma_S R_i\)}{\seclink{sec:lower}, \eqref{eq:visible}}
\stepbox{near}{276}{348}{\ATGback{cover}{Translation, order \(m\)}}{\lllref{lem:split}, Thm.~\ref{th:digit-tag}}
\stepbox{far}{385}{348}{Frobenius, order \(p\)}{\eqref{eq:dilate}, \seclink{sec:adjacent-powers}}
\draw[rec]([xshift=14pt]two.south)--([xshift=-18pt]cut.north);
\draw[rec](fix)--(cut);
\draw[bill](sup)--(near);
\draw[bill](rows)--(far);
\draw[bill]([xshift=-27pt]rows.south)--([xshift=32pt]near.north);
\stepbox{ip}{55}{309}{\ATGback{flips}{Loss from \(x\cdot y=s\)}}{\(\le 96km^{-32}\), \ppp{prop:binary}}
\stepbox{bit}{164}{309}{Recover bit \(s_{j,\nu}\)}{\seclink{sec:row-cost}}
\stepbox{actions}{276}{309}{\(y_\nu\equiv_{n_p}u_i+v_i\)}{\eqref{eq:local-replacement}, \seclink{sec:adjacent-powers}}
\stepbox{sim}{385}{309}{\ATGback{combine}{Count \(\log\|B\|_1\) once}}{\ttt{th:rough}, \eqref{eq:rsum}}
\draw[rec]([xshift=31pt]lanes.south)--([xshift=-10pt]bit.north);
\draw[rec](cut)--(bit);
\draw[bill](near)--(actions);
\draw[bill]([xshift=-29pt]far.south)--([xshift=17pt]actions.north);
\stepbox{costold}{55}{270}{Send both pieces}{per cut, \eqref{eq:finlabels}, \eqref{eq:splitcost}}
\stepbox{costnew}{164}{270}{\ATGback{read}{Add lower bounds}}{in order, \eqref{eq:read-order}, Thm.~\ref{th:cycle}}
\stepbox{tag}{332}{270}{Change both intercepts\quad \ttt{th:finite-tag}}
 {\ATGback{combine}{\(R_0\le R_1+O(1/\kappa)\)} \eqref{eq:k9-joint}}
\draw[rec]([xshift=31pt]ip.south)--([xshift=-30pt]costnew.north);
\draw[rec](bit)--(costnew);
\draw[bill](actions.south)--([xshift=-26pt]tag.north);
\draw[bill](sim.south)--([xshift=26pt]tag.north);
\stepbox{net}{108}{230}{\ATGback{width}{Cancel the common cost \(cP_*\)}}{\(\HH(T)\) and \(\JJ(T^+)\) in \eqref{eq:digitwidth}}
\stepbox{recover}{276}{230}{\ATGback{reduce}{Recover \(T^+\) over \(\F_2\)}}{\eqref{eq:reduction}, \lllref{lem:digittranslate}}
\stepbox{area}{385}{230}{\ATGback{area}{Send \(Y_i-Y_{i+1}\)}}{\(\dd s/s^2\) in \eqref{eq:adj-transfer}--\eqref{eq:area}}
\draw[rec](costold.south)--([xshift=-9pt]net.north);
\draw[rec](costnew.south)--([xshift=9pt]net.north);
\stepbox{low}{108}{187}{Lower bound\quad \ppp{prop:assembly}, \eqref{eq:k8-digitresult}}{\((N-m)c-O(1)\le\Delta_T\)}
\stepbox{high}{332}{187}{Upper bound\quad \ppp{prop:table-upper}, \eqref{eq:table-upper}}{\(\Delta_T\le Nc-2mG(X)+O(J)\)}
\draw[rec](net)--(low);
\draw[bill](recover.south)--([xshift=-23pt]high.north);
\draw[bill](area.south)--([xshift=23pt]high.north);
\draw[bill](tag.south)--(high.north);
\draw[rule](0,157)--(139,157)(301,157)--(440,157);
\node[fmath]at(220,158){\(X\asymp m^2J^3\)};
\stepbox{prime}{220}{128}{\ttt{th:sample}}
 {\(\displaystyle G(X)\le\frac{\log2}{2}+O(J/m)\)}
\draw[rec]([xshift=34pt]low.south)--([xshift=-20pt]prime.north);
\draw[bill]([xshift=-34pt]high.south)--([xshift=20pt]prime.north);
\stepbox{kernel}{64}{78}{Mellin transform \eqref{eq:reflect}}{\(M_I(z)M_I(1-z)\ne0\)\\in \(0<\Re z<1\)}
\stepbox{landau}{220}{78}{Landau for \(f\ge0\), \seclink{sec:landau}}{The transform is holomorphic\\on \(\Re s>-1/2\)}
\stepbox{euler}{376}{78}{Euler product \eqref{eq:prime-transform}}{\(-a(s)\,\zeta'(1+s)/\zeta(1+s)\)}
\draw[use](prime)--(landau);
\draw[use](euler)--(landau);
\stepbox{exclude}{142}{24}{No zeros of \(\zeta(z)\)}{\(1/2<\Re z<1\)}
\stepbox{rh}{327}{24}{\ttt{th:rh}\quad Functional equation}{\(\zeta(\rho)=0,\ 0<\Re\rho<1\ \Rightarrow\ \Re\rho=1/2\)}
\draw[use]([xshift=-16pt]landau.south)--([xshift=21pt]exclude.north);
\draw[use]([xshift=16pt]kernel.south)--([xshift=-21pt]exclude.north);
\draw[use](exclude)--(rh);
\end{tikzpicture}
\caption{Arrows point to selected uses. Red labels link to the steps using ATG.
Split \(BG_p=\sum_i R_{pi}\) at each prime. For \(d_p\), minimize the price drop plus the valuation term over \(i\), then subtract \(W(S)\log\ell_p\). Use the same \(\HH\) in \eqref{eq:local-saving} and \eqref{eq:reduction}.
Reference charges cancel between \eqref{eq:recoveredpressure} and
\eqref{eq:after}, giving \eqref{eq:list-margin}.
The rank corollaries of Section~\ref{sec:local} and the limit \eqref{eq:frequency}
are separate consequences.}
\label{fig:dag}
\end{wholeplate}
\division{foundations}{Construction of the tensor prices}
\renewcommand{\floor}[1]{\lfloor #1\rfloor}
\renewcommand{\ceil}[1]{\lceil #1\rceil}
\phantomsection\label{start:atg}
We start with four sites and no distances. The price of sharing a bit
defines a distance. Counting at four sites rules out a line, and counting
powers gives the parallelogram law. We then compare congruent arrays to
obtain a single price over \(\Q\) for reduction modulo two
(Theorem~\ref{th:prefix}) and the sum over primes (Theorem~\ref{th:rough}).

\par\bigskip
\art{fig:priceproof}{\pic{%
  result/.style={font=\fontsize{9.1}{10.6}\selectfont,align=center,
    inner xsep=2pt,inner ysep=1.5pt,outer sep=1.2pt},
  edge/.style={draw=graphite,line width=.58pt,-{Stealth[length=3.65pt,width=3.7pt]}},
  band/.style={font=\sffamily\bfseries\small,inner sep=0pt},
  note/.style={font=\sffamily\footnotesize,inner sep=0pt},
  geo/.style={draw=links!55!black,fill=white,line width=.55pt}}

\fill[links!5] (0,362) rectangle (438,551);
\draw[links!67!black,line width=.85pt](0,551)--(438,551);
\node[band,text=links!68!black,anchor=west] at(0,563){\ATGmaptitle};
\node[note,anchor=east] at(438,563){\hyperref[fig:dag]{Uses in Figure~\ref*{fig:dag}, p.~\pageref*{fig:dag}}\quad\hyperref[sec:use-atg]{\ATGtext{ATG index, p.~\pageref*{sec:use-atg}}}\quad\hyperref[sec:from-atg]{\ATGtext{Appendix~\ref*{sec:from-atg}}}};
\node[result] (division) at(73,534)
  {\textbf{Compress network records}\\Diagonal argument, \S\S\ref{sec:patch}--\ref{sec:diagonal}};
\node[result] (prices) at(219,534)
  {\textbf{Price from finite tests}\\Lemmas~\ref{lem:substitution}--\ref{lem:replacement}};
\node[result] (insert) at(365,534)
  {\textbf{Extend to new sites}\\Theorem~\ref{th:insert}};
\node[result] (obstruction) at(73,499)
  {\textbf{Test \((a,b,a,b)\), Thm.~\ref{th:side-obstruction}}\\Short lists fail for some \(n\) \eqref{eq:side-layer}};
\node[result] (gap) at(219,499)
  {\textbf{\(d_{02}+d_{13}\) strictly largest}\\\S\ref{sec:four-certificate}, \eqref{eq:pair-margin}};
\node[result] (motion) at(365,499)
  {\textbf{Move by the same fraction}\\\S\ref{sec:cross}, Lemmas~\ref{lem:equal-site}--\ref{lem:motion}};
\node[result] (powers) at(73,464)
  {\textbf{Count degree lists}\\\S\ref{sec:wire-sums}, \eqref{eq:hinge}};
\node[result] (plane) at(219,464)
  {\textbf{Parallelogram law}\\\S\S\ref{sec:quadratic-form}--\ref{sec:grid}, \eqref{eq:integer-variance}};
\node[result] (seminorm) at(365,464)
  {\textbf{Bit prices give a norm}\\\S\S\ref{sec:three-rays}--\ref{sec:flat}, \eqref{eq:price-limit}};
\node[result] (shared) at(73,429)
  {\textbf{Bit cost \(\le W(S)\log 2\)}\\\S\ref{sec:letter-proof}, \eqref{eq:finlabels}};
\node[result] (regular) at(219,429)
  {\textbf{Join \(K\) copies of each wire}\\\S\ref{sec:height-prices}, \eqref{eq:target-fee}};
\node[result] (height) at(365,429)
  {\textbf{One price for all moduli}\\Lemma~\ref{lem:strict-prices}, \eqref{eq:rheight}};
\draw[geo](9,367)rectangle(137,403);
\draw[geo](301,367)rectangle(429,403);
\node[result] (tests) at(73,385)
  {\textbf{Reduce mod 2}\\Theorem~\ref{th:prefix}, \eqref{eq:reduction}\\\(\JJ(\bar C)\le\HH(C),\;\bar C\ne0\)};
\node[result] (calibration) at(219,385)
  {\textbf{No cheaper lift of a wire}\\\S\ref{sec:wires}, \eqref{eq:binary-calibration}};
\node[result] (local) at(365,385)
  {\textbf{Count the size once}\\Theorem~\ref{th:rough}, \eqref{eq:rsum}\\\(\sum_p d_p\le\lambda\log\|B\|_1\)};
\draw[edge] (division) -- (obstruction);
\draw[edge] (prices) -- (insert);
\draw[edge] (prices) -- (gap);
\draw[edge] (insert) -- (motion);
\draw[edge] (obstruction) -- (gap);
\draw[edge] ([xshift=32pt]gap.south) -- ([xshift=-32pt]seminorm.north);
\draw[edge] (motion) -- (seminorm);
\draw[edge] (seminorm) -- (plane);
\draw[edge] (powers) -- (plane);
\draw[edge] ([xshift=-32pt]plane.south) -- ([xshift=32pt]shared.north);
\draw[edge] (plane) -- (regular);
\draw[edge] (shared) -- (regular);
\draw[edge] (regular) -- (height);
\draw[edge] ([xshift=-32pt]height.south) -- ([xshift=32pt]calibration.north);
\draw[edge] (calibration) -- ([xshift=65pt]tests.center);
\draw[edge] (shared) -- ([yshift=19pt]tests.center);
\draw[edge] (height) -- ([yshift=19pt]local.center);
\stoppic}{For every integer \(s\ge1\), some multiple of \(s\) admits no short list in \eqref{eq:side-layer}.
A unique largest pairing sum rules out a line. In Section~\ref{sec:quadratic-form}
the count in Section~\ref{sec:wire-sums} forces the norm to be Euclidean.
Section~\ref{sec:letter-proof} uses the ordered readings of Section~\ref{sec:equation}
to price a shared letter. The boxed bounds use the same \(\HH\) in Figure~\ref{fig:dag}.}

\proofgroup{sec:four-proof}{sec:four-proof}{Counting equalities at four sites}
\section{A lower bound on the number of side tables}\label{sec:four-proof}
For four points on a line the two largest sums of distances over
the three pairings agree. To obtain two independent directions,
Section~\ref{sec:four-certificate} forces a strict gap. We prove the
counting obstruction that gives this gap.

\head{Counting rows with equal opposite entries}
A row \(t=(t_0,t_1,t_2,t_3)\) assigns an \(n\)-bit word
to each corner in clockwise order. In a multiset of rows let
\(H(t)\) be the multiplicity of \(t\). How many rows have the form \((a,b,a,b)\)?
Let \(X_n(t)=\mathbf 1_{t_0=t_2}\mathbf 1_{t_1=t_3}\)
test this condition. For an integer table \(V\) write
\[
 C_V(H)=\sum_t H(t)V(t),\qquad C_{X_n}(H)=\sum_{a,b}H(a,b,a,b).
\]

Instead of checking both equalities directly, allow the two ends
of each side to share an index. Use \(u\) bits on each horizontal
side and \(v\) bits on each vertical side.
Each local table takes the word at its corner and the two
incident indices. Multiplying the four entries and summing over
the shared indices gives
\begin{equation}\label{eq:side-table}
 Q(t)=\sum_{i,j,a,b}
 T_0(t_0,i,b)T_1(t_1,i,a)T_2(t_2,j,a)T_3(t_3,j,b).
\end{equation}
Here \(u,v\) are nonnegative integers with \(u+v\le n\).
A zero-bit index has one value. We call \(Q\) a side table
when the four local tables \(T_i\) have entries \(0,1,-1\).

\art{fig:crossing}{\pic{}
\draw[ln](206,0)--(206,162);
\foreach \x/\t in {92/{Target \(X_n(t)\)},322/{One side table \(Q(t)\)}}{
 \node[tagx]at(\x,155){\t};}
\foreach \d in {45,275}{
 \begin{scope}[xshift=\d pt]
 \foreach \a/\b/\sign/\i in {0/116/-1/0,94/116/1/1,94/52/1/2,0/52/-1/3}{
   \draw[ink,thick](\a,\b)--({\a+24*\sign},\b);
   \node at({\a+36*\sign},\b){\(t_{\i}\)};}
 \ifnum\d=45
   \draw[line width=1.2pt,ink] (0,116)--(94,52);
   \draw[white,line width=5pt] (0,52)--(94,116);
   \draw[line width=1.2pt,accent](0,52)--(94,116);
   \foreach \a/\b in {0/116,94/116,94/52,0/52}{\fill[ink](\a,\b)circle(2pt);}
   \node at(47,26){\(\mathbf1_{t_0=t_2}\,\mathbf1_{t_1=t_3}\)};
   \node[lab] at(47,6){\(n\) bits per diagonal};
 \else
   \draw[ink,line width=1pt](0,116)--node[above]{\(i\)}(94,116)
     (0,52)--node[below]{\(j\)}(94,52);
   \draw[ink,dashed,thick](0,52)--node[left]{\(b\)}(0,116)
     (94,52)--node[right]{\(a\)}(94,116);
   \foreach \a/\b/\i in {0/116/0,94/116/1,94/52/2,0/52/3}{
     \node[draw,fill=white,minimum width=20pt,minimum height=17pt]at(\a,\b){\(T_{\i}\)};}
   \node at(47,90){\(\displaystyle\sum_{i,j,a,b}T_0T_1T_2T_3\)};
   \node[lab]at(47,68){Each \(T_h\) gives \(0,\pm1\)};
   \node[lab]at(47,23){\(i,j\) have \(u\) bits each. \(a,b\) have \(v\) each.};
   \node[lab]at(47,6){\(u+v\le n\) internal bits at each corner};
 \fi
 \end{scope}}
\stoppic}{For fixed external words each box uses the three labels
on its incident lines. There are \(2^{2u+2v}\) choices of the side
indices, so \(|Q(t)|\le2^{2n}\).}

\head{Approximating real multiples of the count modulo one}
We will use each replacement inside a larger sum. Its coefficient
can change as we expand that sum. For a real array \(A\) put
\(\|A\|_{\R/\Z}=\max_j\dist(A_j,\Z)\).
For positive integers \(D,R\), say that a length \(n\ge1\)
\emph{passes} if some list of \(l\le 2^{n/D}\) side tables satisfies
\begin{equation}\label{eq:side-layer}
 \forall\,\theta\in\R\ \exists\,b_1,\ldots,b_l\in\R,\qquad
 \left\|\theta X_n-\sum_{i=1}^l b_i Q_i\right\|_{\R/\Z}\le 2^{-Rn}.
\end{equation}
Widths and local tables may vary within the list, fixed before
\(\theta\). One choice of coefficients must work on every row.
Thus \(\sum_i b_i C_{Q_i}(H)\) recovers \(\theta C_{X_n}(H)\)
modulo one to within \(2^{-Rn}\sum_t|H(t)|\), even for signed
integer counts \(H(t)\). We use one multiplier for each requested width.
Lemma~\ref{lem:finite-lift} gives an exact expansion by retaining
both the integer discrepancy and the rounding error.

\begin{theorem}[Four-site obstruction]\label{th:side-obstruction}
There are positive integers \(D,R\) for which every sequence
\(s,2s,3s,\ldots\), \(s\ge1\), contains a length \(n\) that fails.
\end{theorem}

First suppose one cut works for the entire list.
Write \(k\) for the length of each word.

Suppose \(k\ge12\), there are \(m\le 2^{k/2}\) tables, and
\(v\le k/2\) in all of them. For a set \(A\) of top pairs record
\[
 \sum_{(t_0,t_1)\in A}\sum_i T_0(t_0,i,b)T_1(t_1,i,a)
\]
for each table and each choice of the two vertical indices \(a,b\).
There are at most \(m2^k\) such integers of modulus at most
\(2^{2k}2^k\). Their record uses at most
\((3k+2)m2^k<2^{2k}\) bits, since \((3k+2)^2<2^k\)
at \(k=12\) and the left side grows by a factor less than two.
There are \(2^{2k}\) independent membership bits for \(A\),
so two sets give the same record. Fix \((t_2,t_3)\) to an ordered
pair in just one set. Multiply by the bottom factors and sum over
\(j,a,b\). The side counts agree, but the crossing counts
are one and zero. At \(\theta=1/2\) the difference has distance
\(1/2\) from the integers, exceeding the possible error
\(2^{2k}2^{-Rk}\) on the difference for \(R\ge3\).
Interchanging corners 1 and 3 handles the case \(u\le k/2\)
throughout. One width is always at most \(k/2\), but the cut can depend on the table.

Suppose all positive multiples of some \(b\ge1\) pass for the constants
of Lemma~\ref{lem:patch}. A local circuit \(f\) gives a count \(F_f(x)\)
on input bits \(x\). We construct a single count \(V(x)\), independent of \(f\).
It counts multisets of records with weights, permitting code \(p\)
exactly when \(x_p=1\).
Write \(u\simeq_\epsilon v\) for \(u-v\in2\Z+[-\epsilon,\epsilon]\).
The contradiction in Section~\ref{sec:diagonal} has the following form.
\[
 \begin{array}{@{}l@{\qquad}cc@{\qquad}l@{}}
 \text{Compression} &\forall f&\exists x& F_f(x)\simeq_{1/4}V(x)\\
 \text{Circuit construction} &\exists f&\forall x& F_f(x)=1+V(x).
 \end{array}
\]
For each \(f\) we fix the compressed record codes before setting
\(x_p=1\) exactly at those codes. Applying the first line to the
circuit in the second then gives a difference of one.
To compress, replace parts by disks. A replacement with more than
three vertices per cut port requires a large absolute exponent.
The tests in \eqref{eq:coupledclip} bound the sum of these absolute
values. We compress at each address, join the cables and compress
again, displaying only cuts and input readings.

\sect{Replacement of a network with ordered boundary sites}{sec:patch}
A vertex has four ports in cyclic order, numbered from zero. Pair ports
into edges, allowing loops and parallel edges. Unpaired ports are stubs.
Each vertex has numbered states. Each state gives a sign \(0,\pm1\) and an ordered pair of
messages per port. An edge matches \((i,j)\) to \((j,i)\). An
ordinary wire uses \(i=j\). A stub requires equality except at an open
stub where both messages are prescribed. Sum products of signs over
compatible state choices to obtain the boundary table on these
prescriptions. Width \(w\) allows \(2^w\) states per vertex and \(w\)
bits per message.

\head{Disks}
Trace faces by crossing an edge and advancing one port, just advancing
at stubs. For \(v\) vertices, \(e\) edges, \(f\) face cycles and \(c_0\)
connected components put \(2\gamma=2c_0-v+e-f\). Initially all ports are
stubs and \(\gamma=0\). Adding an edge exchanges two successors, splitting a
cycle or joining two. Between components it decreases both \(c_0\) and
\(f\) by one. Thus genus \(\gamma\) never decreases. Deleting edges cannot increase it.

A disk is connected with genus zero and the open stubs on one face
in the prescribed order. A tree has one face since each edge joins
two components. To replace a connected part of a genus-zero network,
choose a spanning tree of the part. For this topological check only,
delete its other internal edges. The result still has genus zero.
Detach the edges to the outside, leaving a cut port at each end.

Let \(\pi\) pair cut ports and \(\tau\) give the next cut port on
each detached face. After rejoining, the face step on cut ports is
\[
 p\xrightarrow{\ \text{cross the join}\ }\pi(p)
  \xrightarrow{\ \text{follow the detached face}\ }\tau(\pi(p)).
\]
The change in face count is the cycle count of \(\tau\pi\)
minus that of \(\tau\). A disk with the tree's cut order gives
the same inside cycle of \(\tau\). The outside cycles, pairing,
number of added edges and number of components joined are unchanged.
Hence this replacement preserves genus zero.

\head{A square of pair tests}
At an early stop due to a large exponent we use this disk. For \(r\) variables taking letters from finite alphabets, with integer
weights and pairwise constraints, use an \(r\times r\) square grid,
ports clockwise from the top. Repeat letter \(i\) along row and column
\(i\), checking equality at \((i,i)\) and each pair at its intersection.
Use ordinary wires for copies and zero pairs on unused ports. Apply
weights once at the top of each column, where one can also prescribe
open arguments. All copies are forced. We expand integer weights into
signs below. The grid has \((r-1)^2\) cell faces and an exterior walk reading
the top stubs in order. These account for every face, since
\(f\le2-r^2+2r(r-1)\). Thus it is a disk.

\head{A dyadic expansion of the crossing table}
Cut two crossing equalities on \(k\)-bit words. With external
data \(x\) and the four ends \(z\) fixed, let \(H(x,z)\) count
the rest with signs. Inserting \(V\) gives
\((HV)(x)=\sum_z H(x,z)V(z)\).
We expand \(X_k\) before multiplying by any \(H\).
Using \(2m\) digits at \(\theta=2^{-m}\) places the quotient and
rounding error at opposite ends of the exponent range.

\begin{lemma}\label{lem:finite-lift}
If \(k\) passes \eqref{eq:side-layer} and \(1\le m\in\Z\) with \(2m\le Rk\),
then \(X_k\) is an exact sum of terms \(2^jQ\) with side tables
\(Q\). Use at most \(2m\,2^{k/D}\) terms from the passing list with
\(-m\le j<m\), together with at most \(2(4k+1)2^{4k}\)
additional terms with \(m-4k\le |j|\le m+4k\).
\end{lemma}
\begin{proof}
At \(\theta=2^{-m}\) reduce \(b_i\) into \([0,1)\) modulo one,
using integrality of \(Q_i\). Write
\(\theta X_k-\sum_i b_iQ_i=Z+\epsilon\) with \(Z\) integral
and \(|\epsilon|\le2^{-Rk}\) entrywise. Put \(P=2^{2m}\),
\(c_i=\floor{Pb_i}\). Then
\[
 2^mX_k=\sum_i c_iQ_i+PZ+E,\qquad
 E=P\epsilon+\sum_i(Pb_i-c_i)Q_i.
\]
In particular \(E\) is integral. There are at most \(2^k\)
tables with \(|Q_i|\le2^{2k}\), so \(|Z|,|E|\le2+2^{3k}\le2^{4k}\).
Divide by \(2^m\). A nonzero digit at position \(h\) of \(c_i\)
gives \(2^{h-m}Q_i\), \(0\le h<2m\). At a tuple \(z\) a nonzero
digit of \(|Z(z)|\) or \(|E(z)|\) gives its signed indicator
times \(2^{h+m}\) or \(2^{h-m}\), respectively. The indicator
is a side table with no shared bits and the sign at one corner.
There are \(2^{4k}\) tuples and \(0\le h\le4k\).
\end{proof}

\begin{lemma}[Expansion in terms of disks]\label{lem:patch}
For an integer \(K\ge1\) put \(N_0=4K,\ L=(4K+1)^2,\ C=4096(4K+1)^3\).
For integers \(J\ge6LC\) put
\[
 D_\square=4N_0^3,\qquad R_\square=4N_0^2J.
\]
For sufficiently large integer width \(w\), suppose a length \(k\)
passes \eqref{eq:side-layer} for \((D_\square,R_\square)\) with
\begin{equation}\label{eq:gap-blocks}
                       N_0^2 k\le w<2N_0^2 k .
\end{equation}
Take any network of at most \(K\) vertices of width \(w\)
with \(s\ge1\) open ports in a prescribed order. Put \(m=Jw\).
There is one list of at most \(2^{2w}\) disks \(V_i\) with
\(v_i\) vertices and the prescribed boundary order giving
the original table \(X\) on every boundary assignment \(x\),
\begin{equation}\label{eq:patch}
 X(x)=\sum_i2^{e_i}V_i(x),\qquad |e_i|\le 2m,\qquad
 v_i>3s\ \Longrightarrow\ |e_i|\ge m/4 .
\end{equation}
Here \(e_i\in\Z,\ v_i\le L\). Each disk has width at most
\(1000w\) and vanishes if any open pair lies
outside \([0,2^w)^2\). Grouping by \(r=(e_i)_+=\max(e_i,0)\)
gives
\[
            U_r(x)=\sum_{i:\,(e_i)_+=r}2^{e_i}V_i(x)
                 \ \in\ 2^r\Z .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:finite-lift} once, since \(2m<4JN_0^2k=R_\square k\).
Use the same expansion at every crossing. Within one step, keep the shaded exterior \(H\) fixed
and sum over the four words \(z\) at the dashed cut.
\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,every node/.style={inner sep=1pt,font=\small},
 cord/.style={line width=.8pt},pin/.style={circle,fill=ink,inner sep=1.35pt}]
 \foreach \x in {0,192}{
  \begin{scope}[shift={(\x,0)}]
   \fill[black!7] (-54,-29) rectangle (54,29);
   \draw[second,line width=.45pt] (-54,-29) rectangle (54,29);
   \fill[white](-27,-21) rectangle (27,21);
   \draw[accent,dashed,line width=.65pt](-27,-21) rectangle (27,21);
   \node at(-40,0){\(H\)};
   \node[text=accent,inner sep=.3pt] at(0,25){\(z\)};
   \ifnum\x=0 \node at(0,12.2){\(X_k\)};\fi
   \draw[cord](-69,0)--(-54,0)node[midway,above]{\(x\)};
   \foreach \u/\v in {-1/1,1/1,1/-1,-1/-1}
     \draw[cord] (36*\u,20*\v)--(16*\u,11*\v);
   \ifnum\x=0
    \draw[cord](-16,11)--(16,-11);
    \draw[white,line width=3pt](-16,-11)--(16,11);
    \draw[cord](-16,-11)--(16,11);
    \foreach \u/\v in {-1/1,1/1,1/-1,-1/-1}
       \node[pin] at(16*\u,11*\v){};
   \else
    \draw[cord](-16,-11)rectangle(16,11);
    \foreach \u/\v in {-1/1,1/1,1/-1,-1/-1}
      \node[draw=ink,line width=.6pt,fill=white,minimum size=6pt] at(16*\u,11*\v){};
    \node at(0,0){\(Q_\alpha\)};
   \fi
  \end{scope}}
  \node at(86,0){\normalsize\(\displaystyle=\sum_\alpha 2^{j_\alpha}\)};
  \node[anchor=west]at(254,0){for every \(x\)};
\end{tikzpicture}
\end{center}
Here \(\alpha\) indexes terms, including repetitions. For \(r>0\)
every summand of \(U_r\) is divisible by \(2^r\).
Then \(U_0=X-\sum_{r>0}U_r\) is integral even though some
individual terms in it may be fractions.

\head{The crossing calculation}
Put \(N_0\) points on a circle. Assign the vertices to distinct points and
independently the open arguments to the first \(s\) points. Draw one
chord per bit equality across points, checking remaining conditions
locally. Each old edge compares both messages in reverse order. Open
ports compare with their prescribed pairs. A point's letter lists its
incident bits, at most \(32w\) for four ports and an open pair. For
fixed open arguments the point table sums signs of states giving each
letter. There is one unit state where no vertex sits. The table \(X\)
sums products of the point tables over letters agreeing along the
chords. The sum of absolute entries at point \(i\) is at most
\(2^{g_i}\), initially with \(g_i=w\) at vertices and zero elsewhere.

Take the width of a chord to be the number of bits with those endpoints. Start with exponent
zero. Stop early if its absolute value is at least \(m/3\). Otherwise
finish if no two chords of width at least \(k\) cross. For such a
crossing cut \(k\) bits from each chord. The two equalities on the four
resulting words give \(X_k\). Take one child per term \(2^jQ\) of the
fixed expansion, adding \(j\) to the exponent. Multiply the four point
tables by the factors in \eqref{eq:side-table} and sum out the cut bits. New
side chords supply the new indices. Letter lengths do not grow since
\(u+v\le k\). Absolute sums grow by at most \(2^k\), one contribution
for each choice of new bits and old entry. Increase the four bounds
\(g_i\) by \(k\). Each step is an identity for every boundary.

Weight each bit between \(i<j\) by \((j-i)(N_0-j+i)\). This counts pairs
of gaps on opposite arcs between its ends. Counting both ends gives at
most \(16N_0w\) bits, of total weight at most \(D_\square w\), since each weight is at most \(N_0^2/4\). For cyclic
endpoints \(i<j<l<r\), substitution in the weight formula shows that
replacing diagonals by \(ij,lr\) or \(ir,jl\) saves respectively
\(2(l-j)(N_0-r+i)\) or \(2(j-i)(r-l)\). There are \(u,v\) pairs of the
two new kinds. Deleting each unused pair also saves at least two. Depth
\(d\) therefore satisfies \(2kd\le D_\square w\), so \(d\le D_\square N_0^2\) and \(\sum
g_i\le Kw+4kd\le(K+2D_\square)w\le Cw/4\). Each extra term of
Lemma~\ref{lem:finite-lift} forces an early stop since \(m-4k-m/3>m/3\).
The original-list choices together use at most
\(d\ceil{k/D_\square+\lgz(2m)}\le w/2+O_{K,J}(\log w)\) bits.

\head{Realizing one term}
At an early stop chords may still cross. Their pair tests fit the square
above with at most \(L\) vertices. Use one top cell per point for its weights and any open pair.

On finishing normally the chords of at least \(k\) bits do not cross.
Append point \(N_0\), numbering from zero, and complete these chords to
a triangulation. Root the tree of triangles at side \(N_0,0\), adding
leaf \(i\) on side \(i,i+1\). Each diagonal splits the polygon in two.
This gives a tree with two children per triangle. Send each bit along
the unique path between its leaves. Below side \(ij\) lie the leaves
\([i,j)\). An outgoing bit either meets \(i\) or \(j\), or crosses the side.
In the latter case its chord has width less than \(k\). Thus each tree edge carries at most
\(64w+N_0^2k\le65w\) bits.

Contract subtrees without open arguments into their parents and nodes
with one child into that child. Surviving edges keep their cuts. The
\(s\) leaves and \(s-1\) forks give the disk in leaf order, using cyclic
order parent, left child, right child. Use the stub after the parent
port for the open argument at a leaf. For \(s=1\) one vertex holds
everything. At each vertex sum products of its assigned point tables
over letters consistent with incident strings, checking also internal
equalities and through bits. All strings are forced by the letters. Each
entry thus has modulus at most \(2^g\) for \(g\) the sum of assigned
bounds.

\head{Common digit choices across boundary assignments}
For each local table of entries bounded by \(2^g\), write
\(B=\sum_{j=0}^g 2^jD_j\), using digits of the absolute entries
times their signs. Expand the product using one position per table.
On a square two letters and an open pair take at most \(66w\) bits.
On a tree three strings and an open pair take at most \(197w\).
Thus we can use a state for each assignment, with repeated coordinates
on wires, zeros at unused stubs and sign given by \(D_j\).
Reject open pairs outside the original range.

On a tree, taking \(g=(K+2D_\square)w\) at all \(2s-1\le L\) vertices
adds at most \(m\) to an exponent of modulus below \(m/3\).
On a square only the top cells require digits. They add at most
\(\sum_i g_i\le Cw/4\le m/12\). Before that addition the modulus
is between \(m/3\) and \(m/3+m+4k\).
Since \(12k<m\), both cases give \(|e_i|\le2m\), and only a square
can have more than \(3s\) vertices, with \(|e_i|\ge m/4\).
Depth, ordinary choices, a possible last indicator and at most \(L\)
digit positions take \(w/2+4k+O_{K,J}(\log w)\le2w\) bits together.
\end{proof}

\sect{A partition determined by the records at its cuts}{sec:separator}
We want to replace many vertices with few open ports between
replacements. We will also use the partition in reverse, checking
one part at a time. Two ways to group the same graph could double
its contribution.

\begin{lemma}\label{lem:separator}
In a four-port graph of genus at most \(g\) with \(v\) vertices
distinctly named in \([0,M)\), fix an integer \(a\ge1\), \(Q=2a\) and
\(r=128(1+\floor{\lgz(4Q)})\). There is a partition into connected
parts \(P\) with \(c\) cut ports in total such that
\begin{equation}\label{eq:gap-partsize}
 |P|\le K(a)=(4Q+1)33^r\quad\text{for every }P,\qquad ac\le v+K(a)g .
\end{equation}
Each part can be checked from its vertices and matching reports
at the cuts. The checks force the partition and all labels.
Use at most \((M+2)^{1+4r}\) possible vertex labels.
At each port also record its mate's label and port number, if paired.
\end{lemma}
\begin{proof}
In any partition into connected parts, \(s\) selected parts have
at most \(12(s+g)\) ordered adjacent pairs. We use the looser bound \(13(s+g)\) below. Detach all cut edges,
then restore one per unordered adjacent pair among the selected
parts. Write \(A\) for the number of ends restored. On these ends
the old successor stays in a part. The new one changes part.
A two-cycle therefore reverses the same edge and uses two old
fixed points. Longer cycles number at most \(A/3\). Thus faces
increase by at most \(A/3\) and at most \(s\) components merge.
Subtracting the Euler formulas gives
\(A/2\le2s+A/3+2g\).

Start with singletons. In each of \(r\) rounds order the parts by
decreasing load \(l_i=v_i+Qd_i\), counting vertices and cut ports,
breaking ties by increasing name. Join the least-named earlier
centre \(j\) with \(32Q m_{ij}>l_i\), where \(m_{ij}\) counts
edges to \(j\). Otherwise become a centre. Merge simultaneously,
retaining centre names. All parts stay connected. The loads
joining \(j\) sum to at most \(32Qd_j\) by disjointness of their
edge sets to \(j\). Loads therefore grow by at most a factor
33, giving the bound \(K=K(a)\).

Let \(x,y\) be \(Q\) times the cut port counts before and after.
For two centres the later failed the test, so
\(32Qm_{ij}\le\min(l_i,l_j)\).
If \(z\) is the portion of \(x\) between centres and \(s_t\)
counts loads at least \(t\), count each pair at every threshold
up to its smaller load. This gives
\[
 32z\le\sum_{i\ne j:\,m_{ij}>0}\min(l_i,l_j)
 \le13\sum_{t=1}^K(s_t+g)=13(v+x+Kg).
\]
Every other cut edge touches a joiner \(i\) with
\(d_i<32m_{i,j(i)}\). Its chosen edges become internal.
Charging both ends of every such edge to a joiner gives \(x\le z+64(x-y)\), hence
\(128y\le127x+v+Kg\).
The positive excess over \(v+Kg\) at least halves in 128 rounds
since \((127/128)^{128}<1/2\).
Initially \(x\le4Qv\). After \(r\) rounds the excess is at
most \(v\), so \(2ac\le 2v+Kg\).

List a final part in name order with reciprocal internal links.
At every vertex record the current name and the two load counts
per round, the final name, and matching reports of these data
at the mates, including port numbers. Require one final name
and different final names across cuts. At every stage a part
named \(j\) must include vertex \(j\) then bearing that name.
This check is internal to each list, so no current part can straddle lists. Check initial names, count
vertices and edges, and read neighbouring loads and next names.
These show which earlier neighbours remain centres. Only actual
neighbours can qualify. Check every decision against this rule.
Induction in processing order forces all decisions.
The initial name takes one field in \([0,M)\). Per round the new
name, size and cut count use at most \(M^2(4M+1)\le(M+2)^4\)
possibilities.
\end{proof}

\sect{Reducing a family of rows}{sec:compress}
A row displays \(l\ge1\) bits of circuit input or, later, reports
of cuts between parts. We must fix the reduction before knowing
which rows and bits will be requested.

Give each record a distinct number within its list. A record has
a sign \(0,\pm1\), one integer entry per column, possibly a terminal
index with its bit, and an ordered pair at each port, called a socket. A multiset balances if every socket occurs as
often as its reverse. Pair opposite sockets and leave symmetric
ones as stubs.

Require of a list of records that in any nonempty balanced
multiset with at most one root (terminal zero), oriented sockets
are distinct and the resulting graph is a disk. Terminals
\(0,\ldots,l-1\) occur once each with port zero a stub and
port one joined to port three of the next terminal if present.
In particular the matching is forced, and the face through
the terminal stubs visits them in order. Indeed from port zero it advances
to port one, crosses to port three of the next terminal and advances
to its port zero. The last must return to the first since the induced
successor on these stubs is a permutation.

A balanced multiset with one root represents its displayed row.
Choose one representation per indexed row, allowing repeated use of a list.
Apply the column limits to the totals over the entire family.
Only then sum the products of signs times \(2^{-d}\), with \(d\) the last total.

Fix an integer \(a\ge2\), \(K=K(12a)\), \(L,C\) as in Lemma~\ref{lem:patch}, and
\begin{equation}\label{eq:shrinkparams}
 N_0=4K,\qquad L=(N_0+1)^2,\qquad C=4096(N_0+1)^3,\qquad J=64aLC .
\end{equation}
Suppose all positive multiples of \(b\ge1\) pass \eqref{eq:side-layer}
for these \(D_\square,R_\square\).

\begin{lemma}\label{lem:compression}
Write \(h=2^T\) for integers \(T\) tending to infinity. Start with lists from squares of pair
tests as in Section~\ref{sec:patch}, with \(O(T)\) columns and a common initial width \(w_0\).
Bound square sizes and \(w_0\ge h\) by fixed powers of \(h\).
Let \(Z_0\) bound the absolute entries, with \(T\lgz(2+Z_0)=o(w_0)\). A list has at most \(2^{w_0}\) records.
Use \(w_i=4096^iw_0,\ V_i=a^{T-i}V_T\), with \(V_T\ge h\).
Suppose the last limit is at most \(2Cw_0V_0\). For families with
\begin{equation}\label{eq:compressed}
 \text{initial vertices}\le V_0,\qquad
 4aK\cdot\text{displayed bits}\le V_T ,
\end{equation}
one can replace the lists before choosing the family and its bits,
with error in the family sum at most \(2^{-2V_T}\) modulo two for large \(T\).
The new lists have at most \(2^{w_T}\) records each.
The terminal paths and old tests remain. Add \(3T\) columns, three per round.
Terms meeting the column limits use at most \(V_T\) records altogether,
with last total at most \(2Cw_TV_T\).
\end{lemma}
\begin{proof}
Start each square with its terminals contiguous along the top. Include
position and port names at both ends in each socket alongside
its messages. Erasing messages, balance forces equal multiplicity
at adjacent positions, hence one everywhere by the root.

At step \(i<T\) put \(w=w_i,\ W=2w,\ V=V_i\).
Number the socket members afresh in each list, using the same
numbering for both coordinates. At most
\(8\cdot2^w\) occur, fitting \(W\) bits each.
Separate the fixed data of a row from the variables summed in its
table. The \emph{profile} at a vertex consists of its terminal data
and integer entries.
\[
 \begin{array}{@{}l@{\quad}l@{}}
 \text{Structure} &\text{rooted disk with numbered ports and vertex profiles}\\
 \text{Filling} &\text{one compatible numbered record per vertex}.
 \end{array}
\]
The wiring is counted once. A path of port numbers from the root
specifies its last vertex, so relabelling gives no multiplicity.
At each vertex use exactly the records with its profile as numerical
states. Unique matching identifies the fillings with the old terms
of this structure. Allow all profiles in range, even when no record
realizes one. A zero table can expand into cancelling nonzero terms.

\head{Recognizing a disk}
Use disks of at most \(M\) vertices, initially the square size.
On an edge the label and port reported by either end must agree
with the data at the other, in reverse order.
Each nonempty part gives at most \(L\) vertices in a step, so
\(M\) increases by at most this factor. This separate bound
applies even before the tests on the whole family. Require the prescribed links and index range at every terminal,
with port zero a stub. With at most one root, nonnegative integer distances below
\(M\), zero precisely at a root, must differ by at most one on
edges. Each nonroot chooses its first port descending by one.
Thus the root exists, all distances are exact and these choices
give a tree. A terminal's predecessor and successor, when prescribed, must have the
previous and the next indices on ports three and one, respectively.
The terminal chain thus starts at the unique root, forcing each index once.

Walk round the tree from the root stub, treating other edges as
stubs. This visits every port once. Require consecutive times from
zero until the return, all below \(4M\). The two parent choices at
an edge determine each step locally. Number the vertices from zero
in the order of visits to their port zero, incrementing a second
counter at each such visit after the first.

The tree walk has one non-increasing step, the return to zero.
Each restored edge \(i<j\) exchanges the two successors. Writing
\(s\) for the cyclic successor of the walk, we have
\[
\begin{array}{@{}lcc@{\qquad}l@{}}
 &\text{at } i &\text{at }j &\text{non-increasing steps}\\
\text{before}& i\mapsto i+1 & j\mapsto s(j)& j\text{ only if last}\\
\text{after}& i\mapsto s(j)& j\mapsto i+1 & j\text{ always, }i\text{ if }j\text{ last}.
\end{array}
\]
The pairs of ports are disjoint, so this gives \(1+e-(v-1)\)
non-increasing steps. Every face needs one. Require a constant label
around each face equal to the destination time at any such step.
Distinct destinations force exactly one per face. This gives the
Euler condition for a disk and fixes every label.

\head{Replacing and recovering a part}
Apply Lemma~\ref{lem:separator} at \(12a\).
A vertex label gives its profile, disk and partition labels.
List one nonempty connected part of at most \(K\) vertices in name
order, giving the full label and port number at each mate.
Check reciprocal links inside the part and all local rules using
the reports at cuts. Keep every part meeting a terminal.
Require a cut otherwise, since a path to the root leaves the part.
Order its cut ports by walking round a fixed spanning tree of
the part. Fix the tree and starting port from the description.
Apply Lemma~\ref{lem:patch} to its entire table,
including all internal edges, at width \(W\) with
\[
 k=b\floor{W/((4K)^2b)},\quad c=CW,\quad m=JW .
\]
For large \(T\) this gives \eqref{eq:gap-blocks}.
Only the fixed fields enter a description. The old numerical
indices are summed inside the table. Fix one expansion per
description for all cut values.

\head{Records and reconstruction}
A new record specifies the part description, alternative index,
position and numerical state. Name an internal port by the first
three fields and the port number. At cuts keep the old vertex labels
and port numbers in boundary order. Distinguish internal and cut
names. Each socket carries both names, local first, and its two
messages. At a closed stub repeat its name and use equal messages.
Retained parts keep their states and terminals. Replacements
have no terminals.

For one row first check only the wiring, retaining the first three
fields. Allow wirings without numerical fillings. Balance forces equal
multiplicities at adjacent positions in a connected alternative.
Restore that many copies of the part and match cut names provisionally.
A nonempty balanced multiset with at most one root restores a nonempty
graph with at most one root. The disk checks force one root, distinct
old names and unique matching. The partition checks force the parts.
Two copies would repeat the centre. Conversely the parts and chosen
indices determine all port names and links. Thus before the new tests,
\[
 \{\text{legal wirings with the three fields}\}
 \longleftrightarrow
 \{\text{old structure and one index per part}\}.
\]
Retained parts have one choice. Equal alternatives count separately
by index. Each compatible new filling occurs once. The equality
in \eqref{eq:patch} concerns weighted sums over all alternatives and fillings.

Both ends of every terminal link survive. For topology alone,
delete the non-tree internal edges of the replaced parts. This
keeps connectivity and genus zero. Each disk has its tree's cut
order, hence the same successor \(\tau\). Rejoining by \(\pi\)
preserves genus zero by Section~\ref{sec:patch}.

\head{Three tests on the entire family}
Let \(d_P\) be the old last total of part \(P\) and \(e_P\)
its chosen exponent, zero for a retained part. Write
\(r_P=(e_P)_+\), \(R=\sum_P r_P\) and \(d=\sum_P d_P\).
At one fixed position of each part carry its old column totals
and the three entries below. Use zeros elsewhere.
\begin{equation}\label{eq:coupledclip}
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
 \text{entry at }P & \text{test over all rows} & \text{discard on failure}\\ \hline
  |P|           & \sum_P |P|\le V       &\text{entire expansion}\\
  r_P-d_P       & R-d\le0              &\text{group with fixed }(r_P)_P\\
  d_P-e_P       & d'=d-\sum_Pe_P\le cV/a &\text{individual filling}.
\end{array}
\end{equation}
The new denominator exponent satisfies \(d'\ge d-R\ge0\) on retained terms.
Fix structures passing the old tests, so \(d\le cV\). If the first
test fails, the induction bound excludes every old filling.
The entire expansion therefore sums to zero.

Sum over one \(1000W\)-bit number per cut end before and after
replacement. Each port reads both numbers, local first, so every
matching pair of messages occurs once.
The tables vanish outside the old range. At fixed cut messages
\(x_P\) the fillings of the parts are independent. Use the
expansion of Lemma~\ref{lem:patch} on each part. For a retained part use
its original table alone with exponent zero. This gives
\[
 2^{-d}\prod_P X_P(x_P)
 =\sum_{(r_P)_P}2^{-d}\prod_P
 \underbrace{\left(\sum_{i:\,(e_{Pi})_+=r_P}
    2^{e_{Pi}} V_{Pi}(x_P)\right)}_{U_{P,r_P}(x_P)\,\in\,2^{r_P}\Z}.
\]
Here \(i\) indexes the alternatives of \(P\). Even the group
\(r_P=0\) is integral by subtraction from \(X_P\).
If \(R>d\), the whole product with its coefficient is even.
This drops all groups for \(d<0\). Dropping individual products
here would be invalid. For instance \(2(1/2+1/2)\) is even although
each product is odd.

Only now expand each surviving group down to the individual
vertex states. Each filling has weight \(0\) or \(\pm2^{-d'}\).
For \(d'>cV/a\) this is below \(2^{-cV/a}\) in absolute value.

\head{Record length and total error}
If \(Z\) bounds old entries, \(KZ+2m+K\) bounds new ones.
Thus \((K+2)^i(Z_0+K+4Jw_T)\) suffices at step \(i\).
A description of at most \(K\) vertices uses
\(O_a(T^2+T\lgz(2+Z_0))=o(w)\) bits, since \(M\) grows by a fixed factor
and there are \(O(T)\) columns.
The alternative and state need at most \(2W+1000W\)
further bits and the position \(O_a(1)\), within the new \(4096w\) bits.
For a fixed family encode
the old structures in row order by vertex labels, profiles and
four mate reports per vertex. These specify the edges.
Even allowing row delimiters and padding, \(2V\) fields of
\(w\) bits suffice. At most \(4V\) cut ends take \(1000W\) bits
each, and each of at most \(V\) parts uses \(2W\) bits for the
alternative and at most \(1000LW\) for all its states.
The total error is at most
\[
 2^{2wV+(4000+2+1000L)WV-cV/a}\le2^{-2V},
\]
as \(C/a\ge8000L\) by \eqref{eq:shrinkparams} and \(K\ge a\).

\head{The new size bound}
Passing both exponent tests gives
\[
 \sum_P |e_P|=\sum_P(2r_P-e_P)=2R-d+d'\le d+d'\le 2cV .
\]
Let \(z\) count replaced parts with more than three new vertices per
cut port. Each has \(|e_P|\ge m/4\) by \eqref{eq:patch}, so \(mz/4\le2cV\). These disks contribute
at most \(Lz\le8LcV/m=V/(8a)\) vertices.
For \(s_*\) displayed bits the parts meeting terminals contribute
at most \(Ks_*\le V/(4a)\). All remaining disks together contribute
at most \(3V/(12a)\) by Lemma~\ref{lem:separator} at \(12a\), since each old disk has genus zero.
This proves the bound \(V/a\). The new last limit is
\(\floor{cV/a}\le 2Cw_{i+1}V_{i+1}\).
The errors sum to at most \(T2^{-2aV_T}\le2^{-2V_T}\).
\end{proof}

\sect{From cable words to reports of cuts}{sec:recut}
At addresses \(0\le p<N=2^\ell\) read one bit \(x_p\) each.
Join consecutive addresses cyclically and pairs differing in
one bit. Keep parallel cables distinct. Each cable carries
an \(n\)-bit word in reverse orders at the ends. Order the
incident words \(\mathbf c_p\) by predecessor, successor,
then bit flips from low to high. Use a common circuit \(f\)
to form
\begin{equation}\label{eq:host}
 F_f(x)=\sum_{\mathbf c}\prod_p f(p,x_p,\mathbf c_p).
\end{equation}
Here \(\mathbf c\) runs over cable assignments. Each output is a sign \(0,\pm1\) times \(2^{-d_p}\),
\(0\le d_p\le n\). Each bit of the sign modulo four and
of \(d_p\) can use \(n^6\) gates of at most four inputs.

The first reduction still displays \(N(\ell+2)n\) cable bits,
more than the \(Nn\) records we can afford. Join the cables and
cut the graph into parts. The second reduction displays only cuts
and input readings.

\head{The two families of lists}
Write \(h=2^T\), so the width factor in Lemma~\ref{lem:compression}
is \(4096^T=h^{12}\).
Choose fixed positive integer powers \(w_c,w_p,\ell\) of \(h\)
with \(h^{12}w_c=o(w_p)\), \(h^{12}w_p=o(\ell)\).
Use \(\beta=\ell^{100}\) bits per report. Choose further
powers of \(h\) with \(\beta^{400}\le q,\ q^{1600}\le K'\),
\((K')^{20}\le n\), with the exponent of \(q\) divisible
by 100. Choose a fixed power of two \(a\) so \(a^T\ge hn^{20}\).
These choices fix \(D_\square,R_\square\) before \(b\).
We may now take \(T\) large depending on \(b\).
In the two applications of Lemma~\ref{lem:compression}, count
displayed bits and retained records over the entire family.
\[
\begin{array}{@{}l@{\quad}l@{\quad}c@{\quad}c@{\quad}l@{}}
 \text{row} &\text{display}&\text{displayed bits}& w_0&\text{record limit }V_T\\ \hline
 \text{address }p & (x_p,p,\mathbf c_p) & N(1+\ell+(\ell+2)n)&w_c&S=Nn\beta^{100}\\
 \text{part} & \text{reports}&\le P_*=Nn/q&w_p&P=Nn/\sqrt q
\end{array}
\]
Start with one column of limit \(Nn\) for the exponents.
Keep all columns from the first run. Its last limit carries
over since \(a^TP>S\) and \(w_p>h^{12}w_c\).
All \(1+6T\) limits are fixed before \(f\) and below \(N^2\)
since \(N\ell^{O(1)}<N^2\). Start the entry bound at \(n\) and
allow a factor \(K+2\) each round, since \(K+2JW<n\)
throughout for large \(T\).

For each row use the square of pair tests in Section~\ref{sec:patch}. Start with its
displayed bits along the top. A private letter can contribute
signs and column entries there. A gate is a letter with
arguments and correct result, comparing each argument to its
source. Both squares below use fewer than \(n^{10}\) letters.
Thus they fit \eqref{eq:compressed} since there are \(N\)
first rows or at most \(P_*\) second rows, at most \(n^{20}\) vertices per row, and the
display bounds are \(o(V_T)\).

Use the same square at all addresses, displaying \(x_p\) at the root,
then \(p,\mathbf c_p\). Check \(f\) with \(O(n^6\log n)\) gates and
charge its result once at a letter checking all output bits.
Positions and letters use \(O(\log n)\) bits. Choose the lists
before setting any bits. The \(N(\ell+2)/2\) cables carry \(n\)
bits each. Summing over at most \(2^S\) assignments gives total
error at most \(2^{-S}\) modulo two.

Join corresponding terminal stubs for cable bits. This makes
one connected graph. Each of \(B_0=N(\ell+2)/2\) cables gives
\(n\) edges and at least \(n-1\) faces. For opposite orders
\(a_1,\ldots,a_n\) and \(b_n,\ldots,b_1\), cross the join
\(\pi\) and then take the boundary successor \(\tau\).
\[
\begin{tikzpicture}[baseline=-2pt,x=1pt,y=1pt,every node/.style={inner sep=1pt,font=\small},
 facearc/.style={draw=accent,line width=1pt,-{Stealth[length=4pt]},rounded corners=3pt},
 dir/.style={draw=graphite,line width=.55pt,-{Stealth[length=3pt]}}]
\fill[accent!9] (53,-15)rectangle(100,15);
\foreach \x/\i in {5/1,53/i,100/{i+1},148/n}{
 \draw[graphite,line width=.65pt](\x,-15)--(\x,15);
 \foreach \y in {15,-15}\fill(\x,\y)circle(1.65);
 \node[above] at(\x,17){\(a_{\i}\)};
 \node[below] at(\x,-17){\(b_{\i}\)};}
\foreach \x in {29,124}{
 \node[font=\footnotesize]at(\x,15){\(\cdots\)};
 \node[font=\footnotesize]at(\x,-15){\(\cdots\)};}
\draw[facearc] (53,-12)--(53,15)--(96,15);
\draw[facearc] (100,12)--(100,-15)--(57,-15);
\draw[dir](7,15)--(18,15);
\draw[dir](146,-15)--(135,-15);
\draw[dir](37,15)--(49,15);
\draw[dir](116,-15)--(104,-15);
\node[anchor=west,align=left] at(171,0){\(a_{i+1}\xrightarrow{\pi} b_{i+1}\xrightarrow{\tau} b_i\)\\[4pt]\(b_i\xrightarrow{\pi} a_i\xrightarrow{\tau} a_{i+1}\)};
\node[anchor=west] at (275,0){\(1\le i<n.\)};
\end{tikzpicture}
\]
At most \(N\) old faces
disappear, so
\(2\gamma\le2(1-N)+nB_0-(n-1)B_0+N\le B_0\).
Name vertices by address and record number.
Lemma~\ref{lem:separator} at \(q^2\) has
\(K(q^2)\le(8q^2+1)(16q^2)^{768}<K'\), giving
\begin{equation}\label{eq:crossport}
 c'\le(S+K'N\ell)/q^2\le Nn/q^{3/2}
\end{equation}
cut ports. Every part meets one since \(N>K'\).

\head{One row per part}
List a part in name order. At each vertex report its cuts
in port order, then \((p,x_p)\) at an original root.
A cut gives both named ports with merger labels, local first.
These fit \(\beta\) bits with type and padding, since each
label uses \(O(\ell\log\ell)\) bits. First reports are distinct
since each names a unique port or a unique root.
The total length satisfies
\begin{equation}\label{eq:net}
 (c'+N)\beta\le P_* .
\end{equation}
Request every set \(E\) of rows of \(1\le u\le5K'\) reports
with distinct first reports, balanced opposite cuts and at most
\(P_*\) bits in all. The readings must be exactly \((p,x_p)\)
once per address.

For each \(u\) make a square displaying the \(u\beta\) bits.
Fix this square before the reports.
Guess a nonempty connected part of at most \(K'\) vertices in
name order with unique blank padding. Check the partition and
reproduce the reports, taking \(x_p\) from terminal zero.
Fix every unused field. All gate outputs are forced.
Require a first-list record at each vertex. Check address bits
against the site. Ordinary edges join reverse sockets at one site.
Stubs require symmetric sockets. Use a cable precisely at port zero of a cable
terminal. Check the original symmetric sockets,
prescribed addresses, opposite offsets and equal bits.
At a cut include the far end in the report. Match a successor
to a predecessor at the next address, and flip \(i\) to flip \(i\)
at the flipped address, even for parallel cables. Charge local signs and
columns once per vertex, never for a reported neighbour.

Use one private letter for each occurrence of a record number,
including a far end.
It fits \(h^{12}w_c=o(w_p)\) bits. Tie its number to the name
bit by bit. Number socket entries afresh with at most \(h^{12}w_c+3\)
bits each. Pair tables check individual bits by lookup.
These tables are fixed during compression and use no gates of \(f\).
Even scanning quadruples per merger round with \(O(\beta^2)\)
gates per operation for loads, decisions and report positions
takes fewer than \(n^{10}\) letters. Only neighbours can qualify
as centres. Two private letters and positions per cell give
at most \(n^{20}2^{2h^{12}w_c+O(1)}<2^{w_p}\) records.

Fix \(x\). Subject to the inherited tests on totals over all rows,
\[
\begin{array}{@{}c@{}}
 \text{cable assignment }\mathbf c\\
 \text{and, at each address,}\\
 \text{a first-list structure and filling}
\end{array}
\ \ \begin{array}{c}
 \xrightarrow{\ \text{join cables, cut into parts}\ }\\[-1pt]
 \xleftarrow{\ \text{match cuts, undo cables}\ }
\end{array}\ \
\begin{array}{@{}c@{}}
 \text{report set }E\\
 \text{and one full description}\\
 \text{for each row of }E .
\end{array}
\]
A description includes the internal records of the part. A report row alone need not determine them.

In the reverse direction, match the cuts
provisionally. Undoing the cables leaves balanced sockets at every
address with one root by the readings. Distinct oriented sockets
force distinct records there, hence unique names, matching and
cable words. Each part contains its centre, so the partition checks
recover exactly the forward cuts. Signs and column totals are
unchanged since only local records contribute. Thus
\begin{equation}\label{eq:summaryprod}
 F_f(x)\simeq_{2^{-P}}\sum_E
 \sum_{\text{descriptions passing the columns}}2^{-d}\prod_v\omega_v
\end{equation}
with first-list signs \(\omega_v\), since \(P<S\).
Apply Lemma~\ref{lem:compression} to these squares. Write each \(E\)
in first-report order using reports and separators padded to
\(2P_*\) symbols. Even including sets with no old filling
there are at most \(2^{2P_*(\beta+2)}\le2^P\) choices.
The second error therefore totals at most \(2^{-P}\).

\sect{The permission bits and the diagonal input}{sec:diagonal}
Use multisets of at most \(NL_*\) slots, \(L_*=n/q^{1/10}\).
Each slot proposes a record in the format of list \(u\).
Only its code selects a permission bit.
\[
\underbrace{(\,u,\ \text{record number},\ \text{four sockets},\
   \text{sign},\ \text{terminal data},\ \text{entries}\,)}
   _{\text{record code }p\text{ in }\ell\text{ bits, requiring }x_p=1}
 \quad\Big|\quad
 \underbrace{w}_{\text{group key}}\quad \underbrace{y}_{\text{optional report}} .
\]
Terminal data give the index and bit if present. Every slot gives
the proposed first report \(w\). Only terminal \(j\beta\),
\(0\le j<5K'\), may also give report \(y\) number \(j\),
with \(y=w\) at \(j=0\).

Fix field widths before \(f\) and choose the actual numbering after reduction.
Each list has at most \(2^{h^{12}w_p}\) records and at most eight
times as many socket members. Number both injectively per list, using
one numbering for both socket coordinates. Allow \(o(\ell)\) bits in total. The numbers take \(o(\ell)\) each,
the indices \(O(T)\) and the \(O(T)\) polynomially bounded entries
\(O(T^2)\) together.
Use two's complement and zero padding to \(\ell\) bits. Every tuple
in range is eligible even if no reduction produces it.
An invalid code permits no record but still supplies its input bit.

Within each \((u,w)\) balance sockets and equate the multiset
of terminal pairs \((i,b)\) with that obtained by writing
\((j\beta+t,y_t)\) for \(0\le t<\beta\) for each supplied \(y\).
Count only supplied reports, never the copies of the key \(w\).
Allow at most one root per \(w\) across all \(u\).
Check the given reports for opposite cuts, exact readings
and total length as in Section~\ref{sec:recut}. Apply every
column limit and require \(0\le d\le Nn\). These are all the tests for arbitrary \(x\).
The input chosen below also enforces membership in the actual lists. With \(\omega_v\) the sign of the record
in slot \(v\) and \(d\) the last column total, set
\begin{equation}\label{eq:row}
 V(x)=\sum_{\text{passing multisets}}2^{-d}\prod_v\omega_v .
\end{equation}

\begin{proposition}\label{prop:smallprogram}
Under the passing assumption, for all sufficiently large \(T\)
each allowed \(f\) has an input \(x\) with \(F_f(x)\simeq_{1/4}V(x)\).
\end{proposition}
\begin{proof}
Set \(x_p=1\) precisely at the codes of the final lists.
Use this same \(x\) for the original readings.
Each occupied group balances genuine records with at most one root. By Section~\ref{sec:compress} every terminal occurs once, forcing
exactly one report at \(j\beta\) for each \(0\le j<u\), no others,
and then all their bits. Thus \(w\)
is the first report and the groups give a unique \(E\).
Conversely each retained term fixes the slots. They fit since
\(P\le NL_*\) and \(d\le2Ch^{12}w_pP<Nn\) by Lemma~\ref{lem:compression}.
In the final round the second test in \eqref{eq:coupledclip} gives
\(d_{\rm new}\ge d_{\rm old}-R\ge0\). The two errors sum to
at most \(2\cdot2^{-P}\le1/4\).
\end{proof}

\begin{lemma}\label{lem:host}
One allowed \(f\) gives, on every input,
\begin{equation}\label{eq:diag}
 F_f(x)=1+V(x).
\end{equation}
\end{lemma}
\begin{proof}
Print complete slots in lexicographic order of \((p,w,y)\),
using a distinct code for absence of \(y\), \(L_*\) places per address,
a presence bit and unique blank padding first. Check permission
at \(p\) regardless of the printing address. Share a branch bit
and a guess \(0\le i\le Nn\). The extra branch allows only blanks
and fixed auxiliary fields with \(i=0\), contributing one.

\head{Sums grouped by name}
On the ordinary branch check formats, order and the report rule
at \(j\beta\), including \(y=w\) at zero. Sum by test and key.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Key within the test & Amounts sent & Sum\\
\midrule
Item in a multiset equality & \(+1\) per left copy, \(-1\) per right copy & \(=0\)\\
First report \(w\) & \(+1\) per root & \(\le1\)\\
Code \(p\) & \(+1\) per use, \(-NL_*x_p\) at address \(p\) & \(\le0\)\\
Total report length & \(+\beta\) per report, \(-P_*/N\) per address & \(\le0\)\\
Column number & Each entry, minus the limit once at address zero & \(\le0\)\\
Two separate tests & \(\mp\) each last entry, \(\pm i\) once at address zero & \(\le0\)\\
\bottomrule
\end{tabular}
\end{center}
Include \((u,w)\) in keys within groups. For readings subtract one
at \((p,x_p)\) per address \(p\). The final two sums are \(i-d,d-i\).
Pad in fixed order with zeros under a separate name to
\(M=n/q^{1/20}\) amounts per address, since each slot gives
\(O(\beta+T)\) amounts and \(\beta^4\le q^{1/100}\).

Sort by name then amount, with the address in the high bits of
position \(pM+t,\ 0\le t<M\). Sort halves recursively in opposite
directions. To merge upwards compare equal offsets, smaller first,
then merge each half upwards. Above every threshold a suffix of the
increasing half and a prefix of the decreasing half form a cyclic interval. If it covers at most half,
comparison moves it into the second half, still cyclic. Otherwise
it moves the complement into the first. Induct on the halves,
reversing comparisons for descending order. Fix ties.

For increasing block lengths \(2^j\), compare at bits \(j-1,\ldots,0\),
with bit zero least significant. Put the minimum where the compared bit equals
bit \(j\), using a leading zero. Even blocks merge upwards,
odd blocks downwards. As \(M\) is a power of two, each of \(O(\ell^2)\) layers
changes one bit of \(t\) or of \(p\), giving local or bit-flip pairs. Scan sums in order, restarting at name changes
and testing each run at its end. Use the preceding block for order
and sums at positive addresses, starting afresh at zero.

\head{Uniqueness of the local histories}
Let \(H_p\) give the slots, common guesses, sorting stages and
sums at \(p\). On each cable \(p,p'\) require
\(H_p\mid0\cdots0\mid{\rm reverse}(H_{p'})\).
Check middle zeros, agreement of local copies, common fields
and all updates using neighbouring histories. On failure
return zero, otherwise the local product of signs with
\(d_p=\min(n,\max(0,i-pn))\). These lengths partition
\([0,i)\) at multiples of \(n\), giving total \(i\).

The sorted multiset fixes its printing even for repeated slots.
Then \(i=d\), and every sorting step, partial sum and cable bit are forced. Conversely every nonzero ordinary term gives a
passing multiset. Each entry has modulus below \(N\).
Even \(NM<N^2\) amounts of modulus at most \(N^2\), limits
included, fit signed sums of \(4\ell+2\) bits. Check additions
with an extra bit. All fields use \(O(\beta)\) bits, so
\(|H_p|=O((L_*+\ell^2M)q^{1/100})=o(n)\).
Checking all position pairs for \(O(\ell)\) neighbours at \(O(q)\)
gates per comparison or addition costs \(O(n^2\ell q)<n^6\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:side-obstruction}]
If every positive multiple of some \(b\ge1\) passes,
apply Proposition~\ref{prop:smallprogram} to the circuit of
Lemma~\ref{lem:host} for large \(T\). At its permission input
\(1+V(x)\simeq_{1/4} V(x)\), impossible.
\end{proof}

\proofgroup{sec:comparisons}{sec:height-proof}{The Euclidean metric and price bounds at the primes}
\clearpage
\section{Finite comparisons and prices}\label{sec:comparisons}
We use the four-site obstruction to construct a plane, then a single price for the sum in \eqref{eq:rsum}.
\subsection{Products and lists of images}\label{sec:more-sites}\label{sec:power}
On a finite nonempty set of sites use nonzero tensors over \(\Q\) or \(\F_2\).
Unused sites carry singleton indices. A finite list \(V\) offers tensors
\(V_i\) at charges \(w_i\ge0\), allowing repetitions even at different charges.
A word supplies the product of its letters at the sum of their
charges, the empty word giving the unit at zero.
A binary image applies one zero-one matrix per site, so that
each entry is a subset sum.

To supply \(X\), list images \(Y_1,\ldots,Y_k\) of words in the
format of \(X^n\). Over \(\F_2\) require their sum to equal \(X^n\).
Over \(\Q\) require the test of Section~\ref{sec:four-proof},
\begin{equation}\label{eq:comp-rule}
 \forall\theta\in\R\quad\exists b\in\R^k\qquad
 \left\|\theta X^n-\sum_j b_jY_j\right\|_{\R/\Z}\le2^{-cn}.
\end{equation}
The images precede \(\theta\) and one coefficient vector works on all
entries. Testing only \(\theta=1\) would accept the zero sum for any
integer target. At \(\theta=1/2\) an odd entry is already half a unit from
the nearest integer. Substitution can require any real multiplier.
Rational rescalings by nonzero factors change only the multipliers,
so we may use integer representatives.

A bound \(A\ge0\) means that for some fixed integer \(L>0\),
for all \(c,\rho>0\) and all sufficiently large \(n\), the test
can be met with \(k\le 2^{\rho n}\) images, each word of length
at most \(Ln\) and charge at most \(nA\).
Over \(\Q\) the equivalent integer parameters are \(d,e\ge1\),
list bound \(M=2^{n/e}\) and error \((M-1)2^{-dn}\).
Use \(c=d,\rho=1/e\) since \(M\ge2\) eventually. Conversely
take \(d\ge c+1,\ 1/e\le\min(1,\rho)\). For a sum of at most \(M\) terms replaced at
the same output, the error allowances add by
\((M-1)+M(M'-1)=MM'-1\) in units of \(2^{-dn}\).
Denote the infimum of bounds by \(\mathcal C_{V,w}(X)\), possibly infinite.
A price \(p\) is nonnegative, adds on products and satisfies
\(p(X)\le\mathcal C_{V,p}(X)\) for every list, charging each
letter its price. For \(p(1)=0\), the comparison condition is
equivalent to requiring, for every bound \(A,L\),
\begin{equation}\label{eq:reserve}
 p(X)\le A+L\max_{i\ge0}(p(V_i)-w_i),\qquad V_0=1,\quad w_0=0 .
\end{equation}
Indeed each letter rises by at most this maximum. Conversely take
\(w_i=p(V_i)\). Each inequality is closed in finitely many coordinates.
Grouping sites pulls prices back since the regrouped matrices
are binary, being tensor products of zero-one matrices. Multiplying all prices by a
positive constant preserves the rules. Impose them on each finite set
of sites and set \(p(0)=0\) by convention.

\subsection{Composing comparisons}\label{sec:substitution}
At each site expand an integer matrix in the binary digits of
its positive and negative parts. For instance the two negative
entries of \((2,-1)^{\otimes2}=(4,-2,-2,1)\) share the indicator of weight
\(-2\). An entry of an \(n\)-fold tensor power of a fixed matrix
is a product of \(n\) entries. Thus we need only \(O(n)\)
digits per site. The same holds for a product of two binary matrices with at
most exponentially many intermediate indices. Choosing one digit
per site gives polynomially many binary images, since the sites are fixed.
Thus \(X\le_*Y\) from Section~\ref{sec:pair-bounds} implies \(p(X)\le p(Y)\), clearing denominators
over \(\Q\) or lifting the local matrices over \(\F_2\).

Fix offers \(B,u\) from which one word supplies a common bit
by restriction, and put \(F=\mathcal C_{B,u}\).
Then \(F(1)=0\) and \(F(B_i)\le u_i\).
Enough common bits supply any array by numbering its entries.
Each site outputs the indicated basis vector, one site multiplying
by the entry. Hence \(F\) is finite.

\begin{lemma}[Replacing the supplies]\label{lem:substitution}
For every finite \(V\) and target \(X\), \(F(X)\le\mathcal C_{V,F}(X)\).
It suffices that all \(F(V_i)\) be finite.
\end{lemma}
\begin{proof}
Take bounds \(a_i,L_i\) from \(B\) for the \(r\) types \(V_i\).
Given an outer bound \(A,L\) at these charges, we keep \(A\)
with length factor \(L\max(\{1\}\cup\{L_i\})\).

For integer rates \(c,e\ge1\) take the outer list at \(c,3e\).
In each word group copies of the same offer and replace one group at a time using
the entire current coefficient as multiplier. Over \(\Q\) all other
factors are integral. Their entries before or after replacement and the
input size of the outer map are bounded by \(2^{Dn}\) for a fixed integer
\(D\) by the length bounds and formats. Later multipliers act only
on new images. Thus precision \(Cn\), \(C=c+(r+1)D\), suffices since
each multiplication or final summation costs at most \(Dn\) bits
while preserving integer errors. Error allowances combine by the identity after
\eqref{eq:comp-rule}. Over \(\F_2\) use exact sums.

Allow \(n/E\) bits per group with \(E=3e\,2^r\), enough for
\(r\) successive halvings of the inner budget.
For \(k\) copies of a letter with at most \(2^d\) entries,
put \(M=(d+1)E\). If \(Mk\le n\), the coordinate vectors
are binary images of the empty word using \(dk\le n/E\) bits.
Otherwise \(k>n/M\), so eventually rates \(CM+1,LE\) at length
\(k\le Ln\) give a precision exponent of at least \(Cn\) with \(k/(LE)\le n/E\) bits.
All groups together use at most \(n/(3e)\) bits, and the polynomial
expansion of the composite maps uses at most that many more.
The lists precede the multipliers. Each group uses at most
\(kL_i\) letters at total charge at most \(ka_i\).

Finally take \(a_i<F(V_i)+\delta\). An outer bound \(A,L\)
at the \(F\)-charges costs at most \(A+L\delta\) at the \(a_i\).
Let \(\delta\downarrow0\).
\end{proof}

\subsection{Choosing a price from finite tests}\label{sec:fees}
On the finite set of sites with finite offers \(B,u\) of
Lemma~\ref{lem:substitution}, \(F(Y)=\mathcal C_{B,u}(Y)\) is finite.
We first attain the cost of one tensor, then apply the result to a product.

\begin{lemma}\label{lem:fees}
For any given nonzero \(X\) there is a price \(p\) with
\begin{equation}\label{eq:energy}
          p(X)=F(X),\qquad p(Y)\le F(Y)\quad(Y\ne0).
\end{equation}
In particular \(p(B_i)\le u_i\).
\end{lemma}

\phantomsection\label{sec:rows}
\begin{lemma}\label{lem:diagonal}
Any nonempty family of vectors \(0\le u_i\le b_i\), \(i\ge1\),
defined by closed conditions on finitely many coordinates at a
time, has a minimal member in the coordinatewise order.
\end{lemma}
\begin{proof}
Minimize the coordinates in order, keeping the preceding minima fixed.
Each minimum is attained. From a sequence approaching the infimum,
take successive subsequences convergent in each coordinate and use
the diagonal limit. Closedness preserves all conditions, including
the preceding minima. The vector of successive minima satisfies each
condition since it involves only finitely many coordinates.
A smaller vector would first differ at a coordinate already minimized.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fees}]
By Lemma~\ref{lem:substitution}, \(F\) obeys \eqref{eq:reserve}.
The empty word, projection to one nonzero entry of \(U\) and
the word \(T^nU^n\) at \(F\)-charges give \(F(1)=0\) and \(F(T)\le F(TU)\le F(T)+F(U)\).

Also \(F(T^k)=kF(T)\). For the reverse bound take a bound
\(a,L\) for \(T^k\), \(k\ge1\). Write \(n=kq+t\), \(0\le t<k\).
For integer parameters \(d,e\) use the list for \((T^k)^q\) at
\(2dk,2e\), so eventually \(2dkq\ge dn\).
Append the basis vector at each coordinate \(y\) of \(T^t\)
to each image. These are local maps needing no extra letters.
Within slice \(y\) use phase \(\theta (T^t)_y\) over \(\Q\)
or retain the slice exactly when \((T^t)_y=1\) over \(\F_2\).
Each entry uses just one slice. The list uses at most
\(q/(2e)+O_{T,k}(1)\le n/e\) bits eventually. Each word has
length at most \(qL\le nL\) and charge at most \(qa\le na/k\).
Thus \(a/k\) is a bound for \(T\). Take infima.

\head{Adjoining a factor}
To force additivity we shall attach many copies of one tensor
to each letter. Keep every inequality of the form
\[
 F(W^L Y)\le\max_i\{c_i+L F(WV_i)\}
                  \quad\text{for every nonzero }W
\]
that holds for \(F\), with \(L\ge1\) integral, a finite nonempty
list and real constants \(c_i\).
In particular a bound \(A,L\) for \(Y\) from \(V,w\) gives
this inequality with \(V_0=1,\ w_0=0\) included and \(c_i=A-Lw_i\).
Indeed pad each word to \(Ln\) with units and attach \(W\) to
every letter at unchanged charge. Over \(\Q\) take \(W\) integral
by rescaling. Multiplying by \(W^{Ln}\) preserves integer errors,
and raising the precision rate by \(\ceil{L\lgz\|W\|_1}\)
covers the amplification. Apply \eqref{eq:reserve} to the new bound.
The padded choice contributes \(F(W)\ge0\) to the maximum of
the price increases.

Choose a minimal \(0\le f\le F\) keeping all these inequalities,
the unit, monotonicity, subadditivity and power rules above,
and equality with \(F\) on powers of \(X\).
Lemma~\ref{lem:diagonal} applies since \(F\) qualifies, numbering
indices leaves countably many tensors and each fixed \(W\)
gives a closed condition on finitely many coordinates.
Local relabellings preserve \(f\) by the retained inequalities in both
directions with \(L=1,\ c_1=0\).

For \(U\ne0\) the values \(g_j(T)=f(TU^j)-jf(U)\) decrease from
\(f(T)\) by subadditivity and stay nonnegative by monotonicity
and the power rule. Their limit \(g\) keeps the unit and
monotonicity. It keeps the other two rules since
\(g_{2j}(AB)\le g_j(A)+g_j(B)\) and
\(g_{kj}(T^k)=k g_j(T)\) for \(k\ge1\).
Use the retained inequality for \(f\) at \(WU^j\) and subtract
\(Ljf(U)\). This gives
\[
 g_{Lj}(W^L Y)\le\max_i\{c_i+L g_j(WV_i)\}.
\]
Pass to the limit in the finite maximum. Thus \(g\le f\)
keeps all the inequalities. Shifting \(j\) by one gives
\(g(TU)=g(T)+f(U)\).

For \(U=X\) the power rule gives \(g(X^k)=f(X^k)\).
Hence \(g=f\) by minimality and \(f(TX)=f(T)+f(X)\) for every \(T\).
For arbitrary \(U\) we now have \(f(X^kU^j)=kf(X)+jf(U)\),
so again \(g=f\). Thus \(f\) is additive. For any bound at
charges \(w_i=f(V_i)\), take \(W=1\) in the retained inequality
with \(c_i=A-Lw_i\). It gives \(f(Y)\le A\), as required.
\end{proof}

\begin{lemma}\label{lem:replacement}
On finitely many sites offer every nonzero tensor \(Y\) at
\(u(Y)\ge0\). Mark any of them. Suppose every bound from a
finite sublist for a product of marks is at least the sum of
their charges, counting repetitions. Then a price \(p\le u\)
attains every marked charge.
\end{lemma}
\begin{proof}
For finitely many requested upper bounds and marks, take those
offers and the common bit. Apply Lemma~\ref{lem:fees} to the
product of the requested marks, the unit if there are none.
Its cost is at least the sum by assumption. Each factor costs at
most its charge, so additivity forces equality on each mark.
Exhaust the tensors and marks by finite requests.
Each price coordinate is eventually between zero and its charge.
Take a diagonal limit as in Lemma~\ref{lem:diagonal}. Additivity
and \eqref{eq:reserve} persist, and every request holds in the limit.
\end{proof}
Conversely, such a price implies the hypothesis by additivity
and \eqref{eq:reserve}.

\subsection{A strict gap at four sites}\label{sec:four-certificate}
On a line the two largest sums of paired distances agree.
Work over \(\Q\) and take \(D,R\) from Theorem~\ref{th:side-obstruction}.
With \(E_{ij}\) a bit shared at \(i,j\), put
\[
 X=E_{02}E_{13},\qquad Y=E_{01}E_{23},\qquad Z=E_{03}E_{21}.
\]
Offer \(\Delta Y^D,\Delta Z^D\) at unit charge, with
\(\Delta\) a bit common to all four sites.
Both supply it by projection. Take a price \(p\) attaining
the cost of \(X\) by Lemma~\ref{lem:fees}.

If \(p(X)<1/D\), take a bound \(A<1/D\), \(c=R\) and
\(0<\rho<1/D-A\). Take \(s\) above the comparison threshold.
Theorem~\ref{th:side-obstruction} gives a failing multiple \(n\) of \(s\).
Each word has length \(k\le nA\). Fixing the common bits
splits its image into \(2^k\) images of \(Y^u Z^v\),
where \(u+v=Dk<n\). The \(Y\) bits give the horizontal indices in
\eqref{eq:side-table}, the \(Z\) bits the vertical ones. Their combined list of length at most
\(2^{(\rho+A)n}<2^{n/D}\) would pass \eqref{eq:side-layer}
for \(X^n=X_n\), a contradiction.

Thus \(D p(X)\ge1\ge p(\Delta)+D\max(p(Y),p(Z))\).
Two common bits supply \(X\), so \(p(\Delta)>0\).
Divide prices by \(p(\Delta)\). One common bit supplies
each wire. The distances \(d_{ij}=p(E_{ij})\) now satisfy
\begin{equation}\label{eq:pair-margin}
 d_{ij}\le1,\qquad
 d_{02}+d_{13}\ge\max(d_{01}+d_{23},d_{03}+d_{21})+1/D .
\end{equation}

\subsection{Extending prices to new sites}\label{sec:insertion}
Enlarge a finite nonempty set of sites \(S\) by finitely many sites.
Take finitely many maps \(f_j\) back to \(S\) fixing \(S\),
with weights \(t_j\ge0\) of sum one. Write \(f_jY\) for the regrouped tensor.

\begin{theorem}\label{th:insert}
Any old price \(p\) extends to a price \(q\) satisfying
\begin{equation}\label{eq:insert}
             q(Y)\le u(Y):=\sum_j t_j p(f_jY).
\end{equation}
\end{theorem}
\begin{proof}
Offer every nonzero tensor \(Y\) on the enlarged set at \(u(Y)\)
in Lemma~\ref{lem:replacement}. Mark all old tensors \(T\).
They have \(u(T)=p(T)\) since the maps fix the old sites.
For any product \(Z=\prod_i T_i\) of them and finite list \(V\)
we need
\begin{equation}\label{eq:project-fee}
            \mathcal C_{V,u}(Z)\ge p(Z)=\sum_i p(T_i).
\end{equation}
In a test of \(Z^n\) regroup each image by the map minimizing the price
of its whole source word. This leaves its entries unchanged,
since all new sites have singleton output. For a source word \(W\) the charge becomes
\(\min_j p(f_jW)\le\sum_j t_jp(f_jW)=u(W)\) by additivity.
All projected letters
form one fixed finite list, with the same length bound. The comparison rule for \(p\) therefore gives the lower
bound in Lemma~\ref{lem:replacement}.
\end{proof}

Bit wire prices form a pseudometric. A local bit is free, and two
successive wires supply a direct one by testing equality and
summing at the common site. To insert division points at fraction
\(t\) on all segments, use the maps taking each new point to its
two respective endpoints, weighted \(1-t,t\). The bounds on the
two parts add to the original length, hence must be equalities.

On countably many sites, for countably many divisions at arbitrary fractions,
we shall need just the old distances and the new divisions.
Exhaust the requests and the old sites by finite sets including
the requested endpoints and one fixed old site. On each finite
set insert the points successively. Each site's distance to the
fixed site is eventually bounded by the triangle inequality.
Thus a star of wires bounds each fixed tensor, by sending
its indices from the fixed site. Take a diagonal limit as in
Lemma~\ref{lem:diagonal}. Each required distance equality holds
eventually. Additivity and \eqref{eq:reserve} also pass to the limit.

\subsection{Adding tensors by a common index}
\phantomsection\label{par:cost-of-sum}\head{Ordering the copies}
For nonzero arrays \(A_1,\ldots,A_l\) of one format on \(S\),
group the words in \((\sum_i A_i)^n\) by their counts \(k_i\).
There are at most \((n+1)^l\) groups, each a binary image of
\(\prod_i(A_iD_S(l))^{k_i}\). At each site read the same word
of \(n\) common labels. Reject wrong counts, permute the
factors into the indicated order, matching repeated letters
from left to right, and erase the labels. Every input basis
vector goes to one basis vector or zero. Summing over the shared
words gives each ordering once. Unused sites outside \(S\) have
singleton indices.

For \(l=2\) the \(n+1\) images sum to the desired power.
Over \(\Q\) give them all the multiplier of the target power.
At prices \(p\) each source costs at most
\(n(\max_i p(A_i)+p(D_S(2)))\), so \(\lgz(n+1)/n\to0\)
gives \eqref{eq:binsum} when the sum is nonzero.

\section{Euclidean distances from the prices of shared bits}\label{sec:distances}
\subsection{Moving tensor indices along segments}\label{sec:cross}
To construct a plane from \eqref{eq:pair-margin} we move several indices together.
Use bit prices over either field on a fixed set containing all sites involved.
Section~\ref{sec:substitution} allows local maps.
Write \(xy=d(x,y)\) for the price of a bit wire. If \(x=y\), copying
and projection cost zero.
A wire of size \(r\) costs \(xy\lgz r\). Indeed, projecting to and
from the neighbouring powers of two for \(r^N\) leaves a gap
of at most \(xy/N\) per copy. Sending an index of size \(r\) on
this wire, then considering the reverse move, gives
\begin{equation}\label{eq:move-index}
                  |P_x-P_y|\le xy\lgz r .
\end{equation}
Here \(P_x,P_y\) are the two prices with all other indices fixed.

\begin{lemma}\label{lem:equal-site}
If \(0\le t\le1\), \(xz=xz'=t\,xy\) and
\(zy=z'y=(1-t)xy\), then \(d(z,z')=0\).
\end{lemma}
\begin{proof}
We construct a \(q\)-letter wire between \(z,z'\),
\(q=2^m,\ m\ge2\), while returning auxiliary wires from
\(x\) to \(y\). Each wire at level \(k\) has an alphabet of
\(B_k=\binom qk\) subsets of size \(k\). Put \(B_{-1}=B_{q+1}=0\).
We will choose a sequence of levels from \(0\) to \(q\).

On subsets let \(L_i\) insert \(i\) and \(D_j\) delete \(j\),
giving zero if impossible and sign \((-1)^b\) for \(b\) smaller
letters present. Thus \(D_jL_i+L_iD_j=[i=j]I\)
\cite[(3.2)]{euclidean}.\footnote{These are exterior multiplication and contraction.
Over \(\F_2\) the signs coincide.} For \(i\ne j\) the two orders have opposite signs
when possible. For \(i=j\) exactly one works.
On wires at consecutive levels \(k,l\) in this list put
\[
 A=L_i\otimes D_j,\qquad E=\sum_f D_f\otimes L_f,\qquad T=L_iD_j.
\]
Expanding cancels the terms \(-L_iD_f\otimes L_fD_j\), giving
\(EA-AE=I\otimes T-T\otimes I\).
Sum over neighbours with identities on the other wires.
The differences telescope to \([i=j]\) times all the wires,
as \(T\) is zero on the empty set and \([i=j]I\) on the full set.

Run the wires through \(z,z'\), applying \(L_i,D_j\) and retaining
\(i,j\) as output indices. With columns at \(x\) and rows at \(y\),
apply \(E\) at \(y\) for \(EA\). Only the final segments, both of length
\((1-t)xy\), change levels, to \(k+1,l-1\). For \(-AE\) apply
\(-E^{\mathsf T}\) at \(x\). Now the initial segments of length \(txy\)
use \(k-1,l+1\). A term with an empty alphabet vanishes.

For \(s_r=4^r/q\), \(0\le r\le m\), choose \(k_r\) at a maximum of
\(B_k s_r^k\). Only comparison with the two neighbours is needed.
Since \(B_1=B_{q-1}=q\), take \(k_0=0\) at \(s_0=1/q\) and \(k_m=q\)
at \(s_m=q\). For \(q=8\) one choice is \(0,2,5,8\).
For \(k=k_r,\ l=k_{r+1}\) the ratios of alphabet products satisfy
\[
 \frac{B_{k+1}B_{l-1}}{B_k B_l}\le\frac{s_{r+1}}{s_r}=4,
 \qquad
 \frac{B_{k-1}B_{l+1}}{B_k B_l}\le\frac{s_r}{s_{r+1}}=\tfrac14 .
\]
Add at most \(2m\) terms by \eqref{eq:binsum} with fixed common
bit cost \(C\). A star from the nearer endpoint to the other
three sites gives \(C\le(1+2\min(t,1-t))xy\).
Deduct the original wires to obtain
\(m\,d(z,z')\le 2xy+C\ceil{\lgz(2m)}\). Let \(m\to\infty\).
\end{proof}

\begin{lemma}\label{lem:motion}
Move any indices of a nonzero tensor along segments at a common
fraction \(t\). Its price is at most the mean of the two endpoint
prices with weights \(1-t,t\).
\end{lemma}
\begin{proof}
Restrict the price to the finite sites in this move.
Insert fresh division sites for all moves at once.
The two maps in Theorem~\ref{th:insert} send every such site to
its first endpoint or every such site to its second endpoint.
This gives the stated bound. By Lemma~\ref{lem:equal-site} and
\eqref{eq:move-index} we may use the prescribed sites instead.
\end{proof}
For both indices of a bit this gives, writing \([x,y]_t\)
for a division site,
\begin{equation}\label{eq:joint}
 d([x,y]_t,[u,v]_t)\le(1-t)xu+t\,yv .
\end{equation}
For \(0\le s\le t\), \(t>0\), a site at fraction \(s/t\)
from \(x\) to \([x,y]_t\) divides \(xy\) at fraction \(s\)
by the triangle inequality. Hence the two division sites are
distance \((t-s)xy\) apart, also for \(t=0\).

\subsection{Excess length of two paths through a common point}\label{sec:three-rays}
We seek two rays from the same site whose points at distance
\(r\) stay between \(r\) and \((2-g)r\) apart after rescaling.
This will exclude collapse onto a line.

Take the four sites in \eqref{eq:pair-margin}. Set \(g=1/(2D)\), so
\(d_{ij}\le1\) and
\begin{equation}\label{eq:four-site}
 d_{02}+d_{13}\ge\max(d_{01}+d_{23},d_{03}+d_{21})+2g .
\end{equation}
Insert \(O\) on \(02\) at distance \((d_{02}+d_{01}-d_{21})/2\)
from \(0\), allowed by the triangle inequalities.
The paths to \(1\) via \(O\) from the two ends have equal excess
over their direct distances. If the excess is at least \(g\),
take \(Z=1\). Otherwise take \(Z=3\), since in either side pairing
the two excesses sum to at least \(2g\). For each \(E=0,2\) we have
\(EO+OZ-EZ\ge g\), so both arms have positive length.

\subsection{Two rays at a common scale}\label{sec:flat}
Write \(A_X(r)\) for the point at distance \(r\) along \(OX\),
\(0\le r\le OX,\ X=0,2,Z\). On each arm distances are absolute differences.
Here and in the quadrant start with rational coordinates,
using the countable family of divisions after Theorem~\ref{th:insert}.
Once distances are bounded by the sum of the absolute coordinate
changes, \eqref{eq:move-index} extends prices continuously to
real coordinates. Use the same approximation for each occurrence
of a site. Products and \eqref{eq:reserve} pass to all limits below.
For \(E=0,2\) put \(a=\min(EO,OZ)\), \(b=\max(EO,OZ)\le1\)
by \eqref{eq:joint} along \(02\). Shorten the longer arm to \(a\),
holding the other endpoint fixed. By \eqref{eq:joint},
\begin{equation}\label{eq:strip-slope}
 d(A_E(a),A_Z(a))\le (1-a/b)a+(a/b)(a+b-g)\le (2-g)a .
\end{equation}
Place each label \((X,r)\), \(r\ge0\), at \(A_X(tr)\)
for a common \(t>0\) small enough for the finite configuration.
Divide prices by \(t\) and let \(t\downarrow0\)
\cite[Section~4.3]{euclidean}. For \(0<t'<t\) all sites at \(t'\)
divide the moves from \(O\) to their sites at \(t\) in ratio \(t'/t\).
Thus the ratios of price to scale decrease by Lemma~\ref{lem:motion},
since all indices at \(O\) cost zero. This gives one price on
three unit-speed rays. Rays \(0,2\) stay \(2r\) apart at radius \(r\).
For \(0<s\le a\) the original ratios \(d(A_E(s),A_Z(s))/s\)
decrease to their infimum \(c_E\) as \(s\downarrow0\).
Putting \(s=tr\) for \(r>0\) gives limiting separation \(c_E r\).
By \eqref{eq:strip-slope}, \(c_E\le2-g\).
Since \(c_0+c_2\ge2\) by the triangle inequality,
choose \(E\) with \(1\le c_E\le2-g\).

\phantomsection\label{par:extend-plane}\head{An affine quadrant}
Restrict the limiting rays \(A_E,A_Z\) to rational radii and insert
\(H(u,v)=[A_E(r),A_Z(r)]_{v/r}\) for rational \(u,v\ge0\),
\(r=u+v>0\), and put \(H(0,0)=O\).
If \((u,v)\) divides two parameter pairs, insert the same
division between their images. By \eqref{eq:joint} on the rays
its distances to \(A_E(r),A_Z(r)\) are at most \(c_E v,c_E u\).
They sum to at least \(d(A_E(r),A_Z(r))=c_E r\), forcing equality in both.
Lemma~\ref{lem:equal-site} identifies the result with \(H(u,v)\)
up to distance zero.

\phantomsection\label{sec:motion}
Since \(H(u,v)\) is the midpoint of \(H(2u,0),H(0,2v)\),
\eqref{eq:joint} gives \(d(H(u,v),H(u',v'))\le|u-u'|+|v-v'|\).
Thus \eqref{eq:move-index} extends prices to real pairs, preserving divisions. For \(x=(u,v)\),
either coordinate vector \(e_i\) and \(0<t\le1\),
\(d(x,x+e_i)=t\,d(x,x+e_i/t)\).
Comparison with the step from zero gives
\(|d(x,x+e_i)-1|\le2t(u+v)\), hence length one.
On the chord from \(A_E(r)\) to \(A_Z(r)\), \(r=u+v+1\), the
fractions for \(x+e_1,x+e_2\) differ by \(1/r\), giving distance \(c_E\).

For a tensor's price \(p(Y)\) at sites \(Y\) and a shift \(w\)
in the quadrant, Lemma~\ref{lem:motion} gives
\[
 p(Y+w)\le (1-t)p(Y)+t p(Y+w/t)\le (1-t)p(Y)+\tfrac t2 p(2Y).
\]
Indeed \(Y+w/t\) lies halfway between \(2Y\) and coincidence at
\(2w/t\), of price zero. Letting \(t\downarrow0\) gives \(p(Y+w)\le p(Y)\). Thus translating any plane
configuration into the quadrant by \((s,s)\) gives decreasing prices as
\(s\to\infty\).
Divisions and \eqref{eq:reserve} persist in the limit.
On the plane apply the same bound to both \(w\) and \(-w\).
Prices are translation invariant, so \(d(x,y)=L(y-x)\) with
\begin{equation}\label{eq:strip-distances}
 L(e_1)=L(e_2)=1,\qquad L(e_1-e_2)=c_E .
\end{equation}
Use division for \(0\le t\le1\), then reciprocals, reversal and the triangle inequality to get
\begin{equation}\label{eq:price-limit}
 L(tw)=|t|L(w),\qquad L(w+v)\le L(w)+L(v).
\end{equation}
A null vector has coordinates of equal absolute value. A nonzero one
would identify \(e_2\) with \(\pm e_1\), forcing \(c_E=0\) or \(2\).
Multiply prices by \(\log2\). A wire on \(r\) letters at displacement
\(v\) now costs \(L(v)\log r\), as required in Section~\ref{sec:wire-sums} with this \(L\).

\phantomsection\label{par:translating-lists}
\head{Translating a list of powers}
Use Lemmas~\ref{lem:sector}--\ref{lem:refund} of Section~\ref{sec:wire-sums} with the norm
\(L\) of \eqref{eq:price-limit}, one matching row, scale \(t=1\) and no records.
Grouping needs only the bit sum rule and a star of wires.
We compute the cost of adding a translate of a list of powers.
Write \(F_B(U)\) for the supremum of the rates of a matching row
at \(B\) with finite destination list \(U\), over all lengths and totals.
Include \(B\) and take all other intercepts strictly below \(B(0)\).
Separate wires give a finite bound. For any fixed accuracy choose
a sector within that accuracy and repeat it in blocks, padding with
zero degrees. Projection to the block totals recovers the product.
Thus rates arbitrarily close to \(F_B(U)\) are available at every
sufficiently large length \(k\) with totals \(O(k)\).
Duplicate destinations do not change the supremum by
Lemmas~\ref{lem:sector} and~\ref{lem:taps}.

If \(x\) is supplied at \(B\) and on \(U\), adding its powers on \(V\)
costs at most \(F_B(U\cup V)-F_B(U)\) under the same intercept condition.
Send \(Y+x\) from \(B\) to the union and subtract \(x\) on \(U\).
Lemma~\ref{lem:refund} returns a row on \(U\) at a rate arbitrarily
close to \(F_B(U)\). Repeat any fixed output sector in blocks
so the grouping error tends to zero.

Take \(0\in U\) with the other intercepts negative. For a step \(a\)
of negative intercept put \(f(s)=F_0(U\cup(U+sa))\), \(s\ge0\).
To extend the list at \(s>0\) to \(U+(s+u)a\), \(u>0\), start
at \(sa\), which belongs to \(U+sa\). The powers on this middle
list are supplied. Translation preserves rates since the degrees balance,
so adding the last list costs at most \(f(u)-f(0)\). Set the middle
powers to degree zero to get
\[
                      f(s+u)-f(s)\le f(u)-f(0).
\]
Convexity gives the reverse inequality by interpolating \(s,u\)
between \(0\) and \(s+u\) and adding. Indeed each fixed sector
with both lists labelled has convex rate, hence so does the supremum.
Thus \(f(n)=f(0)+n(f(1)-f(0))\) for positive integers \(n\).

Keeping just the wire to \(na\) gives \(n\phi(a)\le f(n)\).
Conversely, send that wire and supply the list from each endpoint,
giving \(f(n)\le n\phi(a)+2F_0(U)\). Divide by \(n\) and let
\(n\to\infty\). We obtain
\begin{equation}\label{eq:wire-price}
                 F_0(U\cup(U+a))=F_0(U)+\phi(a).
\end{equation}
Start with \(\{0\}\) and adjoin one translate per step
\(A_i=(v_i,-a_i)\), \(a_i>0\). This gives all subset sums,
with supremum \(\sum_i\phi(A_i)\), even when some sums coincide.

\subsection{Squared lengths from the cost of powers}\label{sec:quadratic-form}
For \(u>0\), take the \(2N\) displacements
\((\pm x,-(2j-1)u)\), \(1\le j\le N\).
Write \(H_N(x,u)\) for the sum of their charges \eqref{eq:hinge}
at scale one. Put powers of one variable at all subset sums.
If \(i\) is the number of chosen \(+x\) labels minus the number of
chosen \(-x\) labels, the highest column is
\[
                      C_u(i,x)=(ix,-ui^2),\qquad |i|\le N .
\]
Indeed, drop opposite pairs and use the first \(|i|\)
of the required sign, since the first \(|i|\) odd numbers sum to
\(i^2\). Duplication and lowering recover the other columns.

Concatenate two displacement lists on one row at zero. Choosing a subset
in each gives all pairwise sums of their columns. Keep duplicates distinct.
By repeated use of \eqref{eq:wire-price}, the sum of all charges bounds each rate
on this row and is attainable to arbitrary accuracy. Now
\[
 C_u(i,x+y)+C_u(j,x-y)=C_{u/2}(i+j,x)+C_{u/2}(i-j,y).
\]
For \(|i|,|j|\le N\), both new indices lie between \(-2N\) and \(2N\).
Thus the row for \(x,y\) at the halved penalty supplies every
column of the row for \(x+y,x-y\). For a prescribed sector for \(x+y,x-y\),
assign each column to a supplier at the same site.
Take the sum of the assigned totals on each supplier and split
the lists locally. Adding the requested exponents in each copy
recovers the unique supplying list. This keeps the extraction total,
even at repeated sites, with a weakly higher score on the supplier.
For each fixed \(u\) approach the charge for \(x+y,x-y\) and use
the charge for \(x,y\) as a bound, giving
\begin{equation}\label{eq:table-parallelogram}
 H_N(x+y,u)+H_N(x-y,u)\le H_{2N}(x,u/2)+H_{2N}(y,u/2).
\end{equation}
For \(d=L(x)>0\), each sign at level \(j\) costs \(d f((2j-1)u/d)\)
with \(f=b_1\) from \eqref{eq:hinge}.
Integrating in the common penalty \(u\) gives a second factor of \(d\),
\begin{equation}\label{eq:wire-area}
 \int_0^\infty H_N(x,u)\dd u=2d^2 I S_N,\qquad
 I=\int_0^\infty f(t)\dd t,\qquad S_N=\sum_{j=1}^N\frac1{2j-1}.
\end{equation}
For \(d=0\) all charges vanish. We have \(0<I<\infty\)
since \(f(t)=\log(1+1/(e^t-1))\le\log(1+1/t)\)
and \(f(t)\le2e^{-t}\) for \(t\ge1\).
Integrate \eqref{eq:table-parallelogram}, use \eqref{eq:wire-area}
and divide by \(2IS_N\).
The argument \(u/2\) doubles each integral on the right.
Since \(S_N\) dominates half a harmonic sum and
\(S_{2N}-S_N\le1/2\), the ratio \(S_{2N}/S_N\) tends to one.
This proves \(\le\) in
\begin{equation}\label{eq:integer-variance}
            L(x+y)^2+L(x-y)^2=2L(x)^2+2L(y)^2.
\end{equation}
Substituting \(x+y,x-y\) for \(x,y\) and using \(L(2x)=2L(x)\) gives the reverse inequality.

\subsection{Euclidean placement of the sites}\label{sec:grid}
Put \(B(x,y)=(L(x+y)^2-L(x-y)^2)/4\). Subtracting
\eqref{eq:integer-variance} for \(x+y,z\) and \(x-y,z\) gives
\(B(x+z,y)+B(x-z,y)=2B(x,y)\). Thus \(B\) preserves midpoints
in its first argument. Continuity and iteration at dyadic fractions
make it affine, hence linear since \(B(0,y)=0\). Symmetry gives
bilinearity. As \(B(x,x)=L(x)^2\) and \(L\) has zero kernel,
choose a basis orthonormal for \(B\). In these coordinates a bit wire from \(x\) to \(y\) costs
\(|x-y|\log2\). Products and comparisons are preserved.

\section{Congruences and prices after reduction}\label{sec:height-proof}
\subsection{The cost of a shared letter}\label{sec:letter-proof}
\phantomsection\label{sec:price-sums}
We have Theorem~\ref{th:prefix}(i)--(iii) over \(\Q\). For any price \(Q\) satisfying
these rules over either field, put \(w(K)=Q(D_K(q))\). By convexity only
the vertices of the hull matter. Pairing \(r\) terms on \(S\) by \eqref{eq:binsum}
costs at most \(\ceil{\lgz r}Q(D_S(2))\) above the maximum price.

Assign integer weights to local indices. Keeping the entries of a
nonzero tensor \(T\) of least total weight \(e\) on its support
cannot increase price. Indeed in \(T^r\) weight \(re\) selects
exactly the power of that part. For each list of site totals
adding to \(re\), project locally onto those totals, then add
the results. Each site has \(O(r+1)\) possible totals, so there
are polynomially many lists. Divide the sum fee \(O(\log(r+1))\)
by \(r\) and pass to the limit. Negation selects a maximum.

\begin{proof}[Proof of \eqref{eq:finlabels}]
A one-letter alphabet costs zero. At a point or on a segment
use the wire price. Assume \(q>1\).
For a polygon with \(m\) sides send independent integers
\(0\le x_i<mN\) on successive edges \(i=0,\ldots,m-1\),
where \(N=q^r\). Each vertex sees two consecutive indices.
At the first vertex give weight \(-(x_{m-1}-x_0)^2\),
and at the others \((m-1)d_i^2\) with \(d_i=x_i-x_{i-1}\).
By expansion the total weight is
\[
 (m-1)\sum_{i=1}^{m-1}d_i^2-(x_{m-1}-x_0)^2
               =\sum_{1\le i<j<m}(d_i-d_j)^2.
\]
Its minimum zero selects \(x_i=a+ib\).
Every vertex recovers \(a,b\), the first by exact integer
division of \(x_{m-1}-x_0\) by \(m-1\).
Restrict there to \(0\le a,b<N\). Each pair occurs once since
\(a+(m-1)b<mN\). These are \(2r\) shared letters, so
\(2r\,w(K)\le2W(K)\log(mN)\). Let \(r\to\infty\).
This upper bound uses \(Q\) alone.

Cut \(K\) into \(K_1,K_2\) along a chord of length \(d\),
retaining both endpoints in both lists. Put independent letters
\(x,y\) modulo \(q\) on the two pieces, taking one endpoint as
origin. Use independent coordinates \((x-y,x)\). First read the wire
\(x-y\) at both endpoints. With temporary copies of \(x-y\) on
\(K_2\), read \(x\) throughout \(K\). Equation~\eqref{eq:read-order} gives
\[
 w(K_1)+w(K_2)\ge (d+b)\log q\quad
 \text{if } w(uK)\ge ub\log q\quad(0<u\le1).
\]

For a rectangle with sides \(h,l\) we have
\(w\ge(l+\beta h)\log q\) with \(\beta=0\) by keeping the edge of length \(l\).
If this holds for all rectangles, join two copies along an
edge of length \(h\). Taking \(b=2l+\beta h\) gives
\(2w\ge(h+2l+\beta h)\log q\).
Thus we can replace \(\beta\) by \((1+\beta)/2\), which gives
equality with the upper bound by iteration.
Now if every dilation of \(K\) has full price, take \(b=W(K)\).
Since \(W(K_1)+W(K_2)=W(K)+d\), both pieces have full price.
The same argument works for every dilation of this cut.
Enclose the desired polygon in a rectangle and cut along each edge line in turn.
\end{proof}

\subsection{A comparison with one cheaper representative}\label{sec:price-choice}
A geometric price on rational tensors respects \eqref{eq:reserve}
and charges \(|x-y|\log2\) for a bit wire. This gives translation
invariance (Section~\ref{sec:motion}) and the upper bound in \eqref{eq:finlabels}.
Write \(A[s]\) for dilation by \(s>0\) and \(H(B)=\log\|B\|_1\).
We seek a geometric price \(h\) with the following property.
For finite nonempty \(S\) put \(C_S=W(S)\log2\).
Let \(X=BG\ne0\), with \(B\) integral and \(G\) a product of wires,
possibly empty. Suppose \(X\equiv Y\bmod M\) entrywise over the
integers and \(M>1\). For \(\rho>0\) we require
\begin{equation}\label{eq:rheight}
 \big(Y=0\quad\text{or}\quad h(Y)+C_S+\rho\le h(X)\big)
 \quad\Longrightarrow\quad \log M\le (1+2C_S/\rho)H(B).
\end{equation}
For \(Y=0\) use a nonzero entry of \(X\). We will use \eqref{eq:rheight}
both to construct the binary price and to combine the prime bounds
in \eqref{eq:rsum}.

\begin{lemma}\label{lem:strict-prices}
Below any geometric price is a homogeneous geometric price \(h\)
satisfying \eqref{eq:rheight}. Homogeneity means that dilation
multiplies the price by the dilation factor.
\end{lemma}
\begin{proof}
Start with the given geometric price. List all pairs of a tensor
on rational sites and a tolerance \(2^{-j}\), \(j\ge1\).
At each step choose a geometric price no larger than the current
one and within the tolerance of the infimum for this tensor among
such prices (cf.~\cite[Lemma~A.5]{adelic}). The decreasing pointwise
limit \(h\) is geometric by \eqref{eq:reserve} and additivity.
Any geometric price \(q\le h\) was eligible at every step.
On rational sites \(h\le q+2^{-j}\) for every \(j\),
so \eqref{eq:move-index} gives \(h=q\) everywhere. Thus \(h\) is minimal.
For \(0<s\le1\), convexity from coincidence gives
\begin{equation}\label{eq:line-average}
                         h(A[s])/s\le h(A).
\end{equation}
The left side is geometric, hence equal by minimality. Inverting the dilation covers all \(s\).

If \eqref{eq:rheight} fails, take \(M>1\), \(X=BG=Y+Z\), \(M\mid Z\).
Neither term can vanish. Set \(s=\log M/(\rho+2C_S)\) and
\(u=s(h(X)-\rho)\) in the original units. Then \(s\rho>H(B)\).
Dilate by \(s\). Writing \(S\) for the dilated set, homogeneity and the sum rule give
\begin{equation}\label{eq:scalar-offer}
 h(X)>H(B)+u,\qquad h(Y)+C_S\le u,\qquad
 h(Z)+C_S\le h(X)+2C_S=u+\log M.
\end{equation}

Offer \(X\) at \(H(B)+u\), all bit wires at their exact prices,
and every nonzero integer \(V\) at \(H(V)+h(V)\),
on the countable additive group generated by the sites and \(\Q^2\).
On each finite \(I\supseteq S\) seek a price within \(\tau>0\) of \(h\)
on bit wires and at most \(\tau\) above each of finitely many offers.
Exhaust the sites and offers as \(\tau\downarrow0\). A star of wires bounds
each fixed tensor eventually. On a diagonal subsequence
(Lemma~\ref{lem:diagonal}), products and \eqref{eq:reserve} pass to the limit.
Extend the price \(q\) by continuity. Integer dilations stay in the group.
For integral \(V\) there and integers \(s\ge1\), convexity gives
\[
           q(V)\le q(V[s])/s\le h(V)+H(V)/s .
\]
Let \(s\) grow, clear denominators and use continuity to get \(q\le h\).
Equality contradicts the offer for \(X\).

\subsection{Joining wires and projecting onto one coordinate}\label{sec:height-prices}
Suppose the finite request fails. Add a bit wire at its geometric price
for each of the \(t=|I|^2\ge1\) ordered pairs. Put \(\zeta=\tau/(4t)\).
Offer \(BG\) at \(H(B)+u\). For bit wires take \(B=1,\ u=h(G)\),
for ordinary \(V\) take \(B=V,\ G=1,\ u=h(V)\). Only the exceptional
offer uses \eqref{eq:scalar-offer}.

An \(l\)-letter wire adds \(\log l\) to ordinary size.
Translate every input by \(v\) and multiply the two copies.
Join selected wires of displacement \(v\) to their translates
by matching the middle letter, \(\sum_j[i=j][j=k]=[i=k]\).
The alphabet now counts once. Conversely insert all midpoints
\(m_z\) of \(z,z+v\) in any price. An unjoined factor there costs
at most half the pair's price by \eqref{eq:insert}. A joined wire satisfies
\[
 2d_{\rm new}(m_x,m_{x+v})\le d_{\rm old}(x,x+2v)
\]
by pairing the common endpoint with itself in \eqref{eq:joint}.
Multiply by \(\lgz l\) and add over factors.

Choose \(K=2^r\) with \(H(G)\le K\zeta\) throughout.
For each wire of each \(G\) in turn, use \(v=w,2w,\ldots,2^{r-1}w\)
for its displacement \(w\), joining all its descendants.
Each input doubles at every step. Among the final \(b\) copies
each wire has \(b/K\) descendants since its own joins preserve
their count. Charge the resulting array \(A\) at
\begin{equation}\label{eq:target-fee}
 H(A)+b(u+\zeta)=b[H(B)+H(G)/K+u+\zeta]\le b[H(B)+u+2\zeta].
\end{equation}

\phantomsection\label{sec:two-grids}\head{Testing at fixed ends}
Use as alphabet all translates of \(I\) by subset sums of the steps.
Put \(\eta=\tau/[4t(3t+2)]\).
For each pair \(x_i,y_i\) in \(I\), of length \(l_i\), extend
both ends equally to fresh \(P_i,Q_i\) at distance \(D_i\).
For \(x_i=y_i\) use any direction.
For letters with \(z'-z=0\) or \(y_i-x_i\), require
\[
 |P_i-z|+|Q_i-z'|\le
 \sqrt{(D_i-|z'-z|)^2+|z+z'-x_i-y_i|^2}
                    \le D_i-|z'-z|+\eta/\log2 .
\]
Use the quadratic mean and sufficiently long extensions.
Let \(E\) be the extended bit wire product, \(D=h(E)=\sum_i D_i\log2\).

Each word of length \(N=1+t(k-1)\), \(k\ge2\), is now one site.
Keep the fixed ends as additional sites. Place \(A\) in any one slot at
\eqref{eq:target-fee}, filling each other slot with a letter common to all
sites of \(A\). Projecting onto the active slot restores \(A\).
Any other projection puts all its indices at a single site, of price zero.
All projections preserve the ends of \(E\).
Offer a bit wire (an arm) from any word to any fixed end at \(\log2\)
plus the sum of its projected bit prices and \(N\eta\).
The arms supply a common bit by a tree. Take a price attaining the resulting cost \(F(E)\) by Lemma~\ref{lem:fees}.
Averaging will force \(F(E)\) below \(N(D-2\eta)\) for large \(k\).
Projection will then contradict \(h(E)=D\).

Undo all doublings in reverse order in the first slot.
If a step enlarged \(R\) to \(R\cup(R+v)\), insert the midpoints
of \((z,w),(z+v,w)\) simultaneously for all \(z\in R\)
and all fillings \(w\) of the other slots.
Repeat in each successive slot, always keeping the ends fixed.
For an active input the charge bound divides by \(b\).
For a filler use the same shift at all sites, so either choice meets the bound.
Thus every placement \(\phi\) of \(I\) in one slot exceeds
the offered charges by at most \(2\zeta\).
Two arms to \(P_i,Q_i\) from words related by \(j\) replacements
\(x_i\to y_i\) together cost at most
\((2+ND_i-jl_i)\log2+3N\eta\), since matching equal shifts
in each slot preserves every coordinate difference.

Use a blank and blocks \(y_i^{j_i}x_i^{k-1-j_i}\) with independent uniform
\(j_i\) in \(\{0,\ldots,k-1\}\). Permute the slots
uniformly and place \(I\) in the blank. For bit prices \(p\), with other counts fixed, sum the permutation averages of
\(p(P_i,\phi y_i)-p(P_i,\phi x_i)\le p(\phi x_i,\phi y_i)\)
over \(j_i\). Swapping the blank with the next \(x_i\)
gives \(\phi y_i\) the law of \(\phi x_i\) at the next count.
The sum telescopes between words \(w_0,w_k\) differing by \(k\) replacements
under the same permutation. Add \(p(P_i,w_0)+p(w_k,Q_i)\) and use the triangle
inequality. Averaging gives
\[
 p(P_i,Q_i)\le k\,\mathbb E\,p(\phi x_i,\phi y_i)
                 +(2+ND_i-kl_i)\log2+3N\eta .
\]
The left sides sum to \(F(E)\). If \(F(E)\ge N(D-2\eta)\), some common placement has
\[
 \sum_i (l_i\log2-p(\phi x_i,\phi y_i))
 \le \frac{N(3t+2)\eta+2t\log2}{k}\le\tau/2
\]
for large \(k\), since \(N\le tk\).
Every summand is at least \(-2\zeta\) by the added wire offers,
so each is at most \(\tau/2+2t\zeta=\tau\).
This meets the request. Hence \(F(E)<N(D-2\eta)\) for all large \(k\).

\subsection{Rounding the multiplier of a binary image}\label{sec:depth}
Fix the projected supplies before choosing \(k\). Use the
finite list of constituent translates of ordinary inputs, bit wires and
\(YD_S(2),ZD_S(2)\) at their \(h\)-prices plus \(\zeta\).
Offer projected arms at their bit prices plus \(\eta\).
The alphabet and ends are fixed. Given integers \(d,e\ge1\),
choose \(k\) also satisfying \(N\eta>d\log2\).
For large \(n\) test \(E^n\) at \(d,3e\) and cost below
\(nN(D-2\eta)\) before midpoint insertion.
Each binary image \(W\) comes from a product \(U\) of joined
inputs and arms, so \(|W_i|\le\|U\|_1\).

Before joining expand each exception as \(Y+Z\). At each
constituent position group copies by the number of \(Z\)'s
using the shared bits of Section~\ref{par:cost-of-sum}.
Restoring the joins and applying the binary map gives
\(W=\sum_g W_g\). There are polynomially many groups at fixed
\(k\), by the linear length bound. In each let \(J\) count
all \(Z\)'s and \(P\) sum the charges over all slots.
In each projection absorb inactive factors into local integer matrices,
without drawing letters or paying \(\zeta\). For the exception
\begin{equation}\label{eq:tree-powers}
 h(YD_S(2))+\zeta\le u+\zeta,\qquad
 h(ZD_S(2))+\zeta\le u+\zeta+\log M.
\end{equation}
Each \(A\) thus contributes at most \(b(u+\zeta)\) to \(P-J\log M\).
An arm pays for its size as well as all projections.
By \eqref{eq:target-fee} and integrality,
\begin{equation}\label{eq:word-saving}
      M^J\mid W_g,\qquad H(U)+P-J\log M<nN(D-2\eta).
\end{equation}

\phantomsection\label{par:phase-rounding}\label{sec:retained-comparison}\head{The modulus for the rounded multiplier}
Put \(m=M^{\ceil{(H(U)+dn\log2)/\log M}}\).
Sum the \(W_g\) nonzero modulo \(m\), with their original entries,
to get \(W'\equiv W\bmod m\). These groups have
\(J\log M<H(U)+dn\log2\), so \(P<nN(D-\eta)\) by \eqref{eq:word-saving}.
For multiplier \(\theta_W\) take \(z\) nearest to \(m\theta_W\).
Since \((z/m)(W-W')\) is integral, we can use the bound on \(W\) itself to obtain
\[
 \|\theta_W W-(z/m)W'\|_{\R/\Z}\le\|U\|_1/(2m)\le2^{-dn}.
\]
Project each retained group to a cheapest slot at cost at most
\(P/N<n(D-\eta)\). Each projection preserves \(E^n\) by keeping the ends fixed.
The positive minimum charge \(\delta\) gives a length factor independent of
\(k\), with at most \(n(D-\eta)/\delta\) letters for all \(d,e\).
Absorb local vectors in the integer maps and use signed binary
digits. Dimensions and entries are at most exponential in \(n\)
at fixed \(k\), so the list grows by a polynomial factor.
The initial list, groups per image and binary terms per group
each have size at most \(R=2^{n/(3e)}\) eventually. All images
precede the multiplier. Section~\ref{sec:power} gives at most \(R^3=2^{n/e}\)
terms. The error, including \(R\) rounding allowances, is at most
\((2R-1)2^{-dn}\le(R^3-1)2^{-dn}\) eventually. This bound at rate
\(D-\eta\) contradicts \(h(E)=D\).
\end{proof}

\subsection{Prices after reduction}\label{sec:wires}
\begin{proof}[Proof of Theorem~\ref{th:prefix}]
Use natural units. Take \(\HH=h\) from Lemma~\ref{lem:strict-prices}.
If \(V\equiv G\bmod p\) for a wire product \(G\), with denominators prime
to \(p\), then
\begin{equation}\label{eq:binary-calibration}
                          \HH(V)\ge\HH(G).
\end{equation}
Clear the denominators by a multiple congruent to one modulo \(p\).
Use \eqref{eq:rheight} with \(B=1,\ M=p\) on large powers.
Any strict saving would grow beyond \(C_S\).

On a finite nonempty set \(S\) of rational sites offer each
nonzero binary tensor at the infimum of \(\HH(Y)\) over
its integral lifts \(Y\). These exist by using zeros and ones.
For a product \(G\) of bit wires take any bound \(A,L\)
from a finite list at these charges. Choose lifts with prices within \(\epsilon>0\) of the infima.
Lift the local matrices and sum the images over the integers
using the chosen lifts. This gives an integer lift of \(\bar G^n\).
Each word has at most \(Ln\) letters.
By \eqref{eq:binary-calibration} and \eqref{eq:binsum},
\[
 n\HH(G)\le n(A+L\epsilon)+\ceil{\rho n}C_S .
\]
Here \(\HH(G)\) uses the literal wires. Let \(n\to\infty\), then
\(\rho,\epsilon\downarrow0\), giving \(A\ge\HH(G)\).
For a single wire its own offer is a bound, so the charge
equals its literal price.
Lemma~\ref{lem:replacement} gives a price meeting all offers
with equality on the wires. Exhaust the rational sites by finite
sets and take a diagonal limit. A star of wires eventually bounds
each tensor. All the inequalities and the wire equalities persist.
As in Section~\ref{sec:flat}, extend by \eqref{eq:move-index}. Approximating a lift
and its reduction at the same positions gives
\(\JJ(\bar Y)\le\HH(Y)\), also after clearing odd denominators.
Comparison with powers of two gives all wire prices.
Section~\ref{par:cost-of-sum} gives the sum rule,
Lemma~\ref{lem:motion} gives convexity and
Section~\ref{sec:motion} gives translation invariance.
\end{proof}

\subsection{Combining the congruences}\label{sec:finite-comparison}
\begin{proof}[Proof of Theorem~\ref{th:rough}]
Fix the prices above. Write \(B\) for \(U\) in \eqref{eq:expansion-at-p} and put \(C_S=W(S)\log 2\).
Take the primes with \(d_p>\varepsilon>0\), and take \(N\)
copies of every decomposition. Put
\(h_p=\ceil{N(d_p-\varepsilon)/(\lambda\log p)}\), \(m_p=p^{h_p}\).
Let \(Y_p\) sum the products whose valuation is below \(h_p\).
The discarded sum is divisible by \(m_p\) over the rationals with
denominators prime to \(p\). Thus \(Y_p\equiv X_p^N\bmod m_p\)
and \(Y_p\) has a common denominator \(e_p\) prime to \(p\),
even if some of its summands do not.

Prices and valuations add on products. For each retained product
\(v_p\le h_p-1\), so \(\lambda v_p\log p<N(d_p-\varepsilon)\).
It therefore costs less than \(\HH(X_p^N)-N(W(S)\log\ell_p+\varepsilon)\).
By \eqref{eq:binsum}, summing at most \(\ell_p^N\) terms
leaves a saving of \(N\varepsilon-C_S\) if \(Y_p\ne0\).
By the Chinese remainder theorem choose \(c_p\) divisible by \(e_p\prod_{q\ne p}m_q\)
and congruent to one modulo \(m_p\). Attaching the other wires gives
\[
       B^N\prod_p G_p^N\equiv\sum_p c_pY_p\prod_{q\ne p}G_q^N
                         \pmod{\prod_p m_p}.
\]
The other wires cost the same on both sides. The integer sum
on the right is zero or still saves \(N\varepsilon-O(1)\)
since the prime list is fixed. By \eqref{eq:rheight} with
\(\rho=N\varepsilon/2\) and \(H(B^N)=NH(B)\), for large \(N\)
\[
 \sum_{d_p>\varepsilon}(d_p-\varepsilon)
       \le\frac{\lambda}N\sum_p\log m_p
       \le\lambda(1+4C_S/(N\varepsilon))H(B).
\]
For an empty list the bound is immediate. Let \(N\to\infty\), then
\(\varepsilon\downarrow0\).
\end{proof}
\phantomsection\label{end:proof}

\par\bigskip\bookmarksetup{startatroot}
\pdfbookmark[0]{ATG in the proof}{applications}
\newcommand{\atgentry}[2]{%
  \edef\atgDest{\getrefbykeydefault{use:#1}{anchor}{}}%
  \ifx\atgDest\empty\else
    \bookmark[level=1,dest=\atgDest]{#2}%
  \fi}
\edef\atgDest{\getrefbykeydefault{sec:use-atg}{anchor}{}}
\ifx\atgDest\empty\else
  \atgentry{rays}{Recovering a common sum on opposite rays}
  \atgentry{read}{Adding lower bounds for successive readings}
  \atgentry{flips}{Summing over possible subset sizes}
  \atgentry{width}{Cancelling the widths across the two fields}
  \atgentry{groups}{Summing over degree totals}
  \atgentry{wire}{From the degree count to a wire price}
  \atgentry{place}{Interpolating positions}
  \atgentry{return}{Deducting the price of a returned row}
  \atgentry{local}{Adding the price drop and valuation before minimizing}
  \atgentry{product}{Decomposing the same matrix at 2 and 3}
  \atgentry{combine}{Summing the savings while counting the size once}
  \atgentry{cover}{From different suppliers to one fixed pair}
  \atgentry{area}{Sending differences of consecutive variables}
  \atgentry{reduce}{Reducing the integral array modulo two}
\fi

\phantomsection\label{sec:use-atg}\noindent{\large\bfseries Uses of arithmetic tensor geometry}\par\medskip

\begingroup
\setlength{\tabcolsep}{0pt}
\newcommand{\rulelink}[2]{\leavevmode\ATGlink{#1}{\ATGtext{\textsf{\small\bfseries #2}}}}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.219\linewidth}@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.621\linewidth}@{\hspace{.01\linewidth}}>{\raggedleft\arraybackslash}p{.13\linewidth}@{}}
\toprule
\textbf{Rule}&\textbf{Step in the proof}&\textbf{Pages}\\
\midrule
\rulelink{rule:product}{Additivity \ref*{th:prefix}(\ref*{rule:product})} &
The returned row is independent. Subtract its price in Lemma~\ref{lem:refund} to obtain the negative term in \eqref{eq:relay}. &
\ATGpage{return}\\ \addlinespace[4pt]
\rulelink{rule:wire}{Wire price \ref*{th:prefix}(\ref*{rule:wire})} &
The returned wire cancels both transmissions on the rays.
Each list in \eqref{eq:hingevalue} is one letter of a wire. &
\ATGpage{rays}, \ATGpage{wire}\\ \addlinespace[4pt]
\rulelink{rule:convexity}{Convexity \ref*{th:prefix}(\ref*{rule:convexity})} &
In \eqref{eq:read-order} move temporary copies towards the origin.
Their extra cost tends to zero, so the lower bounds add. &
\ATGpage{read}\\ \addlinespace[2pt]
& Interpolate sites and scores together. Lemma~\ref{lem:taps}(i)
gives one pair \(E\) in Theorem~\ref{th:digit-tag} even when the best
supplier varies with the direction. &
\ATGpage{place}, \ATGpage{cover}\\ \addlinespace[4pt]
\rulelink{eq:binsum}{Add in pairs (\ref*{eq:binsum})} &
Summing over subset sizes costs \(O(\log r)\) in \(r\) copies at fixed \(k\).
Degree totals cost \(O(\log k)\) in \(k\) copies. &
\ATGpage{flips}, \ATGpage{groups}\\ \addlinespace[4pt]
\rulelink{eq:reduction}{Reduce mod 2 (\ref*{eq:reduction})} &
The maps in \eqref{eq:complete-bit} can have even denominators. Reduce their integral output to recover the records and wires. &
\ATGpage{reduce}\\
\midrule
\rulelink{eq:finlabels}{Share a bit (\ref*{eq:finlabels})} &
A shared bit costs the same in both fields. Subtract the two bounds in \eqref{eq:digitwidth} to cancel \(cP_*\). &
\ATGpage{width}\\ \addlinespace[4pt]
\rulelink{eq:hinge}{Match degrees (\ref*{eq:hinge})} &
Subtract the reference charges from the cost of sending
adjacent differences and the two end terms. The limit gives
the weight \(\dd s/s^2\) in \eqref{eq:area}. &
\ATGpage{area}\\
\midrule
\rulelink{eq:local-saving}{Add before minimizing (\ref*{eq:local-saving})} &
For each \(R_{pi}\), add the price drop to \(\lambda v_p(R_{pi})\log p\).
Taking separate minima loses the gain in Figure~\ref{fig:price}. &
\ATGpage{local}\\ \addlinespace[4pt]
\rulelink{eq:rsum}{Count the \mbox{size once (\ref*{eq:rsum})}} &
Decompose \(B G_p\) separately at each prime. Add the \(d_p\)
against a single bound \(\lambda\log\|B\|_1\). &
\ATGpage{product}, \ATGpage{combine}\\
\bottomrule
\end{tabular}\par
\endgroup

\makeatletter
\renewcommand*\toclevel@section{0}
\makeatother
\clearpage\bookmarksetup{startatroot}
\fancyhead[R]{}\appendix\addtocontents{toc}{\protect\appline}
\section{Scope and sources of the argument}\label{sec:scope}
For the tensor prices we use finite counting, polynomial
arithmetic, linear algebra, Euclidean geometry and ordinary calculus.
Infima and diagonal subsequences give prices over \(\Q\) and \(\F_2\).
We need no algorithm to compute them.
The Chinese remainder theorem combines the bounds at distinct primes.

We use the ordinary prime number theorem without an error estimate
on the distant interval \eqref{eq:far-funds}.
The passage from \eqref{eq:bill} to RH uses the Euler product,
complex analysis, monotone convergence and the functional equation
(Section~\ref{sec:landau}).

\phantomsection\label{author:note}
\head{Sources}
We specialize OpenAI's method for Dedekind zeta functions~\cite{dedekind}.
The construction of prices builds on \cite{euclidean,arith,adelic,simultaneous}
and the asymptotic spectrum of tensors~\cite{strassen,wz}.
The compression and diagonal arguments draw on
\cite[Sections~13--16]{euclidean} and \cite[Part~III]{arith}.

For the triangular weight~\eqref{eq:triangle} and the Frobenius step
to the distant interval~\eqref{eq:dilate} we follow the ATG seminar
notes~\cite[\S\S1, 9]{two}, based on the concise draft communicated by
James~Leng~\mbox{\cite[pp.~39--42]{leng}}. The draft adapts the splitting of records,
ordered row translations and permutations of binary words from
version~2~\cite{versiontwo}. It traces the choice of intervals to OpenAI's
work on symmetric powers~\mbox{\cite[\S3.6.11]{symmetric}} and Artin
holomorphy~\mbox{\cite[(3.1)]{artin}}. For a related estimate over
prime powers see Liu~\mbox{\cite[\S\S2--3]{liu}}.

We retain the binary inner-product bound and the direct comparison~\eqref{eq:rsum}
from version~3~\cite{version}. The exponent of \(\log X\) is \(5/2\)
in~\eqref{eq:bill}, \(3/2\) in the notes and concise draft, and \(1\) in the full draft.

\head{Author contributions and AI assistance}
The author proposed working backwards from a violation of the prime sum
estimate to a computational lower bound. This led to termination proofs
for the searches in earlier versions. A second proposal was to bound the
cost of the same recovery task from both sides under local operations.
Line-cut ranks alone cannot detect this cost (Section~\ref{sec:matrices}).

Drawing on circuit complexity, the author suggested expressing the four-site
obstruction as a counting problem with local constraints. An analogy with
Stepanov's method led the author to seek one integer construction for both
digit recovery and high-order divisibility. Other proposals included using
real prices and nonconstructive limits and adapting the two-interval
argument to version~3.

OpenAI Codex assisted with the arguments, formalization, manuscript,
diagrams and computations. The manuscript and formalization have not
had a complete human review. The paper and figures incorporate the
author's illustrated notes and are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\section{Formal verification in Lean}\label{sec:verification}

In \texttt{Disk.Binary.SingleDegree}, \texttt{arithmetic} proves Theorem~\ref{th:sample} and
\texttt{riemann} proves Mathlib's \texttt{RiemannHypothesis}, equivalent to
Theorem~\ref{th:rh} by \texttt{PrintedStatement.strip\_iff}.
Mathlib is the only direct package dependency. We derive the prime number
theorem needed in \eqref{eq:far-funds} from the Fourier test in our version~2 code.

\texttt{WeakATG.PriceBounds} states Theorems~\ref{th:prefix} and~\ref{th:rough}
for one pair of prices. The ordinary entry uses the construction of
Part~\ref{part:foundations} directly. A second unconditional proof,
\texttt{WeakATG.rh\_via\_prices}, passes through \texttt{PriceBounds}.

For Appendix~\ref{sec:from-atg},
\texttt{WeakATG.rh\_of\_adelic} takes as hypotheses the price laws
in \mbox{\cite[\S4]{dedekind}}, Theorem~4.2 there over \(\Q\) and
Lemma~4.3 at \((p,\lambda)=(2,1)\).
The conditional check starts from these statements. The external proofs
are outside its scope.

\clearpage
\section{The price bounds from adelic comparison}\label{sec:from-atg}
We use OpenAI's Theorem~4.2 over \(\Q\)~\cite[\S4]{dedekind}.
It fixes one geometric price \(\HH\) on rational tensors for both proofs.
For each prime \(p\) and \(\lambda>0\) it supplies local prices \(\PP\) with
\[
 \PP(R)\le\HH(R)-\lambda v_p(R)\log p
       \qquad\text{for every nonzero rational tensor }R.
\]
Call such \(\PP\) admissible. In~\cite[(4.3)]{dedekind} the largest
\(p\)-adic absolute value of an entry is \(p^{-v_p(R)}\).

\head{Proof of Theorem~\ref{th:prefix}}
Choose \emph{one} admissible \(\PP_2\) at \((p,\lambda)=(2,1)\).
OpenAI's Lemma~4.3 gives a geometric price \(\JJ\) over \(\F_2\)
associated to \(\PP_2\).

\ATGderive{rule:product}{Thm.~\ref*{th:prefix}(i)}
Both geometric prices add on products and cannot increase under local
maps~\cite[\S4.2]{dedekind}. Extracting a nonzero entry gives
nonnegativity, since nonzero scalars cost zero.

\ATGderive{rule:wire}{Thm.~\ref*{th:prefix}(i)}
The width in~\cite[\S4.2]{dedekind} is half the integral of the projection
range over a half-turn. It equals \(W(S)\), since the variation around
the hull is twice the range and each edge contributes twice its length to
the integrated variation. Since \(D_S(q)\) is a direct sum of \(q\) units,
its price is \(W(S)\log q\) as in~\eqref{eq:finlabels}. A wire of length \(d\)
thus costs \(d\log q\), also for local prices.

\ATGderive{rule:convexity}{Thm.~\ref*{th:prefix}(ii)}
Both prices are jointly convex in the positions~\cite[\S4.2]{dedekind}.
With all indices at the first site the tensor is a local image of the unit.
Sending the indices back costs only the wire prices, unchanged by translation.
Thus on each translation line the price is convex and bounded above, hence constant.

\ATGderive{eq:binsum}{Thm.~\ref*{th:prefix}(iii)}
The local maps \((u,v)\mapsto u+v\) send the direct sum \(A\oplus B\) to \(A+B\).
For \(A+B\ne0\), \cite[(4.2)]{dedekind} gives~\eqref{eq:binsum}
since \(W(S)\log 2=F(D_S(2))\) for \(F=\HH,\JJ\).

\ATGderive{eq:reduction}{(\ref*{eq:reduction})}
Finally, for \(U\) with odd denominators and \(\bar U\ne0\),
\cite[Lemma~4.3]{dedekind} gives
\(\JJ(\bar U)\le\PP_2(U)\le\HH(U)\), proving~\eqref{eq:reduction}.

\head{Proof of Theorem~\ref{th:rough}}
Keep the pair \(\HH,\JJ\). Fix the nonzero integer tensor \(U\), the multiplier
\(\lambda>0\) and the decompositions \(X_p=UG_p\) in~\eqref{eq:expansion-at-p}.

\ATGderive{eq:local-saving}{(\ref*{eq:local-saving})}
At each selected prime take \emph{any} admissible \(\PP\).
It adds on products and agrees with \(\HH\) on wires.
The folding maps are integral, so we can apply~\cite[(4.2)]{dedekind}
locally. Bounding each term and using~\eqref{eq:local-saving} gives
\[
 \PP(U)+\HH(G_p)=\PP(X_p)
 \le\max_i\{\HH(R_{pi})-\lambda v_p(R_{pi})\log p\}+W(S)\log\ell_p
 =\HH(X_p)-d_p .
\]
Cancel \(\HH(G_p)\) using \(\HH(X_p)=\HH(U)+\HH(G_p)\).
Since \(\PP(U)\le\HH(U)-d_p\) for every admissible \(\PP\),
we have \(d_p\le\HH(U)-\PP^*_{p,\lambda}(U)\),
where \(\PP^*_{p,\lambda}(U)=\sup_{\PP}\PP(U)\).

\ATGderive{eq:rsum}{(\ref*{eq:rsum})}
For every prime \(p\), integrality gives \(v_p(U)\ge0\), so
\(\PP^*_{p,\lambda}(U)\le\HH(U)\). All place weights over \(\Q\)
are one. For the selected primes \(\Pi\), \cite[(4.4)]{dedekind} gives
\[
 \sum_{p\in\Pi}d_p\le\sum_{p\ {\rm prime}}\big(\HH(U)-\PP^*_{p,\lambda}(U)\big)
 \le\lambda\log\|U\|_2\le\lambda\log\|U\|_1 .
\]
This proves~\eqref{eq:rsum} with the same \(\HH\) as in~\eqref{eq:reduction}.
\hyperref[sec:use-atg]{Page~\pageref*{sec:use-atg}} lists the applications.

\head{The matrix of Figure~\ref{fig:matrix}}
For \(U=6I_4+3uu^\top+2vv^\top\) in Section~\ref{sec:height},
\(u,v\) are orthogonal with squared length four, so \(\det U=18\cdot14\cdot6^2\).
For \(p=2,3\), Smith reduction over \(\Z_{(p)}\) gives diagonal entries \(p^{a_i}\)
up to units. The \(a_i\) sum to four. Just one is zero by the rank modulo \(p\),
so they are \(0,1,1,2\). Here \(\HH(U)=\log 4\) by rank. At unit distance,
the local direct sum rule applied to \(\PP(p^a)=-\lambda a\log p\)
gives, for \(\lambda=2\),
\[
 \PP(U)=\log\sum_i p^{-2a_i}=\log(1+2p^{-2}+p^{-4}),\qquad
 \HH(U)-\PP^*_{p,2}(U)=\log\frac{4}{(1+p^{-2})^2}.
\]
The losses \(\log(64/25)\) and \(\log(81/25)\) both exceed the
\(\log 2\) given by the two decompositions.

\clearpage
\section{Mixed differences and the price of a binary constraint}\label{par:mixed}
Imposing \(x\cdot y=1\) at \(O\) saves at most \(96km^{-32}\) bits
over sending the two \(k\)-bit words separately to \(V_+,V_-\),
by Proposition~\ref{prop:binary}. Its proof uses the same mixed difference matrix
\(I_k\) on every input. Full rank at every input would not suffice.

For \(k=2^r\), label the \(k\) bit positions by \(a\in\F_2^r\).
The Hamming check~\cite{hamming} is the bitwise XOR of the labels of the ones in \(x\).
The empty XOR is zero.
Let \(w_0=0\) and take the other \(w_a\) to be the coordinate vectors of \(\F_2^{k-1}\). Put
\[
 h(x)=\bigoplus_{a:\,x_a=1} a,\qquad
 \pi(x)=(x_0,w_{h(x)}),\qquad g(x,y)=\pi(x)\cdot\pi(y).
\]
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[atg,
 arrL/.style={draw=lo, line width=.70pt,-{Stealth[length=4pt,width=4pt]}},
 arrR/.style={draw=hi, line width=.70pt,-{Stealth[length=4pt,width=4pt]}},
 labelBits/.style={font=\ttfamily\small,inner xsep=2pt}]
\path[use as bounding box](0,0)rectangle(438,135);
\node[fs]at(65,128){First neighbourhood};
\node[fs]at(219,128){Common image};
\node[fs]at(373,128){Second neighbourhood};
\fill[lo!7] (0,5) rectangle (131,117);
\fill[hi!6] (307,5) rectangle (438,117);
\fill[graphite!8] (184,5) rectangle (254,117);
\draw[rule] (5,94)--(126,94)(189,94)--(249,94)(312,94)--(433,94);
\draw[lo,thin] (20,105)--(20,16);
\draw[hi,thin] (418,105)--(418,16);
\foreach \i/\y/\bitlabel in {-1/105/0,0/79/00,1/58/01,2/37/10,3/16/11}{
 \draw[arrL](119,\y)--(199,\y);
 \draw[arrR](319,\y)--(239,\y);
 \ifnum\i<0
  \draw[lo,thin](20,\y)--(77,\y);
  \draw[hi,thin](418,\y)--(361,\y);
  \node[fi,fill=lo!7,inner sep=1pt]at(49,\y){\(x\)};
  \node[fi,fill=hi!6,inner sep=1pt]at(389,\y){\(x'\)};
  \node[text=lo]at(158,\y+6){\(\pi\)};
  \node[text=hi]at(280,\y+6){\(\pi\)};
 \else
  \draw[lo,thin](20,\y)--(77,\y);
  \draw[hi,thin](418,\y)--(361,\y);
  \node[fi,fill=lo!7,inner sep=1pt]at(49,\y){\(\oplus\,e_{\bitlabel}\)};
  \node[fi,fill=hi!6,inner sep=1pt]at(389,\y){\(\oplus\,e_{\bitlabel}\)};
  \fill[lo!80]({94+(\i-1.5)*7.1},\y-6.2)rectangle++(6.7,12.4);
  \fill[hi!82]({337+(\i-1.5)*7.1},\y-6.2)rectangle++(6.7,12.4);
 \fi
 \foreach \a in {0,...,3}{
  \pgfmathtruncatemacro{\dx}{\i==\a}
  \pgfmathtruncatemacro{\du}{\a==0 ? \dx : 1-\dx}
  \ifnum\a=\i\relax
   \node[labelBits,text=white]at({97.35+(\a-1.5)*7.1},\y){\dx};
   \node[labelBits,text=white]at({340.35+(\a-1.5)*7.1},\y){\du};
  \else
   \node[labelBits]at({97.35+(\a-1.5)*7.1},\y){\dx};
   \node[labelBits]at({340.35+(\a-1.5)*7.1},\y){\du};
  \fi
  \node[labelBits]at({219+(\a-1.5)*7.1},\y){\dx};
 }
}
\end{tikzpicture}
\caption{The four positions are labelled \(00,01,10,11\) from left to right.
Here \(\oplus\) adds bits modulo two without carries.
The ones in \(0111\) select the last three labels, so
\(h(0111)=01\oplus10\oplus11=11\oplus11=00\).
Since \(h(0000)=00\) and both first bits are zero, \(\pi(0111)=\pi(0000)=0000\).
Each lower row flips the indicated bit in both words (\(e_{00}=1000\)).
The two disjoint neighbourhoods have identical images.}
\label{fig:neighbours}
\end{figure}

\head{Full rank at each input}
For each nonzero label \(a\), flipping \(x_a\) changes \(h(x)\) to \(h(x)\oplus a\).
These flips give every other value once. The differences from \(w_{h(x)}\) to the other
\(w_a\) form a basis by affine independence. Flipping \(x_0\) adds the
remaining direction. Hence the matrix \(J_x\) with rows
\(\pi(x\oplus e_i)\oplus\pi(x)\) is invertible, as is
\((\Delta_{x_i}\Delta_{y_j}g)_{ij}=J_xJ_y^{\mathsf T}\).
The full matrix \((g(x,y))_{x,y}\) has binary rank \(k\).
It factors through \(\F_2^k\) and contains \(I_k\), since \(\pi(e_i)=e_i\).

\head{Repeated rows}
The linear map \(x\mapsto(x_0,h(x))\) is onto. Thus \(\pi\) takes
\(2k\) equally frequent values. These give distinct rows of \(g\)
by testing \(y=e_i\). Start with a unit table and impose \(g(x,y)=1\)
at \(O\). On either side the fraction \(1/(2k)\) with image zero is excluded.
Sending only the remaining words and imposing the constraint at \(O\)
saves at least
\[
 -2|V_+|\log_2(1-1/(2k))\ge |V_+|/(k\log 2)
\]
bits from the full price \(2k|V_+|\). Along \(k=64J=2^r\), take
\(|t|\le1\). Then \(|V_+|=6c_t\sqrt{k^2+4}\) with \(c_t\ge1/\sqrt2\).
The saving stays bounded away from zero, exceeding the allowed loss
\(96km^{-32}\) for large \(J\).

\head{Distinct rows and columns}
For a matrix of rank \(k\) over \(\F_2\) on two \(k\)-bit words, rank factorization
writes the entries as \(u(x)\cdot v(y)\). If all rows and all columns are
distinct, both maps are injective, hence bijective. Relabelling both ends
of each wire gives exactly the bound in Proposition~\ref{prop:binary}.

\clearpage
\bookmarksetup{startatroot}
\phantomsection\label{refs:page}\pdfbookmark[0]{References}{bibliography}
\markboth{References}{References}
\begingroup
\renewcommand{\refname}{References}

\endgroup

\clearpage
\thispagestyle{plain}
\bookmarksetup{startatroot}
\pdfbookmark[0]{Notation}{notation}
\phantomsection\label{notation:first}
\begingroup
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.06}
\newcommand{\notegroup}[2]{%
  \par\addvspace{.84\baselineskip}\noindent
  \begin{tabularx}{\linewidth}{@{}p{.227\linewidth}Yr@{}}
  \multicolumn{2}{@{}l}{\normalsize\bfseries #1}&\footnotesize Reference\\
  \midrule
  #2
  \end{tabularx}\par}
\noindent{\Large\bfseries Notation}\par
\smallskip\noindent
For tensors, prices and powers of polynomials see page~\pageref{notation:second}.
\par\small
\notegroup{Prime sums and the two scales}{
 \(c,\ w_p\)&
 \(\log 2\) and \((\log p)/p\), with \(p\) prime.&\S\ref{sec:series-start}\\[1.5pt]
 \(X,\ J,\ m\)&
 \(m=2^J,\ m^2J^3\le X<4m^2(J+1)^3\).&\eqref{eq:start-binary}\\[1.5pt]
 \(S_X(u)\)&
 Sum of \(w_p\) over \(X<pu<2X\).&\eqref{eq:triangle}\\[1.5pt]
 \(G(X),\ K(t)\)&
 \(\sum_p w_pK(p/X)\), with \(K(t)=\max(0,\min(t-1/2,1-t/2))\).&\eqref{eq:triangle}\\[1.5pt]
 \(u,\ x,\ A\)&
 Near variable \(1\le u\le2\), distant variable \(A\le x\le q_0A\), start \(A>4X\).&\S\ref{sec:row-nodes}\\[1.5pt]
 \(a(s),\ G_*(X)\)&
 Mellin transform of \(K\), and \(G\) with the higher prime powers included.&\eqref{eq:mellin}, \eqref{eq:prime-transform}\\}
\notegroup{Records and binary digits}{
 \(E,\ f_v,\ O\)&
 Assignment set, record at \(v\) and origin storing the full assignment.&\S\ref{sec:assignment}\\[1.5pt]
 \(M,\ n,\ \nu\)&
 \(M=m^{121}\), \(n=M^2\) lanes, \(\nu=aM+b\).&\eqref{eq:axis-sites}\\[1.5pt]
 \(D,\ \chi_\nu,\ b_\nu\)&
 \(D=(1,0)\). Receiver \(b_\nu D\) with \(b_\nu=(1/2-3/m)/\chi_\nu\), \(\chi_\nu=2^{a/M}\).&\eqref{eq:receiver}\\[1.5pt]
 \(N,\ j,\ q_{*,j}\)&
 Positions \(m\le j<N\). One exterior bit per position and lane.&\eqref{eq:allocation}, \eqref{eq:selected-sums}\\[1.5pt]
 \(a_j,\ G_\ell,\ \mathcal E\)&
 \(a_j=2^j/\Lambda_j\), \(G_\ell=\sum_j a_j\GG_{j\ell}\) on \(I_\ell\).
 Both exterior sums equal \(\mathcal E\).&\eqref{eq:selected-sums}\\[1.5pt]
 \(R_i,S_i,\ y_\nu\)&
 \(R_i-S_i=G_i-G_{i+1}\) at a boundary, \(y_\nu=\mathcal E+\sum_i R_i\).&\eqref{eq:delta-read}, \eqref{eq:full-poly}\\[1.5pt]
 \(x\oplus y\)&
 Bitwise XOR of two words. Each bit is added modulo two.&\eqref{eq:horizontal-list}, Fig.~\ref{fig:neighbours}\\[1.5pt]
 \(\Sigma_S y\)&
 Integer sum \(\sum_{\mu\in S}y_\mu\) over the selected lanes, with carries.&\eqref{eq:budget}\\[1.5pt]
 \(s_{j,\nu},\ q_0\)&
 Common parity \(s_\nu\) at position \(j\) in lane \(\nu\), output modulus \(q_0=2^N H^8\).&\S\ref{sec:row-cost}, \eqref{eq:cut-sum}\\[1.5pt]
 \(X_\iota,\ Q_\iota,\ P_+\)&
 Group integer, label modulus and receiver of the label residue.&\eqref{eq:group-integer}, \eqref{eq:aux-sites}\\[1.5pt]
 \(T,\ T^+\)&
 Original records and the same records with whole outputs and label residues.&\S\ref{sec:assignment}\\}
\notegroup{Products and coefficients}{
 \(r,\Gamma,h_0,\Lambda_j\)&
 Row count, scale and truncation degree at position \(j\), with \(\Lambda_j=\Gamma^r\).&\eqref{eq:pad}, \eqref{eq:allocation}\\[1.4pt]
 \(x,y,L_x\)&
 First and second bits of one product, \(L_x=\Gamma x+A\) with label \(A\).&\eqref{eq:pad}\\[1.4pt]
 \(c_i(t),s_i,d_i\)&
 \(c_i(0)=d_i,\ c_i(L_x)=s_i\) for \(0\le i\le r\).&\eqref{eq:row-table}\\[1.4pt]
 \(f(T),p(u)\)&
 Truncate the binomial tail \(f(u+z)\) in \(z\) before setting \(z=A\).&\eqref{eq:shifted-output}\\[1.4pt]
 \(k,v,\delta,h,\rho\)&
 \(k\) columns, grid length \(2v\), cutoff \(\delta\), cell width \(h\) and slack \(\rho\).&\eqref{eq:precision}--\eqref{eq:binary-room}\\[1.4pt]
 \(P_z,\ Y_z,\ B_i^\pm(L)\)&
 \(P_z=(1,z),\ Y_z=(-z,1)\). \(B_i^\pm(L)\) hold the two pieces at \(z_i\).&\eqref{eq:interval-sites}\\[1.4pt]
 \(p,q,\ U_\alpha,Z\)&
 Cell ends. \(U_\alpha\cdot P_z=\alpha,\ Z\cdot P_z=1\) at the midpoint.&\eqref{eq:ez}\\[1.4pt]
 \(\beta,\ \gamma_\beta\)&
 \(\beta=a+d_e,\ \gamma_\beta=2^{1-\beta/M}\).
 The first reading is \(x_{P,\beta}(b-\mu)\).&\eqref{eq:shift-step}, \eqref{eq:q-product}\\[1.4pt]
\(\widehat q_{i,b,I}\)&
 First value after \(i\) forward differences of \(q_{aM+b,I}\) in \(a\).&\eqref{eq:one-product}\\[1.4pt]
 \(v_p,\ U\)&
 Exponent of \(p\) and shift polynomial \(U=x-Z-W\).& \eqref{eq:valuation}\\[1.4pt]
 \(W,Z\)&
 Next column and preceding row on the padded array.&\eqref{eq:projection}\\}

\clearpage
\thispagestyle{plain}
\phantomsection\label{notation:second}
\noindent{\Large\bfseries Notation \normalfont\large (continued)}\par
\smallskip\noindent
Prime sums, records, digits and translated products are on page~\pageref{notation:first}.
\notegroup{Tensors and local linear maps}{
 \(e_i,\ e_i^x\)&
 Basis vector \(i\) and its placement at \(x\).&\S\ref{sec:pair-bounds}\\[1.4pt]
 \(AB,\ A^N,\ X\le_*Y\)&
 Product, tensor power and restriction of \(Y\) to \(X\) by local maps.&\S\ref{sec:pair-bounds}\\[1.4pt]
 \(A\oplus B\)&
 Direct sum of two tensors.&Appendix~\ref{sec:from-atg}\\[1.4pt]
 \(T^y,\ T^+\)&
 \(T\) with the integers appended, then also the group residues.&\S\ref{sec:assignment}\\[1.4pt]
 \(\mathcal C_{V,w}(X)\)&
 Infimum of bounds for \(X\) at charges \(w\) on \(V\). Sums are exact over \(\F_2\).&\S\ref{sec:power}\\[1.4pt]
 \(p(X)\)&
 Additive price respecting every bound at its own charges.&\S\ref{sec:power}\\[1.4pt]
 \(D_S(2),\ E_{ij}\)&
 A bit shared on \(S\), or on \(i,j\) alone.&
 \S\ref{sec:four-certificate}\\[1.4pt]
 \(X_n,\ Q,\ C_Q(H)\)&
 \(X_n\) tests opposite corners for equality. The count
 for a side table \(Q\) is \(\sum_t H(t)Q(t)\) with multiplicities \(H(t)\).&\S\ref{sec:four-proof}\\}
\notegroup{Geometric prices and prime valuations}{
 \(L(v),\ W(S)\)&
 Length of \(v\) and half-perimeter of \(\operatorname{conv} S\).&\S\ref{sec:wire-sums}, \eqref{eq:finlabels}\\[1.4pt]
 \(D_S(q)\)&
 Common \(q\)-valued index of price \(W(S)\log q\).&\eqref{eq:finlabels}\\[1.4pt]
 \(X=BG,\ M\)&
 \(B\) integral, \(G\) a product of independent wires, \(M\) the modulus.&\eqref{eq:rheight}\\[1.4pt]
 \(H(B),\ \HH(B)\)&
 Log size \(\log\|B\|_1\) and price over \(\Q\).&\S\ref{sec:price-choice}, \S\ref{sec:pair-bounds}\\[1.4pt]
 \(v_p(Y),\ d_p\)&
 Least entry valuation and saving at the prime \(p\).&\eqref{eq:local-saving}\\[1.4pt]
 \(\JJ(\bar A)\)&
 Price over \(\F_2\) after reduction modulo two.&Theorem~\ref{th:prefix}\\}
\notegroup{Coefficient arrays and prices per copy}{
 \(A=(x,b)\)&
 \(A(P)=x\cdot P+b\) at site \(x\) with intercept \(b\).&\S\ref{sec:sectors}\\[1.4pt]
 \([Y^{\mathbf d}]\prod_j u_j^{n_j}\)&
 Coefficient of row degrees \(d_i\) in the product of powers.&\eqref{eq:bosearray}\\[1.4pt]
 \(U,\mathcal U,\ k\)&
 A sector of \(k\) copies with fixed totals. In \eqref{eq:rv} the sector is denoted by \(\mathcal U\).&\S\ref{sec:output-rows}, \eqref{eq:rv}\\[1.4pt]
 \(A_i,E_i,D_i\)&
 Total power and extraction degrees on row \(i\), \(D_i=A_i-E_i\).&\eqref{eq:rv}\\[1.4pt]
 \(r_0,r_1,R_0,R_1\)&
 Rates before and after changing both intercepts, and their suprema.&\eqref{eq:rv}, \eqref{eq:reprice}\\[1.4pt]
 \(F_i,G_i\)&
 Power and extraction pairs, given as affine heights in \(s=D\cdot P\).&\eqref{eq:long-lines}\\[1.4pt]
 \(H_i,\ C_i\)&
 Ordinary size allowance and deduction at the listed primes.&\eqref{eq:allow}, \eqref{eq:heavy}\\[1.4pt]
 \(n_{ip},n_p\)&
 At prime \(p\) the order \(n_{ip}\) on row \(i\) is either \(0\) or \(n_p\).&\S\ref{sec:row-nodes}\\[1.4pt]
 \(u_i,v_i\)&
 Two supplied actions whose sum agrees with the tested integer to order \(n_p\).&\eqref{eq:local-replacement}\\[1.4pt]
 \(t,\ B_{p,s}\)&
 Formal marker in a prime test and the array at degree \(s\) of that marker.&\eqref{eq:mark}\\[1.4pt]
 \(\phi(v,-a),b_t(u)\)&
 A wire of length \(d=L(v)>0\) with drop \(a\) costs \(d\,b_t(a/d)\) at scale \(t\).&\eqref{eq:hinge}\\[1.4pt]
 \(\kappa,\lambda\)&
 Scale and common valuation multiplier \(\theta/\kappa\).&\S\ref{sec:local-multiplicity}\\[1.4pt]
 \(l_i,\ r_i,\ t_i,\ a_i\)&
 Endpoints and peak of a near row. The graph \(\Phi\) meets the next row at \(a_i=(r_i+l_{i+1})/2\).&\eqref{eq:area}\\[1.4pt]
 \(D_\kappa,\ U_\kappa\)&
 Output references and wires returned with the label residues.&\eqref{eq:after}\\[1.4pt]
 \(\BB,\ P_*,B_0\)&
 In Part~\ref{part:arithmetic}, residue allowance, widths counted in bits and total receiver distance.&\eqref{eq:price-question}, \S\ref{sec:row-cost}\\[1.4pt]
 \(\Delta_T\)&
 Net increase \((\JJ(T^+)-\HH(T)-\BB)/B_0\).&\eqref{eq:price-question}\\}
\endgroup

\newcommand{\figurelink}[2]{%
  \edef\atgTarget{\getrefbykeydefault{fig:#1}{anchor}{}}%
  \ifx\atgTarget\empty\else
    \bookmark[level=1,dest=\atgTarget]{\getrefnumber{fig:#1}. #2}%
  \fi}
\edef\atgTarget{\getrefbykeydefault{fig:proofmap}{anchor}{}}
\ifx\atgTarget\empty\else
  \bookmark[level=0,dest=\atgTarget]{Figures}
  \figurelink{proofmap}{The two bounds on integer recovery}
  \figurelink{scale}{Near scales and distant primes}
  \figurelink{pascal}{Shifts on the padded array}
  \figurelink{boundary}{Four expressions for one integer}
  \figurelink{placement}{The sites and price of a cut}
  \figurelink{cutoff}{Cancellation at both bit values}
  \figurelink{holders}{The triangle of holders}
  \figurelink{indices}{Paired indices after differencing}
  \figurelink{cuts}{Two lines and two readings}
  \figurelink{rays}{Reading on opposite rays}
  \figurelink{flip}{Choosing a flip in each copy}
  \figurelink{matrix}{One matrix at two primes}
  \figurelink{power}{The dilation of a pair of heights}
  \figurelink{price}{Valuation and price saving in one group}
  \figurelink{split}{Interpolation across a boundary}
  \figurelink{area}{The transfer cost as an integral}
  \figurelink{newton}{Reading a residue at fixed total degree}
  \figurelink{dag}{\RHmaptitle}
  \figurelink{priceproof}{\ATGmaptitle}
  \figurelink{crossing}{Counting equalities at four sites}
  \figurelink{neighbours}{Two inputs with the same responses to flips}
\fi

\end{document}